\documentclass[11pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[paperwidth=8in,paperheight=11in,inner=.9in,outer=.9in,top=.91in,bottom=.91in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{xcolor,microtype,enumitem,booktabs,array,fancyhdr}
\definecolor{ink}{RGB}{24,46,66}
\definecolor{sea}{RGB}{0,93,93}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Optimal strategies and exact costs in Witsenhausen's counterexample},pdfauthor={David Ganz},pdfsubject={Stochastic control and Gaussian estimation},pdfkeywords={decentralized control, optimal policies, Gaussian noise, asymptotic analysis}}
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\thepage}}
\makeatletter
\def\@makechapterhead#1{\vspace*{7pt}{\parindent\z@\raggedright\normalfont
\ifnum\c@secnumdepth>\m@ne\if@mainmatter
{\sffamily\bfseries\color{sea}\large\@chapapp\ \thechapter\par}\vskip 10pt\fi\fi
{\color{ink}\huge\bfseries #1\par}\nobreak\vskip 22pt}}
\def\@makeschapterhead#1{{\parindent\z@\raggedright\color{ink}\huge\bfseries #1\par}\nobreak\vskip 22pt}
\makeatother
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{chapter}

\usepackage{graphicx}

\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.24em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.24em #1}}
\newcommand{\headword}[1]{\par\medskip\noindent\textbf{\color{sea}#1}\enspace}
\newcommand{\chapterstart}[2]{\chapter[#1]{#2}}
\newcommand{\statement}[1]{\par\medskip\noindent\refstepcounter{theorem}\textbf{\color{sea}#1 \thetheorem.}\enspace}
\begin{document}
\frontmatter
\hypersetup{pageanchor=false}\begin{titlepage}
\setlength{\parindent}{0pt}
{\sffamily\bfseries\color{sea} STOCHASTIC CONTROL \quad / \quad GAUSSIAN ESTIMATION}\par
\vspace{19pt}
{\color{sea}\hrule height 1.1pt}
\vspace{20pt}
{\fontsize{25}{30}\selectfont\bfseries\color{ink}
Optimal strategies and exact costs\\[3pt]
in Witsenhausen's counterexample\par}
\vspace{18pt}
{\large David Ganz}\hfill{\small 15 December 2026}\par
\vspace{3pt}{\small\color{sea}Contributor}\par
\vspace{27pt}
{\sffamily\bfseries\color{sea}Abstract}\par\medskip
For the scalar Gaussian Witsenhausen problem we represent the minimum by an absolutely convergent series and select a globally optimal pair by finite tests and mean square limits. For fixed positive rational parameters, cost error $2^{-p}$ takes $2^{O(p\log(p+2))}$ bit operations. We give a stopping test for policy accuracy that eventually succeeds under uniqueness. A sharp common-noise stability estimate controls the realized posterior actions.

\medskip
In a region containing the classical benchmark, every optimal first state has jumps of size comparable to the input on both tails at bounded ratios of successive scales. A slope cap $B$ on this state costs a positive constant times $1/B$ to leading order, whereas the decoder alone has exponentially small excess cost. For source standard deviation $\sigma>1/2$ we compute the first gain over affine control as the first-stage weight tends to zero. We locate the complex poles near a logistic transition and compute the fraction of the gain retained under a growing decoder slope cap. The lost fraction has exponent $7/2$ at the critical slope.

\medskip
At the transition to linear optimality we obtain matching orders for the cost of an action error and for the logarithm of the nonlinear gain. Throughout the strictly nonlinear region we exclude elementary formulas for either policy even locally on a set of positive measure. For arbitrary source laws we give a sharp weak continuity modulus and an action certificate using two scalar values.

\medskip
At the classical benchmark $(\sigma,k)=(5,1/25)$ a four-point lower calculation and a feasible policy evaluated by rational arithmetic give
\[
 \boxed{0.1561947<J_*<0.166922310114}\,.
\] 

\vfill
{\color{sea}\hrule height .5pt}\medskip
{\small\textbf{MSC 2020}\quad 93E20, 93A14, 60G35, 68Q25\par
\par}
\end{titlepage}\hypersetup{pageanchor=true}
\tableofcontents
\mainmatter
\chapterstart{The problem and the results}{What can be determined about an optimal strategy?}

A first controller sees a Gaussian number $X$. It can move that number from $x$ to $f(x)$ at a quadratic cost. A second controller sees only $f(X)+V$, where $V$ is independent standard Gaussian noise, and tries to estimate the number after the move. Moving the number a little can reduce the estimation error substantially if it puts many likely inputs into well separated groups. Which movements are worth making?

Write $X=\sigma U$ with $U,V$ independent standard Gaussians. For $\sigma,k>0$ our objective over measurable real functions is
\begin{equation}\label{objective}
 J_*=\inf_{f,g}\mathbb E\left[k(f(X)-X)^2+
       \big(f(X)-g(f(X)+V)\big)^2\right].
\end{equation}
We call $f$ the state or encoder and $g$ the estimate or decoder. With additive second control the actions are $f(x)-x$ and $-g(y)$. With a subtractive convention the second action is $g(y)$. The coefficient $k$ is the full weight. The customary test case $(k_0,\sigma)=(0.2,5)$ with charge $k_0^2$ therefore has $(k,\sigma)=(0.04,5)$ here.

\section{Results and their scope}
\headword{Cost versus action error.}
Theorems~2.1 and 3.1 give two constructions of numbers and policies at precision $p$. Both satisfy
\[
 |v_p-J_*|\le2^{-p},\qquad J(f_p,g_p)-J_*\le2^{-p}.
\]
With a deterministic convention for the finite choices, the random vectors
\[
 \big(f_p(X)-X,-g_p(f_p(X)+V)\big)
\]
converge in $L^2$ on the same input space. Their limit is realized by optimal policies. In particular we give an exact representation by a specified series and sequence of limits. The terms of the series come with a tail estimate. The limit of the actions need not be identified to a prescribed accuracy by the same stage. If two optimizers are tied, a sequence of excellent cost estimates could otherwise switch back and forth between the two indefinitely.

The first construction uses a table of conditional losses. It exposes the role of the information pattern and describes the entire optimal set. The second uses polynomial minimization and a real algebraic decision procedure. Its deterministic bit cost for fixed rational parameters is $2^{O_{k,\sigma}(p\log(p+2))}$. It produces a polynomial-length description of one policy pair. There is no assumption of an oracle returning exact solutions to nonlinear optimization problems.

\headword{Stability and certification.}
For any coupled signals at root mean square distance $\delta$ observed with the same Gaussian noise, the two realized posterior means differ by at most
\[
 256\delta(1+\log_+(1/\delta))^{3/4}
\]
in the same norm, with value zero at zero. The exponent is sharp even if the coupling of the outputs can be chosen afresh. Chapter~4 turns this into estimates for near-optimal controllers and a bound on the number of large fluctuations. Chapter~5 combines the finite tests across scales. A certificate of small spread of the feasible decoders gives a bound on distance to every optimum. Under essential uniqueness the search for this certificate terminates at each requested accuracy.

\headword{What an optimum must do.}
For $\sigma>1$ let $q_0=(1-\sigma^{-2})^{1/2}$. In the region
\[
 0<k\le q_0(1+q_0)^2
\]
there are constants $A>1$ and $\delta>0$ such that every sufficiently large $[r,Ar]$ and $[-Ar,-r]$ contains a jump of the monotone optimal state of size at least $\delta r$. The constants are uniform over optima. Section~6.8 gives a second sufficient test that reaches every fixed $\sigma>1/2$ at small weights. The conclusions concern genuine gaps in the support of the state. They rule out steep continuous replacements even if their slopes have no limit.

\headword{Regularity costs.}
For a fixed weight the leading cost of a large slope budget $B$ on the first state is the minimum, over optimal pairs, of a sum of conditional loss integrals across the jumps, divided by $B$. This remains true when both policies are capped. In the jump region the cost of restricting the decoder alone lies between $e^{-CB}$ and $e^{-cB}$ for positive constants $C>c$. A central point of the lower bounds is that the other controller may also change.

\headword{Small weights.}
Let $J_{\rm lin}$ be the best affine cost. For $\sigma>1/2$, put
\[
 L=\sqrt{2\log(1/k)},\quad b=\frac{4\sigma}{4\sigma^2-1},\quad
 a=2\sigma b,\quad \lambda=\frac{a+1}{2\sigma}.
\]
Theorem~8.1 gives a positive explicit equivalent of order
$k^{1+b^2}L^{-1-b\lambda}$ for $J_{\rm lin}-J_*$. The transition out of the central region occurs at standardized distance $bL+O(\log L/L)$, and the jump size is asymptotic to $aL$. Chapter~9 derives the leading gain with a varying cap. A decoder budget asymptotic to $DL^2$ preserves the entire leading gain precisely when $D\ge a^2/4$. The fraction lost as $D$ approaches this threshold from below is asymptotic to a positive constant times $(a^2/4-D)^{7/2}$. The same chapter locates individual poles and gives the small-weight equivalent of the first-controller ramp coefficient.

\headword{A numerical interval.}
At $\sigma=5$ and $k=1/25$, the ratio of our upper to lower bounds is less than $1.069$ (Theorem~\ref{benchinterval}). The lower calculation extends the residue method of Mergen \cite{Mergen}. Revealing the source modulo $d$ lowers the optimal cost by order $d^2$ whenever an optimal state jumps. The order holds for all sufficiently small spacings, without a restriction to a geometric sequence.

\headword{The onset of nonlinearity.}
Fix $\sigma>1/2$ and write $k_c$ for the critical weight in the convention of \eqref{objective}. For $\eta=k_c-k\downarrow0$ we obtain
\[
 -\log(J_{\rm lin}-J_*)\asymp \eta^{-2}\log(1/\eta).
\]
The gap is smaller than every power of $\eta$. At the boundary a first state at root mean square distance $d$ from the affine optimum incurs a minimum excess of order $d^2\sqrt{\log\log(1/d)/\log(1/d)}$. A key step in Theorem~\ref{flatcontact} is to draw two independent continuations from the same partially noised observation. This estimates the score in a thin shell where the usual entropy bound loses precision.

\headword{Formulas and ties.}
The full nonlinear region admits stronger conclusions than the absence of a limiting gain. Theorem~\ref{thm:elem} excludes elementary analytic branches, allowing algebraic functions, exponentials and logarithms with complex constants. Theorem~\ref{thm:manypoles} counts poles with multiplicities given by residues. The results in Chapter~12 constrain how distinct optimal laws could coexist. They leave uniqueness at the benchmark undecided.

\headword{Which prior is being optimized?}
Theorems~\ref{ball} and \ref{randompriors} give two ways of learning actions from scalar values. The first encloses all optimal first controls, including for sources without second moments. The second uses orthogonal perturbations of a Gaussian quantile to give a finite measurement bound with a prescribed probability of failure. Its almost sure conclusion concerns perturbed laws.

\section{How the results fit together}
The following dependency table separates the proofs. In particular, neither the cost algorithm nor its correctness requires any of the tail asymptotics.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.33\linewidth}>{\raggedright\arraybackslash}p{.37\linewidth}@{}}
\toprule
Question & Main input & Additional argument\\ \midrule
Value and limits & Conditional minimizers and Gaussian posterior & Compact coefficients, nested finite tests\\[4pt]
Bit complexity & Polynomial truncations & Relative division on panels, inverse branches\\[4pt]
Action accuracy & Monotone responses & Common-noise differentiation and coefficient comparison\\[4pt]
Tail jumps & Pointwise optimality & Rescaled likelihoods and a simultaneous policy change\\[4pt]
Slope price & Compactness of near minimizers & Crossing lower bound and explicit ramps\\[4pt]
Nonlinear gain & Affine stationarity & Localization, mass optimization and saturation\\[4pt]
Moving slope cap & Localized gain proof & Constrained quadratic integral on the transition scale\\[4pt]
Benchmark interval & Residue relaxation & Four-point terms, curvature bounds and rational integration\\[4pt]
Linear boundary & Gaussian score inequality & Two conditional continuations and a tail perturbation\\[4pt]
Formula exclusions & Oscillation and pole counts & Differential algebra and analytic continuation\\[4pt]
General priors & Posterior compactness & Quadratic perturbations of source and weight\\
\bottomrule
\end{tabular}
\end{center}

For example at $\sigma=5$ the recurrence bound exceeds $3.8$ and the benchmark weight is $0.04$. Hence a finite plot of an optimal policy must omit further large transitions. The probability carried by those transitions can be tiny. The feasible pair in Chapter~10 illustrates why a good numerical cost and a correct global description of the policy are different achievements.

\section{Relation to earlier work}
\headword{Existence and reduction.}
Witsenhausen's example \cite{Wit} broke the linear conclusion familiar from classical Gaussian control. The scalar question is also stated in Ho's lecture \cite{Ho}. The role of information in affine optimality is explored by Bansal and Ba\c{s}ar \cite{Bansal}. The reduction of dynamic teams to equivalent problems goes back to Witsenhausen \cite{Static}. General existence results include Gupta, Yüksel, Ba\c{s}ar and Langbort \cite{Gupta} and Yüksel \cite{Yuksel}. Existence is background here. Chang's workshop discussion \cite{Chang} credits an earlier theoretical resolution and considers annealing after discretization. We distinguish the reduction, the optimization of a finite model and a converging choice for the continuous model.

Wu and Verdú \cite{Wu} identify the transport formulation and prove structural properties including an analytic left inverse. To see the basic reduction, prescribe the law $\mu$ of $F=f(X)$. The best second loss depends only on $\mu$, while the smallest first loss matches ordered quantiles. The Gaussian source is atomless, so this matching is realized by a measurable map. Thus
\[
 J_*=\inf_\mu\{kW_2^2(N(0,\sigma^2),\mu)
                         +\operatorname{mmse}(\mu)\}.
\]
Here the infimum runs over laws of finite second moment and the estimation noise has variance one. We instead parametrize a posterior function, because it has an entire numerator and denominator with uniform coefficient bounds. The analytic inverse is visible directly in the stationarity equation
$x=f(x)+R'(f(x))/(2k)$ for $R(t)=\mathbb E(t-g(t+V))^2$. Analyticity of this inverse on the state range is compatible with infinitely many gaps.

\headword{Approximation.}
Saldi, Yüksel and Linder \cite{Saldi} already proved the sufficiency of finite models for arbitrarily small excess cost in this example. Zhu \cite{Zhu} studies the variational problem, finite-support approximations and limiting minimizers. Weak convergence of a subsequence to an optimizer leaves a choice when the limit is not unique. Our finite tests retain earlier restrictions in selecting a whole sequence. They also give an explicit precision analysis for scalar Gaussian data. Hardness for finite input descriptions in Papadimitriou and Tsitsiklis \cite{PT} concerns a different parameter of complexity. Here the distribution and positive rational weights are fixed as the requested number of accurate bits grows. The algebraic operations are analyzed using \cite{Ren,BPR}.

\headword{Computing policies.}
Approximation by networks \cite{Bag}, annealing \cite{Anneal}, quantile optimization \cite{McE}, local search \cite{Tseng} and person-by-person equations \cite{Telsang} address important numerical and variational aspects. An improvement requiring both policies to move may be invisible in an individual best-response calculation. The rare-interval argument of Section~6.4 makes this distinction concrete. Constant-factor results in finite dimension \cite{Grover} and asymptotic vector formulations \cite{Choud} concern other guarantees or information patterns. We work with one scalar use of the noise channel.

\headword{Linear region and tails.}
The two versions of Lu and Li have distinct scopes. Version one \cite{LuOne} discusses limiting gain and definability. We use its tail comparison as motivation. Version two \cite{LuTwo} gives a proposed exact linear boundary and uniqueness in the linear region. In our units their positive threshold for $\sigma>1/2$ is $(2-q)^2(1-q^2)$, where $\sigma^2 q(2-q)(1+q)^2=1$ with $0<q<1$. We give the relevant score comparison in Chapter~12. Chapter~13 uses their classification for the positive converse. We make no assertion that our sufficient jump regions exhaust the nonlinear regime. Zhu's leading cheap-control equivalent in our convention is $k\sigma^2$ \cite{Zhu}. That term is shared by the best affine law. To resolve their difference we keep the full affine baseline even when several of its correction terms are larger than the difference.

\headword{Gaussian estimation and selection.}
We draw on the study of the MMSE functional \cite{MMSE,WuMMSE} and the derivative identities of Gaussian conditional expectations \cite{Dytso}. The distance in Chapter~4 uses two random observations coupled by the same noise. Stability of a conditional distribution at an observed datum, as studied for example in \cite{Cao}, is a separate question. Computability of a point of a compact solution set is related to closed choice \cite{Choice}. We give the binary argument needed for a low path \cite{JS} so that the oracle content of the conclusion is explicit.

\section{Conventions for reading the proofs}
All equalities of optimal policies are understood up to null sets unless representatives are specified. We use the continuous posterior decoder. The least or greatest minimizing state gives the left or right version at a tie. The convention never changes a cost. Throughout, $\phi$ is the standard normal density, $\Phi$ its distribution function, and $\bar\Phi=1-\Phi$. Norms without further indication are on the probability space carrying the indicated random variables. Natural logarithms are used except for binary precision counts.

The letters for cutoffs and error units are local to a construction. In Chapter~2 the error unit is $2^{-p}/32$ and in Chapter~3 it is $2^{-p}/128$. Chapter~5 uses the latter. Chapters~6 and 7 take limits at fixed positive parameters. Chapters~8 and 9 fix $\sigma$ and let the weight decrease. Chapter~10 uses residue information and finite integration. Chapters~11--13 study dependence on the weight, stability and formula complexity. Chapter~14 varies the source distribution.

\section*{A guide to the transition variables}
There are two different centers in the small-weight argument. The first controller switches near a source quantile $U_0+s_*/L$. The decoder switches near an observation $Y_0+d/L$. The limiting fraction of the outer level seen by the decoder is $(1+e^{-w})^{-1}$ with $w=ad+\log(m_*\phi(0))-z_*$. The straight line is the tangent at equal posterior odds.
\begin{center}\setlength{\unitlength}{1pt}\small
\begin{picture}(370,165)
\color{ink!68}\linethickness{.35pt}
\qbezier(32.00,23.00)(194.50,23.00)(357.00,23.00)
\put(25.00,23.00){\makebox(0,0)[r]{$0$}}
\qbezier(32.00,85.50)(194.50,85.50)(357.00,85.50)
\put(25.00,85.50){\makebox(0,0)[r]{$0.5$}}
\qbezier(32.00,148.00)(194.50,148.00)(357.00,148.00)
\put(25.00,148.00){\makebox(0,0)[r]{$1$}}
\qbezier(32.00,23.00)(32.00,85.50)(32.00,148.00)
\color{ink}
\put(32.00,12.00){\makebox(0,0)[]{$-4$}}
\put(113.25,12.00){\makebox(0,0)[]{$-2$}}
\put(194.50,12.00){\makebox(0,0)[]{$0$}}
\put(275.75,12.00){\makebox(0,0)[]{$2$}}
\put(357.00,12.00){\makebox(0,0)[]{$4$}}
\linethickness{1.35pt}\color{sea}
\qbezier(32.00,25.25)(37.08,25.52)(42.16,25.87)
\qbezier(42.16,25.87)(47.23,26.22)(52.31,26.66)
\qbezier(52.31,26.66)(57.39,27.11)(62.47,27.67)
\qbezier(62.47,27.67)(67.55,28.22)(72.62,28.93)
\qbezier(72.62,28.93)(77.70,29.63)(82.78,30.51)
\qbezier(82.78,30.51)(87.86,31.39)(92.94,32.48)
\qbezier(92.94,32.48)(98.02,33.57)(103.09,34.92)
\qbezier(103.09,34.92)(108.17,36.26)(113.25,37.90)
\qbezier(113.25,37.90)(118.33,39.54)(123.41,41.51)
\qbezier(123.41,41.51)(128.48,43.47)(133.56,45.80)
\qbezier(133.56,45.80)(138.64,48.13)(143.72,50.84)
\qbezier(143.72,50.84)(148.80,53.54)(153.88,56.62)
\qbezier(153.88,56.62)(158.95,59.69)(164.03,63.10)
\qbezier(164.03,63.10)(169.11,66.51)(174.19,70.19)
\qbezier(174.19,70.19)(179.27,73.87)(184.34,77.73)
\qbezier(184.34,77.73)(189.42,81.58)(194.50,85.50)
\qbezier(194.50,85.50)(199.58,89.42)(204.66,93.27)
\qbezier(204.66,93.27)(209.73,97.13)(214.81,100.81)
\qbezier(214.81,100.81)(219.89,104.49)(224.97,107.90)
\qbezier(224.97,107.90)(230.05,111.31)(235.12,114.38)
\qbezier(235.12,114.38)(240.20,117.46)(245.28,120.16)
\qbezier(245.28,120.16)(250.36,122.87)(255.44,125.20)
\qbezier(255.44,125.20)(260.52,127.53)(265.59,129.49)
\qbezier(265.59,129.49)(270.67,131.46)(275.75,133.10)
\qbezier(275.75,133.10)(280.83,134.74)(285.91,136.08)
\qbezier(285.91,136.08)(290.98,137.43)(296.06,138.52)
\qbezier(296.06,138.52)(301.14,139.61)(306.22,140.49)
\qbezier(306.22,140.49)(311.30,141.37)(316.38,142.07)
\qbezier(316.38,142.07)(321.45,142.78)(326.53,143.33)
\qbezier(326.53,143.33)(331.61,143.89)(336.69,144.34)
\qbezier(336.69,144.34)(341.77,144.78)(346.84,145.13)
\qbezier(346.84,145.13)(351.92,145.48)(357.00,145.75)
\color{ink}\linethickness{.6pt}
\qbezier(113.25,23.00)(194.50,85.50)(275.75,148.00)
\put(32.00,159.00){\makebox(0,0)[l]{Fraction of the outer level}}
\put(378.00,12.00){\makebox(0,0)[]{$w$}}
\end{picture}\end{center}
\noindent\textbf{Figure 1.1.} The limiting decoder profile after centering at equal odds. Its slope in $w$ is $1/4$ at the center. Changing from $w$ to the observation multiplies by $aL$ and changing from a fraction to the state multiplies by $aL$ again. This predicts the slope scale $a^2L^2/4$. Chapter~9 proves that it is also the threshold for preserving the leading cost improvement under joint redesign.
\chapterstart{The value series}{A value series and a converging choice of controllers}

\section{Problem and form of the answer}

We use the state convention of the problem statement in \cite{Ho}. Let $U,V$ be independent standard real Gaussians, $X=\sigma U$, $\sigma>0$, $k>0$. Write $f$ for the first \textbf{state} and $g$ for the second \textbf{estimate}. Minimize over measurable policies

\[
J(f,g)=\mathbb E\left[k(f(X)-X)^2+(f(X)-g(f(X)+V))^2\right].
\]

Where another convention uses weight $k_0^2$, set $k=k_0^2$. If $\sigma=0$ and $k>0$, zero controls attain zero and the visited actions must vanish almost surely. If $k=0$, the minimum is zero and the optimal pairs have $f(X)=d$ almost surely and $g(y)=d$ for almost every $y$, for an arbitrary constant $d$. Indeed, conditional on almost every state value $t$, zero loss requires $g(t+V)=t$ almost surely. Translates of Gaussian noise all have strictly positive densities, so two different such values are impossible. For a negative weight the cost is unbounded below by using matching constant states and estimates of growing magnitude.

\statement{Theorem}The finite rules below give rational numbers $v_p$ and policies $(f_p,g_p)$ for $p=1,2,\ldots$ such that, writing $J_*$ for the infimum,

\[
|v_p-J_*|\le 2^{-p},\qquad J(f_p,g_p)\le J_*+2^{-p}.
\]

The exact answer in series and limit form is

\[
J_*=v_1+\sum_{p=1}^\infty(v_{p+1}-v_p),\qquad
 (u_1^*(x),u_2^*(y))=\left(\lim_p f_p(x)-x,\ -\lim_p g_p(y)\right).
\]

The series converges absolutely. The first limit exists outside a countable set, where one may use the lower limit instead. The second converges locally uniformly. Both controls converge in mean square on actual runs coupled by the same $U,V$. A binary tree specified by finite tests describes all optimal pairs up to null sets. One explicit choice is made without assuming uniqueness or taking an unspecified subsequence.

For fixed positive rational parameters, each term and policy description takes $2^{O_{k,\sigma}(p^2)}$ bit operations or fewer. The search is large and unsuited to practical benchmark evaluation. The value and excess loss have error bounds at each step. We leave open a closed formula and a uniform effective rate of convergence to one particular optimizer.

The construction below supplements the transport formulation \cite{Wu} and finite approximation theory \cite{Saldi}. Its two ingredients are a compact parametrization by analytic coefficients and the permanent retention of earlier finite tests. Chapter~3 reduces the time needed for a given cost precision.

\section{A compact description that loses no optima}

Fix integers $B\ge 2+2\sigma$, $H\ge 2+2\sigma+2\sigma^2$. Define

\[
L(y)=2|y|+B,\quad b(y)=e^{-H(1+|y|)},\quad D=8+2B^2.
\]

Given $c=(c_0,c_1,\dots)\in[-1,1]^{\mathbb N_0}$, put

\[
d_0=1,\quad d_j=(4/\lceil\sqrt j\rceil)^j\quad(j\ge1),\qquad
 A_c(z)=\sum_{j\ge0}d_jc_jz^j,\]
\[
 g_c(y)=\operatorname{clip}_{[-L(y),L(y)]}
 \frac{A_c'(y)}{\max(b(y), A_c(y))}.
\]

The weights ensure entire convergence even for codes unrelated to probability laws. Coordinatewise convergence gives locally uniform convergence of decoders.

The zero pair costs $k\sigma^2$. For any pair doing at least as well, $F=f(X)$ satisfies $\|F\|_2\le2\sigma$. Its best decoder is the posterior mean, unique almost everywhere by squared loss. It has the above code with

\[
d_j c_j=\mathbb E[e^{-F^2/2}F^j]/j!.
\]

Maximizing the integrand in absolute value and using $j!\ge(j/e)^j$ bounds the coefficient by $(\sqrt e/\sqrt j)^j$ for $j\ge1$. Gaussian convolution gives the ratio $A_c'/A_c$ and Jensen gives $A_c(y)\ge\exp(-2\sigma |y|-2\sigma^2)\ge b(y)$. Under the posterior at $y$, the expected squared residual $(F-y)^2$ is at most its prior expectation, since the weight $\exp(-(F-y)^2/2)$ decreases with the squared residual. By Cauchy--Schwarz the posterior mean is bounded by $2|y|+2\sigma$. Thus both safeguards leave this decoder unchanged.

For any code set

\[
R_c(t)=\mathbb E(t-g_c(t+V))^2,\quad
 Q_c(x,t)=k(t-x)^2+R_c(t),\quad
 M(c)=\mathbb E\min_t Q_c(X,t).
\]

Comparison with $t=0$ gives $\min_t Q_c(x,t)\le kx^2+D$ and every minimizer satisfies

\[
|t|\le 2|x|+\sqrt{D/k}.
\]

The minimum exists by continuity and coercivity. Minimizers are ordered as $x$ increases, by adding the two optimality inequalities. The smallest choice is measurable, and the open intervals from the smallest to largest choices at ties are disjoint. Thus ties occur at most countably often. For codes converging coordinatewise, risks converge uniformly on bounded $t$ by the common linear envelope and Gaussian tails. The minimum also converges and $M$ is continuous by dominated convergence. Compactness of the code cube gives a minimizing code. Its value is $J_*$ by the posterior argument. Every optimal pair agrees almost everywhere with one obtained this way, since both best responses are forced almost everywhere and the second observation has positive density everywhere.

\section{How many coefficients suffice?}

Use rational comparisons for rational parameters. For definiteness take the least adequate integers in the successive bounds. For dyadic approximations use the left endpoint of a certified enclosure at the first working precision, clipped to zero for nonnegative data, refining until the required error is strict. With arbitrary real parameters take certified rational enclosures of the inputs and use slack in all bounds. For an unrestricted integer choose one in the open interval of length two above the lower bound. For an even cutoff search the even integers directly. Run strict feasibility tests for candidate cutoffs in parallel with increasing precision and retain the first certified choice with ties resolved by smallest index. This avoids deciding equality of reals at an integer boundary. The finite procedures then use arbitrarily precise input approximations.

At precision $p$ put $\eta=2^{-p}/32$. Choose an even integer $R\ge2$, and integers

\[
T>2\sigma R+\sqrt{D/k}+1,\qquad S=T+R,\qquad W=3T+2R+B+1.
\]

Take $T$ within two units above the right hand side. Increase $R$ until

\[
(3k\sigma^2+2D+54T^2+6B^2+36)2^{-R^2/4}<\eta .
\]

This needs $R=O(\sqrt{p+1})$ for fixed parameters. For a standard normal $Z$ the tail probability beyond $R$ is at most $2e^{-R^2/4}$ and the tail second moment at most $3e^{-R^2/4}$ by Cauchy--Schwarz and the Gaussian tail bound. Outside $|U|\le R$ use $t=0$. Inside, restrict to $|t|\le T$ and omit $|V|>R$ from the second loss. The integrand of that loss is bounded by $27T^2+12V^2+3B^2$. The total omitted loss is less than $\eta$ for any such actions, counting the entire outer $U$ tail. The restricted truncated minimum is within $\eta$ of $M(c)$, since the full minimizer lies within the allowed action interval on the interior.

Take $m\ge64(S+1)^2$. The Taylor tails after $m$, for function and derivative on $[-S,S]$, are bounded by $(m+2)2^{-m}$ each, since $d_j S^j\le2^{-j}$ for $j>m$. Bound all three norms through derivative two by

\[
K= 1+\sum_{j=0}^{m}(j+1)^2 d_j S^j +\sum_{j>m}(j+1)^2 2^{-j}.
\]

The last sum is rational by differentiating a geometric series. We have $\log_2 K=O(S^2)$ by maximizing $j\log(4S/\sqrt j)$ and using the geometric estimate already beyond $64(S+1)^2$.

Put $b_0=2^{-2H(1+S)}$, $C=b_0^{-1}+K b_0^{-2}$. Clipped division with denominator floor magnifies errors of size $\delta$ in function and derivative by at most $C\delta$. Select $m$ and then $l$ large enough that

\[
2WC\big(2(m+2)2^{-m}+K\,2^{1-l}\big)<\eta .
\]

First require the first term's contribution below $\eta/2$, then the second. Both indices are $O(p+1)$. Encode $c_j=-1+2\sum_{r\ge1}a_{jr}2^{-r}$ by bits. Inspect the rectangle $0\le j\le m$, $1\le r\le l$. Use the midpoint of each indicated interval and zero coefficients after $m$ as representative. Any two codes in that rectangle differ in decoder by less than $\eta/(2W)$ on $[-S,S]$. Consequently for every feasible truncated action rule, replacing a code by its representative changes expected truncated cost by less than $\eta$. The bound $W$ controls both residuals.

\section{Finite rational tables}

For each rectangle assignment let $g$ be its representative decoder. On $[-S,S]$ its Lipschitz constant is at most

\[
G=2+K/b_0+K(K+H)/b_0^2.
\]

This follows by differencing the quotient and using the Lipschitz bounds for maximum and clipping. On the truncated box in $(u,t,v)$ consider

\[
a(u,t)=k(t-\sigma u)^2,\qquad h(t,v)=(t-g(t+v))^2.
\]

Their sum has sup norm at most $P=k(T+\sigma R)^2+W^2$. A bound for the sum of their Lipschitz constants in the maximum metric is

\[
E=2k(T+\sigma R)(1+\sigma)+2W(1+2G).
\]

Partition each interval for $u,t,v$ uniformly with widths at most $\rho$, using midpoints. For rational parameters take the largest dyadic power $\rho\le1$ with $4E\rho<\eta$, and the least adequate cell counts. With real parameters one can instead use a strict rational upper bound on $E$ in this choice. Use the same partition for $u,v$. At each $u$ midpoint minimize over the $t$ midpoints the table

\[
a(u,t)+\sum_v w_v h(t,v),
\]

where $w_v$ is standard Gaussian mass of the cell. Average the minima with $u$ cell masses, leaving tail mass out. This order preserves the information restriction. There is one action for all noise cells in a row.

Use nonnegative dyadic lower approximations to each cell mass with total deficit below $\eta/(8(P+1))$ per axis. Approximate each $a,h$ within $\eta/8$ by dyadics and do all remaining arithmetic exactly. For instance with $N$ noise cells use the least integer $d\ge 0$ with $2^{-d}<\eta/(128N(P+1))$, using a strict rational upper bound for $P$ if necessary. Enclose each entry and mass to width below $2^{-d}$, round the lower endpoint down to $d$ binary places and clip at zero. Each deficit is less than $2^{1-d}$. Break ties by least index. A row score changes by less than $\eta/2$ from numeric errors. Outer weighting adds less than $\eta/8$ when applied to exact row minima. Subtract one table or measure at a time and use total mass at most one.

For any $u$ in a row and any allowed continuous action, replacing the action by its nearest grid point and both integration variables by midpoints costs at most $E\rho$. This also works in reverse for the selected grid action held constant within its row. Let $s_p$ be the computed average for this rectangle. The preceding estimates imply

\begin{itemize}
\item $|s_p-M(c)|\le4\eta$ for \textbf{every} code in the rectangle, by adding truncation, replacement, mesh and numerical errors.
\item The representative and its selected row policy, extended by zero first state outside the grid, cost at most $s_p+3\eta$.
\item For each fixed real $x$ eventually inside the grid, the selected action has full conditional loss under the representative within $4\eta$ of the conditional optimum. Here only the uniform noise tail, mesh and two row errors enter. Compare with the full minimizing action, which lies inside the grid interval.
\end{itemize}

There are $2^{(m+1)l}$ tables and $2^{O(p+1)}$ cells per axis. For rational parameters each cell calculation to the stated tolerance takes polynomially many bits and operations in $p+1$. Indeed each Gaussian mass can be enclosed by integrating the Taylor polynomial of $\exp(-z^2/2)$ with remainder bounded by $(R^2/2)^{q+1}/(q+1)!$ at degree $q$ in the exponent. Taking $q$ a sufficiently large multiple of $p+1$ suffices also after multiplying by interval length and cell count. Use the analogous bound for $b$ and standard rapidly convergent arctangent series for $\pi$. The reciprocal floor costs only $O(p+1)$ guard bits. The representative polynomial has rational coefficients of polynomial bit length. Dyadic rounding at the specified tolerances avoids long common denominators. This proves the complexity bound.

\section{Selecting a single optimum}

Let $v_p$ be the smallest table score at stage $p$. Then $|v_p-J_*|\le4\eta$. Keep the rectangle assignments with $s_p\le v_p+8\eta$. Every optimal code passes, in either expansion at dyadic boundaries. Every passing code has $M(c)\le J_*+16\eta$.

Order all bit positions by increasing $j+r$ then increasing $j$. At stage $p$ choose the lexicographically first assignment on the union of the first $p$ rectangles passing \textbf{all} stages through $p$. Set unspecified bits to zero when interpreting this assignment as an infinite string. The search is finite, nonempty, and still within the stated bound since the union fits in an $O(p+1)$ by $O(p+1)$ square. Use the current rectangle's representative decoder as $g_p$ and its selected row action at $u=x/\sigma$ as $f_p(x)$, setting $f_p=0$ off the grid. At cell boundaries take the leftmost incident cell. The cost bound follows from $4+8+3<32$ in units of $\eta$.

These infinite strings increase weakly in lexicographic order because constraints only accumulate. The first $h$ bits can change at most $2^h-1$ times. Every prefix stabilizes. The limiting string satisfies every finite test, so its code $c^*$ minimizes $M$. Conversely any string satisfying all the tests minimizes $M$ by the shrinking error bound. This proves the assertion about the full tree, where each level imposes its table constraint on the corresponding finite positions.

The representative codes converge coordinatewise to $c^*$ as $m,l$ tend to infinity. Thus $g_p\to g_{c^*}$ locally uniformly. At fixed $x$, comparison with $t=0$ and the conditional bound give

\[
|f_p(x)|\le2|x|+\sqrt{(D+4)/k}.
\]

The bound also holds off the grid. Conditional risks converge uniformly on this compact action interval, so every cluster point minimizes the limiting conditional risk. Outside the countable tie set this gives convergence, and at ties the lower limit is a minimizer. The common linear envelopes give mean square convergence by dominated convergence, also for $g_p(f_p(X)+V)$. Finally the error bound on $v_p$ makes the displayed telescoping series absolutely convergent.

\section{A quantitative restriction on the optimal first state}

In the monotone representative the number of jumps on $[-r,r]$ is $O_{k,\sigma}(1+r^2)$, uniformly over all optima. Away from at most that many exceptional points the first state is locally real analytic.

Indeed set $P_c(t)=kt^2+R_c(t)$. Extend the risk to an entire function by integrating $(z-g_c(y))^2$ against $(2\pi)^{-1/2}\exp(-(y-z)^2/2)$ over real $y$. The linear envelope gives a bound $C_1(1+|z|^2)\exp(|z|^2/2)$ for $P_c$, uniformly in $c$, by centering at $\operatorname{Re} z$. Cauchy's estimate on unit circles bounds its second derivative similarly with radius increased by one.

Fix $a>\sqrt{2D/k}$. The centered second difference at $0$ with step $a$ is at least $2ka^2-2D>ka^2$. Hence some $s\in[-a,a]$ has $P_c''(s)\ge k$, by the triangular integral formula. Put $b=1+a+2r+\sqrt{D/k}$. Jensen's disk formula at $s$ with outer radius $2b$ bounds the number of zeros of $P_c''$ within distance $b$ by

\[
\frac{\log\max_{|z-s|\le 2b}|P_c''(z)|-\log k}{\log 2}=O_{k,\sigma}(1+r^2).
\]

Every jump spans a disjoint open interval of state values with endpoint derivatives $P_c'=2kx$ at the jump input $x$. Both limiting endpoints minimize by continuity and the common action bound. Rolle's theorem charges a distinct zero to each jump. At a unique minimizer with nonzero second derivative the analytic implicit function theorem applies, since nearby minimizing actions converge to it. The remaining unique but degenerate minima are themselves zeros, with input determined by $P_c'/2k$. This proves the bound. It permits infinitely many jumps escaping to infinity.

\section{Certified approximations along every optimal path}

There is a stronger guarantee if one keeps all the passing assignments. For every exact optimum, at every stage there is a surviving table whose actions approximate those of that optimum with an explicit error. Along the string for the optimum no discovery of a stabilization time is necessary.

Fix an optimal code and take the representative $g_p'$ and row policy $f_p'$ of its stage rectangle. Use the monotone pointwise minimizing representative $f$ and the continuous posterior decoder $g$ of the exact optimal pair, including at null inputs. On $|x|\le\sigma R$, $f_p'(x)$ is within $8\eta$ of minimizing $Q_c(x,\cdot)$ in loss. Indeed apply the conditional row comparison and change the decoder at the two actions, using the uniform truncated comparison and the omitted Gaussian tail. Put $h=\sqrt{\eta/k}$. Comparing the action at $x$ with the exact minimizing actions at $x\pm h$ and cancelling the common risk terms gives

\[
f(x-h)-4h\le f_p'(x)\le f(x+h)+4h .
\]

For example subtract optimality of $f(x+h)$ against $f_p'(x)$ at $x+h$ from the approximate comparison at $x$ to obtain $2kh(f_p'(x)-f(x+h))\le 8\eta$.

Put $A=2(\sigma R+h)+\sqrt{D/k}+2$. On this central interval all three state functions in the sandwich are bounded in absolute value by $A$, using also the grid bound $T$ if necessary by increasing $A$ to $\max(A,T)$. Integrating $f(x+h)-f(x-h)$ over the interval gives at most $4Ah$ by translation. The density of $X$ is at most $1/\sigma$. Hence

\[
\mathbb E|f_p'(X)-f(X)|^2\le
 \mathcal E_p=2A(4Ah/\sigma+4h)+(24\sigma^2+4D/k)2^{-R^2/4}.
\]

The outer term follows from $f_p'=0$ there. The bound is also the squared first-control error.

For the second action, optimality forces $g$ to equal its posterior mean everywhere by continuity and positive output density. Its derivative is the posterior variance, by differentiating the Gaussian ratio, and so is bounded by $(|y|+2\sigma)^2$ by the residual estimate of Section 2.2. On $|U|,|V|\le R$ both second inputs lie in $[-S,S]$. There the mean squared contribution of the difference between second actions is at most

\[
2(\eta/(2W))^2+2(S+2\sigma)^4\mathcal E_p .
\]

For the complement let $Z=4\sigma |U|+2\sqrt{(D+4)/k}+2|V|+B$. Both actions have magnitude at most $Z$ by the conditional comparison and the linear envelopes. Add at most $8(\mathbb E Z^4)^{1/2}2^{-R^2/8}$ by Cauchy--Schwarz and the union bound. Thus the finite list contains approximations with effective mean square errors tending to zero for \textbf{each} optimum. Extra entries can survive at finite depth. Only paths satisfying all tests characterize actual optima.

\statement{Corollary}For computable positive parameters, if the optimal pair is essentially unique, the exact pair is computable in the mean square sense on coupled runs, without a supplied isolation margin.

Indeed every sequence chosen from the finite surviving lists converges to that pair in this metric. Otherwise extract a coordinatewise converging subsequence of representative codes. Its limit minimizes $M$ by the cost bounds and continuity. The conditional row argument of Section 2.5 gives mean square convergence along this subsequence, contradicting uniqueness and the assumed failure. Hence the list diameters tend to zero. Distances within a finite list are computable. Truncate $U,V$ with the common envelope $Z$ above, subdivide at all row boundaries, and integrate on the resulting compact boxes by the decoder Lipschitz bounds, enlarging the compact interval in Section 2.4 if needed. Boundary curves of the rows have Gaussian measure zero. For an assigned tolerance, search in parallel over levels and precisions until the certified covering radius from Section 2.7 plus an upper bound on the list diameter is below tolerance. Any entry at that level then suffices. This argument does not assume uniqueness for the general series theorem.

\chapterstart{Bit complexity}{Polynomial approximation and bit complexity}

Let $U,V$ be independent standard Gaussian variables, $X=\sigma U$ and $k,\sigma$ fixed positive rationals. In the first-state and second-estimate convention minimize, over measurable policies,

\[
J(f,g)=\mathbb E\left[k(f(X)-X)^2+(f(X)-g(f(X)+V))^2\right].
\]

Write $J_*$ for the infimum. The controls in the control formulation are $u_1=f(X)-X$ and $u_2=-g(f(X)+V)$. If the control penalty is written $k_0^2$, take $k=k_0^2$.

\statement{Theorem}For each integer $p\ge1$ one can compute a rational $v_p$ and descriptions of policies $f_p,g_p$ with

\[
|v_p-J_*|\le2^{-p},\qquad J(f_p,g_p)\le J_*+2^{-p}
\]

in deterministic bit time $2^{O_{k,\sigma}(p\log(p+2))}$. The value approximation and the description of a single policy pair each have polynomial bit length. On rational observations the policies can be evaluated to $b$ binary places in time polynomial in $p+b$ and the observation bit length. One can make the choices converge to a single optimal pair in mean square on the same Gaussian inputs even when there are several optima. A list version covers every optimum at an effective mean square accuracy given in Section 3.6. The precision bound for a single selected policy concerns cost. We do not obtain a stopping rule for distance to this selected pair.

In the notation $\varepsilon=2^{-p}$ the time bound is $(1/\varepsilon)^{O_{k,\sigma}(\log\log(4/\varepsilon))}$. The improvement over the $2^{O(p^2)}$ coefficient tables of Chapter~2 uses two facts. First, a logarithmic derivative admits a uniform relative polynomial approximation on small panels. Second, after convolution one can integrate a polynomial action minimum using only linearly many real variables. The branch description is used in the proof of the time bound. The output policy needs just one univariate polynomial minimization.

We use the singly exponential decision bound for existential formulas over the reals \cite{Ren,BPR}. All parameters are fixed throughout the bit analysis. The degree of the action polynomial, the number of variables and the number of panels must each be controlled separately.

\section{The decoder class}

Choose an integer $B\ge4+2\sigma$ and let $L(y)=2|y|+B$, $D=8+2B^2$. For any decoder with $|g|\le L$ define

\[
Q_g(x,t)=k(t-x)^2+\int_{\mathbb R}(t-g(y))^2\phi(y-t)\,dy,
\qquad M(g)=\mathbb E\min_t Q_g(X,t),
\]

where $\phi$ is the standard Gaussian density. The convolution makes the risk continuous even for a measurable decoder. The choice $t=0$ costs at most $kx^2+D$, so any minimizer has $|t|\le2|x|+\sqrt{D/k}$. The minimizers at two increasing inputs are ordered. This follows by adding the two optimality inequalities, leaving only the mixed terms $-2kxt$. Consequently the smallest minimizing choice is measurable, and the open intervals between extreme minimizers at ties are disjoint. Only countably many inputs have ties.

For any pair costing at most the zero policy's $k\sigma^2$, $F=f(X)$ has $\|F\|_2\le2\sigma$. Its best estimate given $F+V=y$ is the conditional mean

\[
g(y)=A'(y)/A(y),\qquad A(z)=\mathbb E e^{-F^2/2+zF}.
\]

This is unique almost everywhere because the observation has positive density. Weighting the prior by $e^{-(F-y)^2/2}$ cannot increase the mean of $(F-y)^2$. Indeed the covariance of a variable and a decreasing function of it is nonpositive by taking two independent copies. Thus $|g(y)|\le 2|y|+2\sigma$. Jensen gives $A(0)\ge e^{-2\sigma^2}$.

Use $d_0=1$ and $d_j=(4/\lceil\sqrt j\rceil)^j$ for $j>0$. Then $A(z)=\sum_{j\ge0}d_j c_j z^j$ with $|c_j|\le1$, since maximizing $e^{-t^2/2}|t|^j/j!$ gives at most $(\sqrt e/\sqrt j)^j$ for $j>0$. These bounds justify termwise integration by absolute convergence on compact disks. Put $\beta=2^{-\lceil4\sigma^2+2\rceil}$, so $A(0)\ge2\beta$.

There is an optimum with these properties. Indeed take a minimizing sequence no worse than the zero policy, replace the decoders by posterior means, and pass to a coordinatewise convergent subsequence of their coefficients. Functions and derivatives converge locally uniformly by the displayed weights. The positive lower bound at zero and $|A'/A|\le L$ give a uniform positive lower bound on each bounded interval by integration. The decoders therefore converge locally uniformly. The common linear envelope gives uniform convergence of risks on bounded action intervals by Gaussian tail control. The minimizing action bound and dominated convergence give convergence of $M$ to the optimum. The minimizing first response and limiting decoder attain it. Conversely every optimum may be represented by its posterior decoder and a minimizing first response.

\section{A polynomial family with room for rational rounding}

Set $\eta=2^{-p}/128$. Try even integers $R\ge2$ in increasing order. For each take the least integer $T>2\sigma R+\sqrt{D/k}+1$ and stop when

\[
(3k\sigma^2+2D+54T^2+6B^2+36)2^{-R^2/4}<\eta.
\]

Write $A_X=\sigma R$, $S=T+R$, $L_*=2S+B$, $W=T+L_*+1$. Here and below use the least adequate integers for the degree and precision lower bounds. The cutoffs are $O(\sqrt{p+1})$. Only $|x|\le A_X$ and $|t|\le T$ are used. Outside the input interval choose $t=0$. The cost outside is at most $\eta$. For any such action on the central interval the contribution of $|y|>S$ to the conditional second loss is at most $\eta$. In fact $|V|>R$ is then necessary and $(t-g(t+V))^2\le27T^2+12V^2+3B^2$. We used $\Pr(|U|>R)\le 2e^{-R^2/4}$ and $\mathbb E[U^2\mathbf{1}_{|U|>R}]\le3e^{-R^2/4}$, from the Gaussian bound and Cauchy--Schwarz.

Let
\[
\gamma=\frac{\eta}{4W},\quad
\delta=\beta\,2^{-2SL_*},\quad
\zeta=\frac{\delta\gamma}{4(1+L_*)}.
\]
Search over polynomials $A(y)=\sum_{j=0}^m d_j c_j y^j$ with $|c_j|\le1$, $A(0)\ge\beta$, and
\begin{equation}\label{e31}
|A'(y)|\le (L(y)-1)A(y)\qquad (|y|\le S).
\end{equation}
These are the admissible polynomials. Integrate the logarithmic derivative up to a putative first zero. This proves $A\ge\beta e^{-SL_*}\ge\delta$ throughout. Use the decoder $g_A=A'/A$ on this interval and zero outside.

For a reference function with $A\ge\delta$ and $|A'/A|\le L_*$, perturbations of size at most $\zeta$ in both function and derivative change the ratio by at most $2(1+L_*)\zeta/\delta\le\gamma$. Take $m\ge\max(2p+4,64(S+1)^2)$ large enough that $(m+2)2^{-m}\le\zeta/4$. This needs $m=O(p+1)$ since $\log(1/\zeta)=O(p+1)$. Beyond this cutoff $d_jS^j\le2^{-j}$, so both Taylor tails meet the tolerance. Every optimum's posterior series truncated here is admissible by the slack in \eqref{e31}. Conversely any admissible coefficient tuple may be rounded within its box to dyadics at a common mesh $2^{-l}$ with
\[
2^{-l}\sum_{j=0}^m(j+1)d_j S^j\le\zeta/4.
\]
One can take $l=O(p+1)$ by maximizing $j\log(4S/\sqrt j)$. A rounded polynomial has $A\ge\delta/2$ and $|A'/A|\le L$ on the interval. All estimates below apply to such rounded polynomials as well.

When two decoders satisfying the envelope differ by at most $\gamma$ on the central observation interval, their conditional losses at any allowed central action differ by at most $2\eta$. Indeed the central difference is at most $2W\gamma$ and each omitted nonnegative tail lies between zero and $\eta$. Thus their $M$ values differ by at most $3\eta$ after including the input tail.

\section{Polynomial risk without an action grid}

Partition $[-S,S]$ into rational panels of widths at most $1/(4L_*)$, using $O(p+1)$ panels. On a panel with left endpoint $z$ define
\[
G(y)=\frac{A'(y)}{A(z)}\sum_{i=0}^{q-1}\left(1-\frac{A(y)}{A(z)}\right)^i.
\]
The integrated log derivative bound implies $|1-A(y)/A(z)|\le e^{1/4}-1<1/2$. Hence $|G-g_A|\le L_*2^{-q}$. Choose $q=O(p+1)$ making this at most $\gamma$. This relative estimate avoids an exponentially fine partition near small denominators.

Choose nonnegative rational-coefficient polynomials $K$ and $H$ approximating $\phi$ on $[-S-T,S+T]$ and $\phi(x/\sigma)/\sigma$ on $[-A_X,A_X]$ respectively, to uniform error $\epsilon$ such that
\[
2S W^2\epsilon\le\eta/2,\qquad
2A_X(k(T+A_X)^2+W^2+2)\epsilon\le\eta.
\]
Dyadic $\epsilon$ with $O(p+1)$ bits suffices. Approximate the positive square root of each density by Taylor truncation in the negative quadratic exponent and square the result. On the stated intervals the absolute exponent is $O(p+1)$ and the remainder after degree $h-1$ in that exponent is at most its $h$th power divided by $h!$ before the constant multiplier. A sufficiently large linear $h$ works by $h!\ge(h/e)^h$. The two constant multipliers admit certified dyadic approximations in polynomial time by arctangent series for $\pi$ and bisection. Thus degrees are $O(p+1)$ and coefficient bit lengths polynomial.

Define
\[
P(t)=kt^2+\int_{-S}^S(t-G(y))^2 K(y-t)\,dy,\qquad
C_A(x,t)=kx^2-2kxt+P(t).
\]
All panel integrals are exact polynomial integrations. Although $G$ can have degree quadratic in $p$, the \textbf{action degree} of $P$ is at most $2+\deg K=O(p+1)$. Its coefficients are rational functions of the $m+1$ decoder variables. A common positive denominator is $\prod_z A(z)^{2q}$ up to a positive integer. The degree in these variables is polynomial in $p$.

On the central box $|Q_{g_A}-C_A|\le2\eta$, adding the noise tail, the ratio error $2W\gamma$ and the kernel error. In particular $0\le C_A\le k(T+A_X)^2+W^2+2$. Define
\[
I(A)=\int_{-A_X}^{A_X} H(x)\min_{|t|\le T} C_A(x,t)\,dx.
\]
Here $|I(A)-M(g_A)|\le4\eta$ by the conditional error, the input density approximation and the input tail. Moreover taking the smallest pointwise minimizer of $C_A$, extended by zero outside the input interval, gives actual total cost at most $I(A)+4\eta$ and conditional suboptimality at most $4\eta$ on the central interval.

\section{Integrating an action minimum with linearly many variables}

We show that the predicate ``there is an admissible $A$ with $I(A)\le v$'' is existential over the reals, using $O(p+1)$ variables and polynomially many polynomial tests of polynomial degree and coefficient bit length for rational $v$ of polynomial bit length. Arbitrary rational interval constraints of polynomial bit length on the coefficients are allowed.

\textbf{Admissibility.} For each of the two signs in \eqref{e31} and each half-interval we require one polynomial $F$ of degree at most $m+1$ to be nonnegative on $[a,b]$. With $n=m+1$ require
\[
(1+s^2)^n F\left(\frac{a+bs^2}{1+s^2}\right)=U(s)^2+V(s)^2
\]
as a coefficient identity for unknown polynomials of degrees at most $n$. This is equivalent by continuity at $b$ and factorization of a nonnegative univariate polynomial into conjugate factors with real roots of even multiplicity. The zero polynomial is allowed. Four such tests use linearly many variables.

\textbf{Branches.} Set $x(t)=P'(t)/(2k)$. Factor $P''$ once over the reals into linear factors and quadratics of negative discriminant times a nonzero constant. Use coefficient identities with unknown real factors, choosing monic factors and enumerating their possible counts. Treat $P''\equiv0$ separately. Let $n_0$ be the known degree bound for $P$. Use at most $n_0+3$ consecutive subintervals partitioning $[-A_X,A_X]$, with variable endpoints. Each positive-length interval $[a,b]$ can use one of the following rules.

\begin{itemize}
\item Use $t=-T$ or $t=T$ constantly.
\item Take parameters $-T\le s<r\le T$ with $x(s)=a$, $x(r)=b$. Require that no listed real root of $P''$ lies in $(s,r)$ and that $P''((s+r)/2)>0$. Use the inverse of $x(t)$ on $[s,r]$.
\end{itemize}

The second option is absent for affine $P$. Its tests use the single factor list shared by all intervals. Assign endpoints either incident rule. This makes a measurable policy. The integral contribution for the first option is a polynomial antiderivative evaluated at $a,b$. For the second it is exactly
\[
\int_s^r H(x(t))\left[kx(t)^2-2kx(t)t+P(t)\right]x'(t)\,dt .
\]
Again this is polynomial integration with a positive parameter denominator.

It suffices to require that these contributions sum to at most $v$. The integral for any such rules bounds $I(A)$ from above since $H\ge0$. In the other direction the smallest minimizing action is nondecreasing by the mixed-term argument. In the interior it satisfies $x=x(t)$, and $P''(t)\ge0$. Each root of a nonzero $P''$ can give only one such input. Each open interval on which $P''>0$ between consecutive roots or endpoints is visited on an interval of inputs by monotonicity. On that input interval the action must be the indicated inverse. Taking one-sided limits gives the endpoint equations. The two boundary actions each occupy at most one interval. This gives the asserted bound on the number of pieces, ignoring finitely many points of zero measure. In the affine case the two endpoints suffice except possibly at a single tie. Thus the existential test is exact, with no universally quantified optimality check.

\textbf{Sizes.} Clearing the common panel denominator after substitution raises it only to a polynomial power, since $\deg H$ and $\deg P$ are linear in $p+1$. Integrating in one variable divides by integers of polynomial magnitude. The formulas can be formed by products and sums of polynomially many factors of polynomial degree, using common denominators for each stage. Rational coefficients have polynomial bit lengths by the product bound on coefficient one-norms after clearing the numerical denominators. More explicitly the panel denominators use polynomially many powers of polynomial-bit constants. Subsequent composition and integration use polynomial powers of these common denominators and factorials of polynomial arguments. Dense expansion in $O(p+1)$ variables therefore takes $2^{O(p\log(p+2))}$ bit operations. A single formula can use one extra variable per interval for its integral, with the corresponding equality inside each branch alternative. One may instead enumerate the branch types separately in $3^{O(p+1)}$ cases. For each case only polynomially many tests are needed, including all interval-versus-root comparisons. The existential real decision bound for $s$ polynomial tests of degree at most $D_0$ with coefficient bitsize $\tau$ in $N$ variables is $(sD_0)^{O(N)}\tau^{O(1)}$ up to polynomial input costs. This proves the claimed time for the predicate.

\section{Value, polynomial-size policies and a convergent selection}

Let $w_p$ be the infimum of $I(A)$ over admissible coefficients. The uniform bounds and the Taylor truncation of an optimal posterior give
\[
J_*-4\eta\le w_p\le J_*+7\eta .
\]
The admissible set is compact with the uniform positive denominator bound, and $I$ is continuous there. Bisect with the preceding predicate between zero and $k\sigma^2+1$ to obtain a feasible upper endpoint $v_p$ within $\eta$ of $w_p$. Thus $|v_p-J_*|\le8\eta$.

To make the choices converge, encode each coefficient $c_j\in[-1,1]$ by the binary expansion of $(c_j+1)/2$. Order pairs $(j,r)$ of coefficient index $j\ge0$ and digit number $r\ge1$ by increasing $j+r$, then by $j$. At stage $p$ a prefix of length $p$ passes if the existential predicate with its closed coefficient intervals succeeds at $v_p+12\eta$. Every optimal posterior prefix passes in either expansion, since $m\ge p$ and truncating retains its first coefficients. Choose the lexicographically first length-$p$ string passing this test and all earlier tests on the corresponding shorter prefixes. This costs at most $p2^p$ predicate calls in addition to bisection. The zero-extended chosen strings are lexicographically nondecreasing, since restrictions accumulate. Every fixed prefix stabilizes.

For the current test with this prefix, bisect the individual coefficient intervals further, always preserving joint feasibility. When every width is at most $2^{-l}$, use the dyadic midpoints to give a polynomial $\widetilde A$. There is a single feasible witness within that mesh in all coordinates. Compute $P$ anew for $\widetilde A$. Output $g_p=g_{\widetilde A}$ and the smallest minimizer $f_p$ of its $C_{\widetilde A}$ on the action interval, extended by zero outside the input interval. The comparison with the unrounded witness $A$ gives
\[
J(f_p,g_p)\le I(\widetilde A)+4\eta
\le M(g_{\widetilde A})+8\eta
\le M(g_A)+11\eta
\le I(A)+15\eta
\le v_p+27\eta.
\]
This is within $2^{-p}$ of $J_*$. The rounded coefficients and the rational univariate polynomial $P$ have polynomial bit lengths. At a rational input the candidate actions are endpoints and real roots of a polynomial of linear degree, unless the objective is constant. Univariate root isolation, comparison of algebraic values and refinement take polynomial bit time by standard real algebraic algorithms. One can compare the costs by isolating roots of the resultant in the value variable and identifying the value at each critical point by refinement, including ties. The decoder uses rational operations only.

For convergence, extend the rounded coefficient tuples by zeros. Each coordinate converges to the real number determined by the stabilized digit string. Indeed the intervals of any fixed number of its initial digits eventually contain the coordinate, and their diameters tend to zero. The series and its derivative converge locally uniformly by the common weights. On every fixed observation interval, the logarithmic derivative bound and the positive lower bound at zero give a uniform positive denominator for sufficiently large $p$. Hence $g_p$ converges locally uniformly to a decoder $g_*$. Conditional losses converge uniformly on bounded action intervals. The pointwise $4\eta$ bound on growing input intervals yields
\[
|f_p(x)|\le2|x|+\sqrt{(D+4)/k}.
\]
Every cluster point at fixed $x$ minimizes the limiting conditional loss by comparison with every fixed action, which is eventually inside the action interval. Outside the countable tie set this forces convergence. At a tie use the lower limit. The linear envelopes give mean square convergence on coupled runs of both $f_p(X)$ and $g_p(f_p(X)+V)$ by dominated convergence. The limiting pair is optimal by the cost bounds.

In particular $v_1+\sum_{p\ge1}(v_{p+1}-v_p)$ is an absolutely convergent value series with the stated term complexity. The nested prefix test selects an optimizer without requiring uniqueness.

\section{A finite list covering all optima}

A longer prefix yields a quantitative covering theorem within the same time bound. At level $p$ use $N_p=p\lceil\log_2(p+2)\rceil$ digits instead of $p$, enforcing earlier levels on their corresponding prefixes. The largest coefficient index inspected is at most $\sqrt{2N_p}+1\le2p+4$, so it is present. List one rounded policy for every passing prefix satisfying the earlier tests. There are at most $2^{N_p}$ entries, each satisfying the cost guarantee. For every optimal pair $f,g$ one entry $F,G$ satisfies

\[
\mathbb E\left[|F(X)-f(X)|^2+|G(F(X)+V)-g(f(X)+V)|^2\right]
\le C_{k,\sigma}\,2^{-c_{k,\sigma}\sqrt{p\log(p+2)}}
\]

for effective positive constants. This is a one-sided covering guarantee. It does not assign a particular exact optimum to each finite entry.

\textbf{Matching a prefix.} Write a subscript on the cutoffs to indicate precision. Choose the entry from a prefix of the actual posterior series. Take the largest $j\le p$ such that $(m_j+l_j+2)^2\le N_p$, for sufficiently large $p$. Such $j$ is at least a positive constant times $\sqrt{p\log(p+2)}$ by the linear degree and precision bounds. This prefix fixes the first $l_j$ digits of every coefficient through $m_j$. The rounded polynomial coefficients remain in the indicated closed intervals. On $[-S_j,S_j]$ the function and derivative errors are at most $\zeta_j$ by adding the two tails and the coefficient differences bounded by $2^{1-l_j}$. The cutoffs are nondecreasing in the precision. Thus $|G-g|\le\gamma_j$ there.

At $|x|\le\sigma R_j$ both first actions lie in $[-T_j,T_j]$ for large $p$, since the bound for $F$ sharpens to $2|x|+\sqrt{(D+4\eta_p)/k}$. By Section 3.2 applied to both actions, and the conditional approximation in Section 3.3,
\[
Q_g(x,F(x))\le \min_t Q_g(x,t)+8\eta_j.
\]
Take the monotone version of $f$. Put $h=\sqrt{\eta_j/k}\le1$. Comparing the preceding bound at $x$ with optimality at $x+h$ cancels the risk terms and gives $2kh(F(x)-f(x+h))\le8\eta_j$. Repeating at $x-h$ yields
\[
f(x-h)-4h\le F(x)\le f(x+h)+4h.
\]

\textbf{A weighted estimate.} One can avoid powers of the truncation radius in the stability bound. On the central interval the squared difference of the first actions is at most
\[
C(1+|x|)\left[f(x+h)-f(x-h)+4h\right]
\]
by the linear bounds and the sandwich. Here and below $C$ denotes an effectively bounded constant depending only on the fixed parameters. Multiply by $(1+x^2)^2$ times the density of $X$. Bound the resulting weight by $C W_0(x)$ with $W_0(x)=(1+x^2)^3\phi(x/\sigma)/\sigma$. Since the bracket is nonnegative, one may integrate this upper bound over the full line. Changing variables gives
\[
\begin{aligned}
\int W_0(x)[f(x+h)-f(x-h)]\,dx
&=\int f(z)[W_0(z-h)-W_0(z+h)]\,dz\\
&\le 2h\int (2|u|+2+\sqrt{D/k})|W_0'(u)|\,du.
\end{aligned}
\]
The last integral is finite and bounded by elementary Gaussian moments. This proves a central weighted squared error of at most $Ch$.

For the true decoder, differentiation gives $g'(y)=\operatorname{Var}(f(X)\mid f(X)+V=y)\le (|y|+2\sigma)^2$ by the posterior residual estimate. On $|U|,|V|\le R_j$, therefore,
\[
|G(F(X)+V)-g(f(X)+V)|\le
\gamma_j+C(1+X^2+V^2)|F(X)-f(X)|.
\]
Squaring and integrating uses the weighted estimate and independence of $V$. On the complement, Cauchy--Schwarz and the common linear envelopes bound both squared-error contributions by $C2^{-R_j^2/8}\le C\sqrt{\eta_j}$. The total squared error is at most $C\sqrt{\eta_j}$, which gives the stated rate. All bounds concern the actual coupled observations, including the change of input to the second controller.

If the first $l_p$ digits through coefficient $m_p$ of one optimal posterior are supplied, impose those intervals directly in the level-$p$ test at $v_p+12\eta_p$. The truncation of that posterior witnesses feasibility. Applying the same comparison to the rounded output at $j=p$ gives squared error $O_{k,\sigma}(2^{-p/2})$. The preceding finite covering list requires no such information.

\chapterstart{Posterior stability}{Stability under common noise and effective selection}

We first bound the change in the \textbf{realized posterior means} of two signals observed with the same Gaussian noise. The sharp estimate also yields an effective bound on fluctuations of both controllers in the limit construction, even when there are multiple optima.

\section{A sharp modulus under common noise}

Let $F_0,F_1$ be any coupled square-integrable real signals. Let $V$ be a standard Gaussian independent of the pair. Put
\[
Y_i=F_i+V,\qquad M_i=\mathbb E[F_i\mid Y_i],\qquad
 \delta=\|F_1-F_0\|_2.
\]
Write $\omega(0)=0$ and $\omega(t)=t(1+\log_+(1/t))^{3/4}$ for $t>0$, with natural logarithms and $\log_+u=\max(0,\log u)$.

\statement{Theorem}Uniformly over the signals and their coupling,
\[
\|M_1-M_0\|_2\le256\,\omega(\delta).
\]
No smaller logarithmic power works with a universal constant, even for increasing two-valued functions of a common standard Gaussian. In particular the same upper bound holds for the quadratic Wasserstein distance between the output laws with the input Wasserstein distance in place of $\delta$, by using an optimal coupling. The logarithmic exponent is sharp also for the distance between output laws.

\subsection*{Changes bounded by one}

Suppose $|D|\le1$ almost surely, with $D=F_1-F_0$. We can assume $0<\delta\le1$. Interpolate by $F=F_0+sD$, $Y=F+V$ for $0\le s\le1$. Use the posterior functions
\[
g(y)=\mathbb E[F\mid Y=y],\quad
 b(y)=y-g(y),\quad H(y)=\mathbb E[V^2\mid Y=y].
\]
The Gaussian ratio has positive denominator everywhere. Differentiating it first at fixed observation and then along the path gives
\begin{equation}\label{e41}
g'(y)=\operatorname{Var}(V\mid Y=y)\le H(y),\qquad
 \frac{d}{ds}g(Y)
 =\mathbb E[D(1-V^2+b(Y)V)\mid Y]+Dg'(Y).
\end{equation}
Indeed the fixed-observation derivative of the likelihood is $D(y-F)$ times that likelihood. Subtracting the denominator contribution introduces $F-g(y)=b(y)-(y-F)$. All derivatives here are justified locally by bounded $D$ and Gaussian decay in the integral over the coupled signals. In particular $g$ is nondecreasing.

For $T\ge1$ there are two distinct controls on the large derivative. First, Jensen gives $\mathbb E e^{H(Y)/4}\le\mathbb E e^{V^2/4}=\sqrt{2}$. Thus
\begin{equation}\label{e42}
\mathbb E[H(Y)^2\,\mathbf 1_{\{H(Y)>T\}}]\le512e^{-T/8},
\end{equation}
using $u^2\le256 e^{u/8}$ for $u\ge0$.

Second, with $\phi$ the standard Gaussian density, uniformly in the shift $x$,
\begin{equation}\label{e43}
\int_{\{H\le T\}} g'(y)^2\phi(y-x)\,dy\le 6T^{3/2}.
\end{equation}
On the integration set $|g(y)-y|\le\sqrt T$. In each interval $[x+j,x+j+1]$, $j\in\mathbb Z$, the integral of $g'$ over the good portion is at most $1+2\sqrt T$. This follows by monotonicity, taking the first and last good points, or their limits. One more factor $g'$ costs at most $T$. The sum over these intervals of the suprema of the shifted Gaussian density is at most $2\phi(0)+1<2$ by the integral test. This proves \eqref{e43}. Bounding both factors separately by $T$ would lose the sharp exponent.

Squaring \eqref{e41} and applying conditional Jensen gives an upper bound on the squared $L^2$ norm of the derivative of
\[
6\mathbb E[D^2(1+V^4+H(Y)V^2)]+2\mathbb E[D^2g'(Y)^2].
\]
The first two terms in parentheses cost $24\delta^2$ after the factor 6 since $D$ and $V$ are independent. Where $H\le T$ the remaining terms cost at most $(6T+12T^{3/2})\delta^2$, using \eqref{e43} conditionally on the two signals. Where $H>T$ use $D^2\le1$, \eqref{e42} and conditioning on $Y$ to replace $V^2$ by $H$. This costs at most $4096e^{-T/8}$. Take $T=64(1+\log(1/\delta))$. Integration in $s$ and Cauchy--Schwarz now give $\|M_1-M_0\|_2\le 100\,\omega(\delta)$.

\subsection*{Large changes on rare inputs}

Suppose two signals agree off an event $B$ determined by the signals or by underlying randomness independent of the observation noise. Put $q=\Pr(B)$ with $0<q<1$. Their observations coincide off $B$, and conditional on $B^c$ they have a common noise regression $u(y)=\mathbb E[V\mid Y=y,B^c]$.

For either signal write $\theta(Y)=\Pr(B\mid Y)$, $w(Y)=\mathbb E[V\mid Y,B]$ and $b(Y)=\mathbb E[V\mid Y]$. Then
\[
\|b(Y)-\mathbf 1_{B^c}u(Y)\|_2^2
 =\mathbb E[\theta b^2+(1-\theta)\theta^2(w-u)^2]
 \le 3\mathbb E[\theta H]+2q .
\]
Here $\mathbb E[\theta w^2]\le\mathbb E[\mathbf 1_B V^2]=q$ and $(1-\theta)u^2\le H$. With $T=64(1+\log(1/q))$, \eqref{e42} gives $\mathbb E[\theta H]\le qT+q$. Hence the last bound is at most $200q(1+\log(1/q))$. The two approximants $\mathbf 1_{B^c}u(Y)$ coincide on the coupled space.

For general $0<\delta<1$ use the intermediate signal $F_0+D\mathbf 1_{\{|D|\le1\}}$. The first change is handled by the bounded-change argument of Section 4.1 since $\omega$ is increasing. The second has norm at most $\delta$ and is supported on a set of probability $q\le\delta^2$. If $q=0$ there is nothing to add. Otherwise use the last estimate twice and $M=Y-b(Y)$. Since $q(1+\log(1/q))$ increases for $q\le1$, the additional norm is at most
\[
\delta+2\sqrt{200}\,\delta\sqrt{1+2\log(1/\delta)}.
\]
This proves the stated bound. For $\delta\ge1$, the triangle inequality and $\|b(Y)\|_2\le1$ give $\delta+2$. The zero case is immediate.

\subsection*{Sharpness}

Take $a\ge2$, $p=(1+e^{a^2/2})^{-1}$ and an event $B$ of probability $p$ given by an upper tail of a standard Gaussian independent of $V$. Let $F_0=a\mathbf 1_B$ and $F_1=(a+1/a)\mathbf 1_B$. Then $\delta=\sqrt p/a$. Write $L(t)=1/(1+e^{-t})$. For the signal $r\mathbf 1_B$, on $B$ the realized estimate is
\[
r L(rV+(r^2-a^2)/2).
\]
On $|V|\le1/a$ the two arguments of $L$ lie in $[-1,3]$ and the second exceeds the first by at least $7/8$. Since $L'\ge1/32$ there, the estimates differ by at least $a/40$. The Gaussian interval has probability at least $1/(2a)$, so
\[
\|M_1-M_0\|_2^2\ge pa/3200=\delta^2 a^3/3200 .
\]
As $\log(1/\delta)\sim a^2/4$, this proves sharpness. These are admissible input functions, with no claim that they are optimal first states.

The same example gives sharpness for the \textbf{output laws}. For distributions on the line matching quantiles minimizes squared distance. One way to see this is to truncate both variables to bounded intervals and shift them to be nonnegative. Matching quantiles maximizes every joint upper-tail probability, hence maximizes the expected product by integration. Pass to the limit in $L^2$. The chosen input coupling is a quantile coupling, so the input distance is $\delta$.

Match the quantiles $y,y'$ of $Y_0,Y_1$. Since both posterior functions are increasing, the corresponding estimates also match quantiles. The common-noise coupling shows $y\le y'\le y+1/a$. On $a\le y\le a+1/a$ the distribution function of $Y_0$ exceeds that of $Y_1$ by at least $p/(4a)$, since the shifted component moves by $1/a$ and $\phi\ge1/4$ on $[-1/2,1/2]$. The density of $Y_1$ to the right of $a$ is at most $(1-p)\phi(a)+p\phi(0)=2p\phi(0)<p$. Therefore $y'-y\ge1/(4a)$. The two posterior log odds at these quantiles differ by
\[
a(y'-y)+(y'-a)/a-1/(2a^2)\ge1/8.
\]
Both log odds lie in $[0,3]$, since the first is $a(y-a)$ and the second is $(a+1/a)(y'-a)-1/(2a^2)$. The estimates differ by at least $a/256$. The interval for $y$ has probability at least $p/(4a)$ from the shifted component alone. Hence the squared output Wasserstein distance is at least $pa/(4\cdot256^2)$, proving the same sharp power. In particular no alternative coupling can remove the logarithmic loss.

\section{Consequence for near-optimal pairs}

Let $X=\sigma U$ with $U,V$ independent standard Gaussians, $\sigma,k>0$, and use the cost
\[
J(f,g)=\mathbb E\big[k(f(X)-X)^2+(f(X)-g(f(X)+V))^2\big].
\]
For two pairs with excesses at most $e_0,e_1$ above the global infimum, set $F_i=f_i(X)$ and $G_i=g_i(F_i+V)$. Then
\begin{equation}\label{e44}
\|G_1-G_0\|_2\le\sqrt{e_1}+\sqrt{e_0}+256\,\omega(\|F_1-F_0\|_2).
\end{equation}
Indeed every decoder can be replaced by its own conditional mean, and the saving is exactly $\|G_i-M_i\|_2^2$. Apply Theorem~4.1 and the triangle inequality. This also bounds the change in the actual second controls, which have the opposite sign. In particular an effective rate of convergence of the first states and of the excesses implies an effective rate on both actions. The bound needs no density lower bound on the observations.

\section{Uniform bounds on fluctuations of the selected sequence}

Use the tables and binary order in Sections 2.2--2.5. Measure pairs on the coupled run by the maximum of the two $L^2$ distances of the actions. The following result applies to the lexicographically selected sequence itself. It requires no assumption that this sequence has already found a prefix of an optimal code.

\statement{Theorem}For fixed positive rational parameters there is an effective bound of $2^{O_{k,\sigma}((q+1)^2)}$ on the number of successive disjoint intervals of indices containing two selected pairs at distance greater than $2^{-q}$. This includes any short initial segment. Thus for any prescribed finite test window $[j,h(j)]$, with computable integer $h(j)\ge j$, there is an effective finite search for a window of diameter less than $2^{-q}$. There is no assertion here about a last possible index of change.

Here are the table properties used. The stage $i$ has error unit $\eta_i=2^{-i}/32$, code rectangle $0\le j\le m_i$, $1\le r\le l_i$, noise cutoff $R_i$, action bound $T_i$ and residual bound $W_i$. Its selected pair has excess at most $2^{-i}$. At $|x|\le\sigma R_i$ the selected action is within $4\eta_i$ in conditional loss of optimal for that stage's decoder. Every action satisfies
\[
|f_i(x)|\le 2|x|+C,\qquad C=\sqrt{(D+4)/k},
\]
where $D$ is the common risk bound at zero. This follows by comparing with zero on the grid, and the action is zero off it. The same envelope holds for exact minimizing actions against any representative decoder.

Fix a comparison stage $t$ and omit its subscript from $\eta,m,l,R,T,W$. Let
\[
H=(m+l)(m+l+1)/2.
\]
The first $H$ bits include the whole comparison rectangle in the diagonal ordering. Choose an integer $N$ at least $t,m,l,R^2/4,1$ and large enough that $4\eta_N<k$. For $i\ge N$, the construction forces $m_i,l_i\ge i$ by its separate Taylor and coefficient error inequalities, and $R_i^2/4\ge i$ by its tail inequality. Thus every such stage includes the comparison rectangle and covers its central input interval. On that interval $|f_i(x)|\le 2|x|+\sqrt{(D+4\eta_i)/k}<T$, by the extra unit of slack in $T$.

Suppose two selected strings at indices $i,j\ge N$ agree on their first $H$ bits. Their representative decoder codes lie inside the same comparison rectangle, since the midpoint convention preserves the specified coarser intervals. For $|a|\le T$ their conditional risks differ by at most $2\eta$. The difference on $|V|\le R$ is at most $\eta$ by the decoder comparison of Section 2.3. The omitted nonnegative tails each lie in $[0,\eta]$. Both exactly minimizing actions lie in $[-T,T]$ for $|x|\le\sigma R$. Thus $f_i(x),f_j(x)$ both have conditional loss at most $8\eta$ above optimal \textbf{against the same decoder}, say $g_i$.

Let $f$ be its smallest exact minimizing response. Put $s=\sqrt{\eta/k}$ and $A=2(\sigma R+s)+C$. For either approximate response $a$ the two comparisons at $x$ and $x+s$ give
\[
2ks(a-f(x+s))\le 8\eta.
\]
The other comparison gives $a\ge f(x-s)-4s$. Consequently
\[
|f_i(x)-f_j(x)|\le f(x+s)-f(x-s)+8s.
\]
The right side has integral under the input law on the central interval at most $4As/\sigma+8s$, by translation of the integrals and the Gaussian density bound. The difference on the left is bounded by $2A$. Using the common envelope on the tails gives
\[
\|f_i(X)-f_j(X)\|_2\le r_t,\qquad
 r_t^2=2A(4As/\sigma+8s)+(96\sigma^2+16C^2)2^{-R^2/4}.
\]
Indeed the squared difference outside is at most $32\sigma^2 U^2+8C^2$. Thus \eqref{e44} bounds both action distances by
\[
b_t=2^{1-N/2}+256\,\omega(r_t).
\]
For fixed parameters $R=O(\sqrt{t+1})$, hence $r_t=O((t+1)^{1/2}2^{-t/4})$ and $b_t=O((t+1)^{5/4}2^{-t/4})$. All bounds are effective. One can take the least $N$ satisfying the given conditions. To select $t$, use upper enclosures of $b_t$ of width at most $2^{-t}$ until below the desired tolerance. This needs $t=O_{k,\sigma}(q+1)$.

The infinite strings obtained by filling unspecified bits with zeros are lexicographically nondecreasing. At a given stage such a string is the least extension satisfying the tests so far, and subsequent tests only remove possibilities. The first $H$ bits therefore change at most $2^H-1$ times. Any interval beginning at or after $N$ containing two pairs farther apart than $b_t$ must include such a change. This proves the fluctuation bound $N+2^H$ since $m,l=O(t+1)$.

For the window assertion choose $b_t<2^{-q-1}$ and form successive disjoint windows by starting the next at one beyond the preceding end. Among the first $N+2^H+1$ windows one has diameter at most $2^{-q-1}$. Distances on finite lists are computable by Gaussian truncation and quadrature, subdividing at the row boundaries. Approximating the diameters with error below $2^{-q-3}$ suffices to identify a window certifiably below $2^{-q}$. This procedure allows later departures from the window.

\section{What can be selected effectively?}

Here computable means computable in mean square on the coupled Gaussian space, with a prescribed error, for computable positive parameters. The representation uses simple functions on rational boxes, which are dense in this space. A computable first state of an optimal pair is enough to compute both controls. Indeed approximate it in $L^2$ by simple functions of $U$. Their laws are finite, with computable Gaussian weights. Their posterior means on the coupled run are computable by the finite Gaussian ratio, truncating the noise and using the largest absolute signal value to bound the tails. Theorem~4.1 transfers the approximation to the exact posterior. Conversely the first control determines the first state by adding $X$.

\textbf{Isolated optima.} Every isolated optimal pair is computable, even if other optima exist. This is nonuniform in the choice of isolated point. In particular a nonempty countable set of optima has at least one computable member. If there are finitely many optima each is computable in this sense.

To justify these statements, keep the full finite lists of surviving table pairs. Their covering radii for the true optimal set tend effectively to zero by Section 2.7, or by its first-state bound combined with \eqref{e44}. Every sequence of list members with indices tending to infinity has a subsequence converging to an optimum. In fact extract a coordinatewise converging subsequence of decoder codes. The risks converge uniformly on compact action sets and the limiting code is minimizing by the vanishing excess and continuity of the minimized value. The common envelope and the conditional row estimate force first-state convergence in $L^2$ since ties for the limiting response occur at most countably often. Equation \eqref{e44} then gives convergence of the second action. The same compactness argument with exact minimizing codes proves that the optimal set is compact.

Fix a computable center and rational radius of an open ball containing the isolated optimum and no other optimum in its closure. Such a ball exists by density. At stage $i$ retain members with estimated distance to the center at most the radius, using errors at most $2^{-i}$. For all sufficiently large $i$ the list contains an approximant within the stated covering radius of the isolated point. Its diameter tends to zero by the subsequence argument. To avoid an unknown starting index, fix also a positive rational margin smaller than the distance of the chosen optimum to the boundary. Use only indices where the covering radius plus estimation error is below this margin. One can now search until the covering radius plus a certified upper bound on the retained diameter is below the requested error. The extra fixed data need not be recognizable from the parameters. A nonempty countable compact metric space has an isolated point by the Baire category theorem.

\textbf{Without isolation.} The binary tests give an infinite recursive binary tree. At length $n$ impose all tests among stages $1,\ldots,n$ whose required positions lie inside the prefix. Infinite paths are precisely the passing strings. Relative to the halting problem one can choose the least infinite path by deciding at each prefix whether its zero child has a finite subtree. Finiteness is detected by searching for an empty level. The path gives an effective mean square name by using its own stage rectangles and the certified radii.

One can even choose a \emph{low} path, meaning that its own oracle halting problem is computable from the ordinary halting problem. For completeness, apply the low basis argument of Jockusch and Soare \cite{JS}. At step $e$ restrict the current tree by excluding any string witnessing that oracle program $e$ halts on input $e$ within the string length and consulting only bits in the string. The restricted tree is recursive. With the halting oracle check whether it remains infinite. If so retain the restriction, otherwise retain the preceding tree. Compactness gives a common path through all retained trees. The decision at step $e$ tells exactly whether the program halts along this path, so the path is low. The corresponding optimizer has a mean square name computable from that path.

These results give distinct guarantees. Finite cost certificates and bounded fluctuations require no oracle. Choosing the least exact path to prescribed accuracy is justified with a halting oracle. Isolation gives computability for that optimizer with suitable finite identifying data. No step proves that an unperturbed Gaussian problem has only countably many optima, or that an oracle is necessary.

\chapterstart{Tests for policy accuracy}{Nested polynomial tests for policy accuracy}
\label{nested}
A finite list covering all optimizers can have many entries. We give a way to certify a small diameter without computing the list. The underlying observation is that every Taylor truncation of a given optimal posterior shares its coefficients with every longer truncation. Enforcing this consistency at geometrically spaced levels costs only a constant factor in the number of real variables.

\section{A shared vector of coefficients}
Use Chapter~3, including its precision unit $\eta_p=2^{-p}/128$, with fixed positive rational parameters. Choose the degree and rounding cutoffs nondecreasing by taking running maxima. Let $p_n=2^n$ for $n\ge0$. For a vector $c$ write
\[
 A_i(c;y)=\sum_{j=0}^{m_{p_i}}d_jc_jy^j .
\]
Let $\mathcal K_n$ consist of vectors in the coefficient cube through $m_{p_n}$ satisfying, for every $0\le i\le n$,
\begin{enumerate}
\item $A_i$ is admissible on the observation interval of stage $p_i$,
\item $I_{p_i}(A_i)\le v_{p_i}+12\eta_{p_i}$.
\end{enumerate}
Here the subscript on $I$ indicates that the polynomial kernels, panels and truncations of that stage are used. Extend these sets to the full cube by leaving later coordinates free. They are nonempty nested compact sets. In fact the truncations of each optimal posterior meet the tests by the error bounds of Chapter~3. Every infinite vector in their intersection gives an optimal decoder. Its series $A$ and derivative are the local uniform limits of the truncations, $A(0)\ge\beta$, and integration of the logarithmic derivative gives a local positive floor. Thus $A'/A$ is the local uniform limit of the truncated decoders. The envelope and the minimizing-action bound imply convergence of $M$, and the cost tests force the limit to equal $J_*$. The series itself may have an arbitrary allowed normalization.

\begin{proposition}
Feasibility of $\mathcal K_n$ with extra rational coefficient box constraints of polynomial bit length in $p_n$ can be decided in $2^{O_{k,\sigma}(p_n\log(p_n+2))}$ bit operations. The bound holds also for two copies and a polynomial number of additional polynomial sign tests of polynomial degree and bit length with $O(p_n)$ extra variables.
\end{proposition}
\begin{proof}
Use the same coefficient variables in all tests. All other variables in Section~3.4 can be fresh for each stage. Their number is at most a constant times $\sum_{i=0}^n(p_i+1)=O(p_n)$. If branch types are enumerated, the product of the counts is still singly exponential in $p_n$. Apply the same decision bound as for a single stage. The bisections producing the thresholds are performed first and obey the same overall bound.
\end{proof}

One may therefore impose a long prefix without testing all possible prefixes. Use the diagonal order of Chapter~2. At level $n$ choose the first $N_n=\lfloor p_n^2/2\rfloor$ bits greedily. Try zero in the next position and keep it whenever the resulting closed intervals intersect $\mathcal K_n$. Otherwise choose one. All mentioned coefficients are present since $m_{p_n}\ge2p_n+4$. Both choices at a binary endpoint are legitimate. A compatible vector exists after every step. Complete by the joint rounding procedure of Section~3.5 inside the resulting intervals.

\begin{corollary}
For precision $p$ use the first level with $p_n\ge p$. The rounded output meets both cost bounds of Theorem~3.1 within the same asymptotic running time. Its actions converge in mean square. At most $2^{O_{k,\sigma}((q+1)^2)}$ successive disjoint intervals contain fluctuations larger than $2^{-q}$ in the coupled metric of Section~4.3.
\end{corollary}
\begin{proof}
The cost and evaluation assertions use just the last stage. Each earlier test is retained on the same coefficients. Thus the chosen prefixes padded by zeros are lexicographically nondecreasing. For any fixed prefix length the corresponding closed intervals eventually stabilize. Coordinate convergence and the proof of Section~3.5 apply.

For the quantitative assertion fix a comparison precision $t$ and a prefix of length $(m_t+l_t+2)^2$. Once $p_n$ is above a sufficiently large effective multiple of $t+1$, this prefix is present. Two rounded vectors agreeing in those prefix intervals give decoders differing by at most $\gamma_t$ on $[-S_t,S_t]$. Indeed the two series tails and coefficient differences are bounded exactly as in Section~3.6, using the lower floor for a rounded polynomial if needed. To make the floor explicit, either rounded polynomial has value at zero at least $\beta-\zeta_{p_n}/4\ge\beta/2$ and log derivative bounded by $L(y)$ there and throughout the comparison interval. Its floor on that interval is at least $(\beta/2)e^{-S_t L_{*,t}}\ge\delta_t$ since $S_t L_{*,t}$ is large. The comparison estimate therefore applies on the smaller box.

Each of the two first actions is within $8\eta_t$ of minimizing against the same decoder on the smaller input box, by Section~3.6. The exact minimizing response to that decoder is monotone. The sandwich of Section~4.3 with $s=\sqrt{\eta_t/k}$ bounds the first distance by $O(\sqrt{t+1}\,2^{-t/4})$, and \eqref{e44} bounds both distances by $O((t+1)^{5/4}2^{-t/4})$. All constants follow from the displayed bounds of those sections. Choose $t=O_{k,\sigma}(q+1)$ as there. Counting early terms and the possible changes of the comparison prefix gives the result.
\end{proof}

\section{An a posteriori stopping test}
For a requested comparison precision $t$, try levels with $p_n\ge t$ and $4\eta_{p_n}<k$. Ask whether there exist $c,c'\in\mathcal K_n$ and $|y|\le S_t$ with
\begin{equation}\label{spread}
 |A_n'(c;y)A_n(c';y)-A_n'(c';y)A_n(c;y)|
 >\tfrac12\gamma_t A_n(c;y)A_n(c';y).
\end{equation}
Primes differentiate the observation argument. This uses two copies of the feasibility formula and one real variable. It is invariant under positive rescaling of either polynomial. Increase the starting level if necessary so that $2\gamma_{p_n}\le\gamma_t/2$.

\begin{theorem}\label{stop}
A negative answer to \eqref{spread} certifies simultaneous proximity of the rounded output to every optimizer. More precisely, with
\[
 s=\sqrt{\eta_t/k},\quad C_0=\sqrt{(D+4)/k},\quad
 A_0=2(\sigma R_t+s)+C_0,
\]
define
\[
 r_t^2=2A_0(4A_0s/\sigma+8s)
       +(96\sigma^2+16C_0^2)2^{-R_t^2/4}.
\]
Then the first action distance is at most $r_t$ and the second at most $2^{-p_n/2}+256\omega(r_t)$. If the optimal pair is unique up to null changes, for every fixed $t$ the answer is eventually negative.
\end{theorem}
\begin{proof}
Take a witness to the rounded box and the truncation of any optimal posterior. Rounding one and restoring the Taylor tail of the other each costs at most $\gamma_{p_n}$ on the comparison interval. Thus their resulting decoders differ by at most $\gamma_t$. At any allowed action the conditional risks differ by at most $2\eta_t$. Comparing the output action with an exact optimal action costs at most $4\eta_{p_n}+4\eta_t$ in conditional loss. Both are inside $[-T_t,T_t]$ on the comparison input interval by the extra unit in $T_t$. Apply the translation estimate of Section~4.3 and then \eqref{e44}.

If affirmative answers persisted along a subsequence, compactness would give two coordinatewise limits in the intersection and a limiting $y$ in the comparison interval. The two log derivatives converge locally uniformly by the same positive floor argument. Their limiting difference has magnitude at least $\gamma_t/2$. Each limit is an optimal decoder, and equality almost everywhere of continuous optimal versions implies equality everywhere since the observation density is positive. This contradicts uniqueness.
\end{proof}

The test provides a certificate whenever it succeeds, including instances where several optima are close at the requested resolution. Deciding that it will succeed at every resolution would require additional information. Its bit estimate concerns one attempted level. It does not bound the first successful level in terms of $t$.

\chapterstart{Recurrent jumps}{Large jumps on both tails}

\section{Statement}

Let $X\sim N(0,\sigma^2)$ and $V\sim N(0,1)$ be independent. Write $f$ for the state after the first action and $g$ for the second estimate. Minimize
\[
\mathbb E\{k(f(X)-X)^2+(f(X)-g(f(X)+V))^2\}
\]
over measurable policies. Our $k$ is the \textbf{weight}, so a convention using a squared parameter takes its square here. Use a monotone representative of any optimum, with jump size $f(x+)-f(x-)$ independent of the convention at the point.

\statement{Theorem}Suppose $\sigma>1$ and
\begin{equation}\label{e61}
0<k\le q_0(1+q_0)^2,\qquad q_0=\sqrt{1-\sigma^{-2}}.
\end{equation}
There are constants $A>1$, $\delta>0$ and $r_0<\infty$ depending only on these parameters such that for every optimum and \textbf{every} $r\ge r_0$, each of $[r,Ar]$ and $[-Ar,-r]$ contains a jump of size at least $\delta r$.

In particular each tail of the law of $f(X)$ has gaps of size comparable to their distance from the origin at bounded successive scale ratios. There are at least order $\log R$ jumps up to distance $R$ on each side. Continuous encoders, even ones with gains oscillating forever, cannot be optimal under \eqref{e61}. For example, the usual $\sigma=5$ and weight $0.04$ are included, since the right side of \eqref{e61} exceeds $3.8$.

Section 6.8 extends the conclusions to sufficiently small positive weights for each $\sigma>1/2$.

The proof builds on the transport viewpoint \cite{Wu} and the tail comparison in Lemma 4 of the first version of Lu and Li \cite{LuOne}. That version studies the failure of limiting gains. Our proof allows arbitrarily steep continuous transitions and moves the comparison to a limit of rescaled output likelihoods. We do not use their linear optimality boundary or their gain theorem. The region \eqref{e61} is sufficient, with no claim of sharpness or priority. 

\section{Best responses and compactness under scaling}

The argument applies to any optimal pair. Existence can be obtained from the compact posterior description in Chapter~2. We recall the ingredients so the structural assertion does not depend on any approximation algorithm. Put $F=f(X)$. Comparison with zero gives $\|F\|_2\le2\sigma$. The second action must be the posterior mean, uniquely up to null sets. Use its smooth version
\[
g(y)=\frac{\mathbb E[F e^{-(y-F)^2/2}]}{\mathbb E[e^{-(y-F)^2/2}]}.
\]
Differentiation gives the posterior variance as derivative, hence monotonicity. The posterior second moment of $F-y$ is at most its prior second moment since the weight decreases in $(F-y)^2$. Thus $|g(y)|\le2|y|+2\sigma$.

Define $R(t)=\mathbb E(t-g(t+V))^2$. It is smooth by Gaussian convolution and $0\le R(t)\le C(1+t^2)$ with $C$ depending only on the parameters. Choose the largest minimizer of $k(t-x)^2+R(t)$ at every $x$. Coercivity gives compact minimizing sets. Adding the inequalities for two inputs shows all choices are ordered, hence measurable, with at most countably many ties by disjointness of their open spans. The largest choice is right continuous by local compactness and continuity of loss. Strict increase follows since the derivative equation for a fixed minimizing $t$ determines $x$. Optimality forces agreement almost everywhere with this representative.

For fixed constants $c>0,C_1<\infty$ depending only on $k,\sigma$ we have
\begin{equation}\label{e62}
|f(x)|\le2|x|+C_1,\qquad f(x)\ge c x-C_1\quad(x\ge0),
\end{equation}
and the reflected bounds for negative $x$. The first follows by comparison with zero. For the second, trying $t=kx/(k+C)$ gives cost at most $kC x^2/(k+C)+C$. Use the first loss alone as a lower bound. This also proves unboundedness of the range in both directions.

Suppose the positive-tail conclusion fails. For each integer $j\to\infty$ one can choose an optimum $(f_j,g_j)$ and a scale $r_j\to\infty$ so that the jumps of
\[
a_j(x)=f_j(r_j x)/r_j
\]
on any fixed compact subinterval of $(0,\infty)$ tend uniformly to zero. Indeed apply failure with $A=j^2$, required size equal to the starting radius, and starting radius at least $j$. Take $r_j$ equal to $j$ times that radius. Write $b_j(y)=g_j(r_j y)/r_j$, $F_j=f_j(X)$. Put
\[
E_j(y)=-2r_j^{-2}\log\mathbb E e^{-(r_j y-F_j)^2/2},\qquad
 R_j^*(t)=\mathbb E(t-b_j(t+V/r_j))^2 ,
\]
\[
C_j(x)=\min_t\{k(t-x)^2+R_j^*(t)\}.
\]
The logarithmic cost $E_j$ has derivative $2(y-b_j(y))$ and $E_j(0)\to0$ by Jensen. Also $C_j(0)\to0$ and the common envelope \eqref{e62} makes $C_j$ locally equi-Lipschitz by comparing minimizers. By compactness and monotone subsequence selection we can take
\[
E_j\to E,\qquad C_j\to C_*,\qquad a_j\to a,\qquad b_j\to b,
\]
the first two locally uniformly and the last two at continuity points of the monotone limits. Both monotone limits have value zero at zero and $a$ obeys \eqref{e62} without the additive constant. On positive arguments they are nonnegative. We have
\[
E(y)=2\int_0^y(v-b(v))\,dv.
\]
For $y>0$, $E(y)>0$. On $|X|<r_j y/4$ the upper bound in \eqref{e62} makes $|r_jy-F_j|\ge r_jy/3$ eventually. The complementary event has exponentially small probability in $r_j^2$.

\section{The limiting convex function and the output law}

For $t>0$ put
\[
P(t)=\sup_{x\in\mathbb R}\{C_*(x)-kx^2+2kxt\},\qquad H(t)=P(t)-kt^2.
\]
The same supremum with $C_j$ defines $P_j$. The quadratic trial bound from \eqref{e62} shows the supremum is reached in a common bounded interval of $x$ for bounded $t$. Thus $P_j\to P$ locally uniformly, including at zero. The functions $P_j$ are convex and lie below $kt^2+R_j^*(t)$, with equality at $t=a_j(x)$ and supporting slope $2kx$. Also $P(0)=0$ by the zero trial and $C_*(0)=0$.

Write
\[
U_j(t)=\inf\{x:a_j(x)\ge t\}.
\]
These increasing functions are locally bounded uniformly by \eqref{e62}. The assumed small jumps imply $a_j(U_j(t))\to t$ for every $t>0$, because the crossing input stays in a compact positive interval. Therefore any cluster value of $2kU_j(t)$ is a supporting slope of $P$ at $t$. Define $U=P'_+/(2k)$, the right derivative divided by $2k$. At every continuity point of $U$ we have $U_j(t)\to U(t)$, and
\begin{equation}\label{e63}
P(t)=2k\int_0^t U(s)\,ds,\qquad t/2\le U(t)\le t/c.
\end{equation}
At every continuity point of $b$, the same crossing actions give, by dominated convergence,
\begin{equation}\label{e64}
H(t)=(t-b(t))^2.
\end{equation}
Here one uses that $b_j(y_j)\to b(t)$ whenever $y_j\to t$ by monotonicity. In particular $H\ge0$ everywhere. For every $x>0$ there is some $s>0$ such that
\begin{equation}\label{e65}
C_*(x)=k(s-x)^2+H(s).
\end{equation}
Indeed take a cluster value of $a_j(x)$ and use the contact equality for $P_j$. For any other $s$ the right side is at least $C_*(x)$.

Two likelihood comparisons will be needed. At a continuity point $y>0$ of $b$, put $s=b(y)$. Whenever $0<v<s$ is a continuity point of $U$,
\begin{equation}\label{e66}
E(y)\ge (y-s)^2+U(v)^2/\sigma^2.
\end{equation}
For the proof, under the posterior tilted by $\exp(-(r_j y-F_j)^2/2)$ the random variables $F_j/r_j$ concentrate at $s$. Indeed their normalized logarithmic moment generating functions at speed $r_j^2$ converge at parameter $\lambda$ to
\[
\lambda y+\lambda^2/2-\tfrac12(E(y+\lambda)-E(y)),
\]
whose derivative at zero is $s$. Exponential Markov inequalities with small positive and negative $\lambda$ prove concentration. Restrict the expectation defining $E_j$ to $|F_j/r_j-s|<\epsilon<s-v$. This keeps a fraction tending to one and forces $X/r_j\ge U_j(v)$. The upper Gaussian tail bound and then $\epsilon\downarrow0$ give \eqref{e66}.

Conversely, for continuity points $0<v<w$ of $U$ with $U(v)<U(w)$,
\begin{equation}\label{e67}
E(y)\le U(v)^2/\sigma^2+\max\{(y-v)^2,(y-w)^2\}.
\end{equation}
Indeed use $U_j(v)<X/r_j<U_j(w)$ in the expectation. The state then belongs to $[v,w]$ in rescaled units. The Gaussian probability has negative logarithm times $2/r_j^2$ tending to $U(v)^2/\sigma^2$, by integrating on fixed subintervals arbitrarily near the lower endpoint.

\statement{Lemma}The limiting decoder is continuous and $0\le b(y)\le y$ for $y>0$.

First take a continuity point with $s=b(y)>y$. Equations \eqref{e66} and \eqref{e67} force $U$ constant on $(y,s)$. Otherwise choose $y<v<w<s$ in \eqref{e67} with a strict increase and use the same $v$ in \eqref{e66}, an impossibility. Choose the right-continuous version of $b$. If $b(y)>y$ anywhere, the same strict inequality holds just to the right. Let $z$ be the first subsequent point with $b(z)\le z$, or infinity. Right continuity gives $b(z)\le z$ when finite. On $(y,z)$ the function $U$ is locally constant. Indeed at each point $w$ there one has $b(w-)\ge w$. Equality would imply $H(w)=0$ by the left limit in \eqref{e64}, and hence $b(w)=w$ by the right limit, impossible. Thus some continuity point just left of $w$ has image greater than $w$, and the preceding flat interval contains $w$. Consequently $U$ is constant on the whole interval. By \eqref{e63}, $z$ is finite. Monotonicity then gives $b(z)=z$ and $H(z)=0$.

On $(y,z)$, $H$ is an affine function minus $kt^2$ by \eqref{e63}, strictly positive there by \eqref{e64} and its one-sided limits. Such a function vanishing at $z$ is bounded below by a positive multiple of $z-t$ near $z$ from the left. Yet $t<b(t)\le z$ implies $H(t)\le(z-t)^2$ at continuity points, a contradiction. Thus $b\le y$. Taking one-sided limits in \eqref{e64} now forces the two limits equal at every point, proving the claim.

\section{Moving a rare input interval}

For $x,y>0$ with $x^2/\sigma^2<E(y)$, optimality gives
\begin{equation}\label{e68}
C_*(x)\le k(y-x)^2.
\end{equation}
Indeed change the state to $r_j y$ for all $X$ in the interval $I_j=[r_j x,r_j x+1/r_j]$. Change the decoder to $r_j y$ whenever its observation lies within $\epsilon r_j$ of that value. Choose $\epsilon>0$ small so $E$ stays strictly above $x^2/\sigma^2$ throughout the closed scaled observation interval. Under the old law the observation density at $r_j v$ is $(2\pi)^{-1/2}\exp(-r_j^2 E_j(v)/2)$. The uniform convergence therefore bounds the old probability of that interval by $o(\mathbb P(X\in I_j))$, since the latter has rate $x^2/\sigma^2$ on the negative logarithmic scale $2/r_j^2$.

Outside $I_j$ only the decoder change can increase cost. When $|F_j|\le B r_j$ its increase is at most $(B+y)^2r_j^2$ on the observation interval. For $|F_j|>B r_j$ the expectation of $(F_j-r_j y)^2$ is $o(r_j^2\mathbb P(X\in I_j))$ for sufficiently large fixed $B$, by \eqref{e62} and the Gaussian tail. On $I_j$ the new second loss vanishes except for $|V|>\epsilon r_j$, with conditional expectation $o(r_j^2)$ by the decoder bound. After division by $r_j^2\mathbb P(X\in I_j)$ the old cost on the input interval tends to $C_*(x)$ by local uniform convergence and the new cost to $k(y-x)^2$. This proves \eqref{e68}, also with equality in its hypothesis by continuity from below.

Consequently $E(y)\le y^2/\sigma^2$. If strict reverse inequality held on an interval, \eqref{e68} would imply $C_*(x)=0$ throughout that interval. By the first loss term this forces $a_j(x)\to x$ pointwise there. On any smaller closed interval convergence is uniform by monotonicity. Taking $X/r_j$ in a short interval starting at $y$ inside that region, the likelihood estimate as in \eqref{e67} then gives $E(y)\le y^2/\sigma^2$ on shrinking the interval.

\section{The extremal scale}

Write
\[
L=\sup_{y>0}E(y)/y^2,\qquad q=\sqrt{1-L},\qquad
 z=\sigma\sqrt L,\qquad M=z/q.
\]
We have $0<L\le\sigma^{-2}<1$. The continuous nondecreasing $b$ is unbounded, since otherwise $E(y)/y^2\to1$. For every $s>0$ choose $y$ with $b(y)=s$. From \eqref{e66},
\[
U(v)^2/\sigma^2\le Ly^2-(y-s)^2\le Ls^2/(1-L)
\]
for continuity points $v<s$. Letting $s$ decrease to an arbitrary $v$ and using monotonicity gives $U(v)\le Mv$ everywhere. In particular $M\ge1$ by $P(t)\ge kt^2$ and \eqref{e63}.

There are scales $t_i>0$ with
\[
E(t_i)/t_i^2\longrightarrow L,\qquad H(t_i)/t_i^2\longrightarrow L^2.
\]
Indeed maximize $E(e^u)e^{-2u}-i^{-1}\sqrt{1+u^2}$ on the real line and let $t_i$ be the exponential of a maximizing argument. The first limit follows by comparison with each fixed $u$. The logarithmic derivative of $E(t)/t^2$ with respect to scale, meaning $t(d/dt)(E(t)/t^2)$, has absolute value at most $1/i$ there. Since $E'(t)=2(t-b(t))$, \eqref{e64} gives the second limit.

Take $t=t_i$, $x=\sigma\sqrt{E(t)}\le t$, and choose $s$ from \eqref{e65}. By \eqref{e68},
\[
k(s-x)^2+H(s)\le k(t-x)^2.
\]
Thus $s\le t$. Using \eqref{e63} and $U(v)\le Mv$ between $s$ and $t$ gives
\[
\begin{aligned}
 H(t)&\le H(s)+k(M-1)(t^2-s^2)\\
 &\le k\{2(Mt-x)(t-s)-M(t-s)^2\}\\
 &\le k(Mt-x)^2/M .
 \end{aligned}
\]
In fact $z<1$. Otherwise $x/t\to1$ and $0\le t-s\le2(t-x)$, so the middle line divided by $t^2$ tends to zero, contradicting $L>0$.

Taking limits in the last inequality now gives
\[
L^2\le k M(1-q)^2,\qquad
 k\ge\frac{(1+q)^2}{M}=\frac{q(1+q)^2}{z}
 > q_0(1+q_0)^2,
\]
since $z<1$ implies $q>q_0$. This contradicts \eqref{e61}. Reflection gives the same result on the negative tail. For the support assertion, strict monotonicity and a positive source density put both limiting endpoints of each jump in the support and leave the open intervening interval disjoint from it. The bounds in \eqref{e62} place those endpoints at comparable distance from the origin. Applying the result to disjoint intervals starting at $r_0 A^{2j}$ proves the logarithmic lower bound. \hfill\(\square\)

A slightly stronger necessary condition for the hypothetical sequence of small jumps follows from the middle inequality. Along a subsequence let $d$ be the limit of $(t-s)/t$. Then $0\le d\le2(1-z)$ and
\[
(1-q^2)^2\le k M\big(2(1-q)d-d^2\big).
\]
One can therefore test a larger sufficient parameter region by excluding this inequality with $q,z>0$, $z^2=\sigma^2(1-q^2)$, $q\le z<1$ and $M=z/q$. These are polynomial tests after clearing positive denominators.

\section{Decoder transitions and complex poles}

Use the canonical posterior mean, and continue it meromorphically as
\[
g(z)=A'(z)/A(z),\qquad A(z)=\mathbb E\exp(zF-F^2/2).
\]
Here $A$ is entire by the Gaussian weight. Its zeros give simple poles of $g$ with residues equal to their multiplicities.

\statement{Corollary}Under \eqref{e61}, for some fixed $B>1$, every sufficiently large interval $[r,Br]$ contains a subinterval of length comparable to $1/r$ on which $g'$ is comparable to $r^2$. For each fixed $1\le p<\infty$,
\[
\int_r^{Br}|g'(y)|^p\,dy\asymp r^{2p-1}.
\]
For a sufficiently large fixed $K$, the number of poles satisfying $1\le\operatorname{Re} z\le R$ and $|\operatorname{Im}z|\le K/\operatorname{Re} z$ is of order $\log R$, even counting with residue weights. No poles occur for $|\operatorname{Im}z|<c_0/(1+|\operatorname{Re}z|)$ for a uniform $c_0>0$. All these conclusions hold also on reflection. In addition, the number of jumps with size at least $\gamma |x|$ on either tail between absolute inputs $1$ and $R$ is of order $\log R$ for sufficiently small fixed $\gamma>0$.

\headword{Proof.} The last assertion follows from Theorem~6.1 and an upper bound on each dyadic interval by total variation and \eqref{e62}. For the decoder, the posterior variance $g'(y)$ is bounded above by $(|y|+2\sigma)^2$ by Section 6.2. We first show that $g(y)\ge c_1y$ for sufficiently large positive $y$, uniformly in the optimum. Fix a sufficiently small $\lambda>0$ and restrict $X$ to $[\lambda y,\lambda y+1]$. Then \eqref{e62} gives $c\lambda y/2\le F\le y$ for large $y$, using the constant $c$ there. Hence
\[
\log A(y)\ge (c\lambda/4-\lambda^2/(2\sigma^2))y^2-O(y+1).
\]
The coefficient can be made positive. Convexity of $\log A$ and $A(0)\le1$ give the claim.

Take a gap $(a,b)$ furnished by Theorem~6.1, with $a,b,b-a$ all comparable to $r$. The strictly increasing decoder crosses the middle half of this gap at arguments comparable to $r$ by its two-sided growth. Throughout the crossing the posterior has no mass in the gap, so its variance is at least $(b-a)^2/16$. The derivative upper bound shows the crossing has length comparable to $1/r$. Adjust the input starting radius by a fixed factor and enlarge $B$ to place the whole crossing inside $[r,Br]$. This proves the integral lower bound. The upper bound uses $\sup |g'|^{p-1}$ times total variation.

For any real $y$, the normalized $A(y+i\tau)/A(y)$ is the characteristic function of the posterior. Centering and taking real parts gives the lower bound $1-\tau^2g'(y)/2$ on its modulus, proving the zero-free region. To see that the scale is attained, choose $y$ in the preceding crossing and put $D(z)=A(y+z/r)/A(y)$. From the real linear bound on $g$ and $|A(w)|\le A(\operatorname{Re}w)$ we have
\[
\log|D(z)|\le C_2 |z|+|z|^2/r^2
\]
with $C_2$ independent of $r$. If $D$ were zero-free in a disk of radius $T$, its analytic logarithm $l$ with $l(0)=0$ would satisfy
\[
|l''(0)|\le 4(C_2/T+1/r^2).
\]
Indeed on a circle of radius $s<T$ bound the second Fourier coefficient of $C_2s+s^2/r^2-\operatorname{Re}l$ by its average and let $s\uparrow T$. But $l''(0)=g'(y)/r^2$ is bounded below by a positive constant. Choosing $T$ large and then $r$ large forces a pole within $T/r$ of $y$. Applying the argument to separated geometric scales proves the logarithmic lower bound.

For the upper bound fix $K$ and take all poles with real part $y\in[r,2r]$ in the specified strip. Each such real part has $g'(y)\ge 2r^2/K^2$ by the characteristic function bound. On $[r-1,2r+1]$, $|g''|\le C_3 r^3$. In fact $g''$ is the posterior third central moment, and the posterior third absolute moment about $y$ is at most the corresponding prior moment by decreasing tilt, as in Section 6.2. Bound the prior moment by \eqref{e62}. Thus $g'$ remains at least $r^2/K^2$ for distance $c_K/r$ on either side. A maximal set of these real parts separated by $2c_K/r$ has bounded cardinality by total variation. All poles in question lie in disks of radius $(2c_K+K+1)/r$ about the selected points. Each disk contains boundedly many zeros counted with multiplicity, by Jensen's formula at twice the radius and the displayed growth bound for $D$ with $y$ the selected center. Summing over dyadic scales proves the result. The initial bounded portion also has a uniform count by the same growth estimate and Jensen's formula centered at zero, using $A(0)\ge e^{-2\sigma^2}$. \hfill\(\square\)

\section{The price of a Lipschitz bound on the second controller}

Let $J_B$ be the infimum when the decoder must be globally $B$-Lipschitz, with the first policy unrestricted. Write $J_*$ for the unrestricted optimum.

\statement{Theorem}Under \eqref{e61}, some $C>c>0$ depending only on the parameters satisfy
\[
e^{-CB}\le J_B-J_*\le e^{-cB}
\]
for all sufficiently large $B$. Equivalently the necessary and sufficient Lipschitz budget for excess loss at most $\epsilon$ has order $\log(1/\epsilon)$.

For the upper bound use any optimal encoder and freeze its posterior mean beyond each end of $[-\sqrt B/2,\sqrt B/2]$. The derivative estimate of Section 6.6 gives the Lipschitz bound. Equation \eqref{e62} gives Gaussian tails for the noisy observation up to constant factors, and the squared decoder change is bounded by a quadratic there. Its expectation equals the excess by conditional orthogonality.

For the lower bound suppose along $B_j\to\infty$ some eligible policies have excess at most $\epsilon_j>0$ with $|\log\epsilon_j|/B_j\to\infty$ and $\epsilon_j\to0$. Set $r_j^2=\sqrt{B_j|\log\epsilon_j|}$. Thus $B_j=o(r_j^2)$ and the excess is smaller than $e^{-D r_j^2}$ eventually for every fixed $D$. Denote the Lipschitz decoders by $\ell_j$. Replace their encoders by exact largest minimizing responses $f_j$, preserving the excess bound. These responses are strictly increasing and right continuous by the argument of Section 6.2, since convolution smooths the squared loss for a Lipschitz decoder. The state $F_j=f_j(X)$ has uniformly bounded second moment by the first loss. Denote its actual posterior mean by $g_j$.

The bounds for posterior means and their derivatives therefore hold with uniform constants, and
\[
\mathbb E|\ell_j(F_j+V)-g_j(F_j+V)|^2\le\epsilon_j.
\]
The noisy observation density on $[-D r_j,D r_j]$ is bounded below by $\exp(-C_D r_j^2)$ for large $j$, by Jensen's inequality and the uniform second moment. Both decoders have Lipschitz constants $O_D(r_j^2)$ there. Consequently on every such interval
\[
\sup|\ell_j-g_j|=o(e^{-A r_j^2})\qquad\text{for each fixed }A>0.
\]
Indeed a discrepancy of size $e^{-A r_j^2}$ persists to half that size over a one-sided interval of length at least a constant times $e^{-A r_j^2}/r_j^2$, contradicting the weighted estimate. The two noise-averaged risks also differ by $o(1)$ uniformly for $|t|\le D r_j$. Use the decoder comparison on the enlarged interval with $D+1$, and on $|V|>r_j$ use the linear bound for $g_j$ and $|\ell_j(y)|\le O(1)+B_j|y|$.

These estimates allow the scaling argument above with the following precise modifications.

\begin{itemize}
\item In $R_j^*$ and $C_j$ use $\ell_j$ as decoder. Keep $b_j$ and $E_j$ defined by the actual posterior and actual likelihood. The risk at zero is bounded uniformly, giving the upper bound of \eqref{e62} globally. Its lower growth estimate holds for $|x|\le D r_j$ for every fixed $D$ eventually, with constants independent of $D$, by the same trial action and risk comparison. For $P_j$ at bounded positive $t$ the supremum can still be restricted to bounded $x$. In fact it is attained at a supporting input for the convex envelope, or directly bounded in location as follows. Outside a fixed large interval use the two fixed rescaled trial actions $\pm T$ with $T>\sup |t|+1$. Their rescaled risks stay bounded, so the supremand is at most a constant minus $2k|x|$. Thus all compactness and contact arguments of Sections 6.2 and 6.3 apply once small jumps are verified.
\item No jump of size comparable to $r_j$ can occur for positive inputs in any fixed scaled compact interval bounded away from zero. Otherwise the corresponding gap forces $g_j$ to cross its middle half on an interval of length $O(1/r_j)$ with increment at least a fixed multiple of $r_j$, exactly as in Section 6.6. The crossing occurs within $|y|\le D r_j$ for some fixed $D$. Indeed the proof there of $g_j(y)\ge c_1 y$ at $y=D r_j$ uses only the growth estimates on $[\lambda y,\lambda y+1]$, available for each fixed $D$, with $c_1$ independent of $D$. On this crossing $\ell_j$ must have the same increment up to $o(1)$, impossible since $B_j=o(r_j^2)$.
\item For \eqref{e68} the competing decoder may violate the Lipschitz budget. Its cost is still at least $J_*$, so the improvement is at most $\epsilon_j$. The normalized allowance $\epsilon_j/(r_j^2\mathbb P(X\in I_j))$ tends to zero. The old decoder outside the transmission window on the changed inputs grows at most polynomially in $r_j$ times $1+|V|$, harmless on $|V|>\epsilon r_j$. All other estimates use the unchanged posterior law or the global upper bound of \eqref{e62}.
\end{itemize}

Section 6.5 now gives the identical contradiction. If no uniform exponential lower bound existed, taking budgets tending to infinity with gaps smaller than $e^{-jB_j}$ and approximating each infimum would produce exactly such a sequence. This proves the theorem. \hfill\(\square\)

\section{An extended region for small positive weights}

There is a further sufficient test. For any $\sigma>1/2$, all conclusions of Sections 6.1, 6.6 and 6.7 hold if there is no pair $0<q\le z<1$ satisfying
\begin{equation}\label{e69}
z^2=\sigma^2(1-q^2),\qquad
 kz\ge q(1+q)^2,\qquad
 (1+k)(1-z)^2\ge (z-q^2)^2 .
\end{equation}
In particular put $v=\sqrt{(2\sigma-1)/(2(2\sigma+1))}$. It suffices that
\[
0<k\le\min\{2\sigma-1,\ v(1+v)^2\}.
\]

For this extension, Sections 6.2--6.4 did not require $\sigma>1$. In Section 6.5 we still have $L\le\sigma^{-2}$, and in fact $L<1$ for every fixed $\sigma>0$. To see this restrict $X/r_j$ to $[\lambda y,2\lambda y]$ at each fixed $y>0$. By \eqref{e62}, for $0<\lambda<1/4$ the scaled state lies between $c\lambda y-o(1)$ and $4\lambda y+o(1)$, with $c$ the positive constant in \eqref{e62}. Thus
\[
E(y)/y^2\le (1-c\lambda)^2+\lambda^2/\sigma^2<1
\]
for a sufficiently small fixed $\lambda$, reducing $c$ to at most one if needed. This also works with the compact-scale growth bounds of Section 6.7.

Repeat Section 6.5 up to $kz\ge q(1+q)^2$. At its extremal sequence $t=t_i$, equation \eqref{e64} gives $b(t)/t\to1-L=q^2$. For $s\le t$ monotonicity gives $H(s)\ge (s-b(t))_+^2$. Hence
\[
k(t-x)^2\ge k(s-x)^2+(s-b(t))_+^2\ge
 \frac{k}{1+k}(x-b(t))_+^2.
\]
Divide by $kt^2$ and pass to the limit to obtain the last inequality in \eqref{e69}. This excludes the hypothesized lack of jumps wherever the test is infeasible. Section 6.7 uses precisely the same contradiction.

For the explicit sufficient range, if $q\ge v$ the middle inequality gives $k>v(1+v)^2$. If $q<v$, then $2z-1-q^2\ge2\sigma(1-q^2)-1-q^2>(2\sigma-1)/2$. Thus $(z-q^2)/(1-z)>1+(2\sigma-1)/2$ and the final inequality gives $k>2\sigma-1$. Both are impossible in the indicated range.

\section{Tails of the realized decoder slope}
The large derivative intervals have a probabilistic consequence. Let $Y=f(X)+V$ under any optimal pair in the recurrent jump region. There are positive constants $c_1,c_2$ independent of the optimizer such that, for large $t$,
\[
 e^{-c_2t}\le\Pr\{g'(Y)>t\}\le e^{-c_1t}.
\]
The upper bound even holds without recurrence. Indeed $g'(Y)\le \mathbb E[V^2\mid Y]$, so that Jensen and Markov give $\sqrt{2}\exp(-t/4)$ as an upper bound. For the other direction, the transition interval in Section~6.6 has length at least $c/r$ inside $[r,Br]$ and the derivative is at least $cr^2$ throughout that subinterval. Take $r=\sqrt{2t/c}$. The density of $Y$ throughout the interval is at least
\[
 \phi(0)\exp\!\left(-\tfrac12(Br+2\sigma)^2\right)
\]
by Jensen and $\|F\|_2\le2\sigma$. Integrate over the subinterval and absorb the prefactor into the exponent. The same proof works on either tail separately.

In particular all finite moments of $g'(Y)$ exist and for real $p\ge1$ we have
\[
 c_3p\le\|g'(Y)\|_p\le c_4p.
\]
For the lower estimate use just the event $g'(Y)>p$ for large $p$. For the upper estimate integrate the tail, or use the exponential moment and maximize $u^pe^{-u/4}$. The constants can be enlarged to cover bounded $p$ by the same positive-probability event. This behavior is consistent with square integrability in the common-noise estimates despite the absence of any global slope bound.

\chapterstart{The price of a ramp}{The leading cost of a slope limit on the first controller}

Use the setting of Chapter~2 with $k,\sigma>0$. Put $X\sim N(0,\sigma^2)$ with density $p$, take independent standard Gaussian $V$, and write

\[
Q_g(x,t)=k(t-x)^2+\mathbb E(t-g(t+V))^2,\]
\[ m_g(x)=\min_t Q_g(x,t),\quad D_g(x,t)=Q_g(x,t)-m_g(x).
\]

For an optimal pair use the monotone intermediate state $f$ and continuous estimate $g$. At each jump $x$ let $a_x=f(x-)$ and $b_x=f(x+)$. Define
\[
I(f,g)=\sum_{x\text{ a jump}} p(x)\int_{a_x}^{b_x}D_g(x,t)\,dt .
\]

\statement{Theorem}Let $J_B$ be the infimum of cost subject to the intermediate state being globally $B$-Lipschitz. Then
\[
\lim_{B\to\infty} B(J_B-J_*)=\min_{(f,g)\text{ optimal}} I(f,g).
\]
The minimum on the right is attained and finite. The same formula holds if the Lipschitz constraint is placed on the first control $f(x)-x$ instead. It holds also if the second estimate is simultaneously required to be $B$-Lipschitz. The constant is strictly positive exactly when every optimal intermediate state has a jump. In particular it is positive throughout the region of the recurrent jump theorem of Chapter~6, including $\sigma=5$ and weight $0.04$. The second controller alone has an exponentially small constraint cost there.

\section{Upper bound by explicit ramps}

Fix an optimum, taking the right-continuous version of $f$. The linear envelopes, countable ties and local finiteness of jumps are proved in Sections 2.2 and 2.6. In particular $|f(x)|\le C(1+|x|)$. Conditional risk is analytic in $t$ by Gaussian convolution. Its first two derivatives are polynomially bounded in $1+|x|+|t|$, by differentiating the shifted density and integrating Gaussian moments with the linear decoder envelope.

Use
\[
f_B(x)=\inf_{y\le x}\big(f(y)+B(x-y)\big).
\]
It is nondecreasing and $B$-Lipschitz for sufficiently large $B$. Indeed when increasing $x$, old candidates increase by the slope bound and all new candidates are at least the old value. Since $f_B\le f$, only $x-y\le C_0(1+|x|)/B$ is needed for a fixed sufficiently large $C_0$ and all large $B$. This follows from $B(x-y)\le f(x)-f(y)\le 2C(1+|x|)+C(x-y)$ for competitive candidates. Thus $f_B$ has a uniform linear envelope.

On any unit interval $[j,j+1]$, $j\in\mathbb Z$, the difference $f-f_B$ is bounded by $f(x)-f(x-h)$ for $h=C_0(2+|j|)/B$. The integral of this last difference is $O((2+|j|)^2/B)$, by translating the interval and using the envelope. Taylor expansion at the exact minimizer $f(x)$ bounds the defect by a polynomial in $2+|j|$ times $(f-f_B)^2$. The difference is itself at most linear in $2+|j|$. Hence the integral of $B p(x) D_g(x,f_B(x))$ over all unit intervals beyond a large compact set tends to zero uniformly in large $B$, by Gaussian summability.

Work now on a compact interval with endpoints away from jumps. Use a constant $H$ so that candidates come from $[x-H/B,x]$ throughout, increasing $H$ to exceed all jump sizes there. Away from the intervals $[x_i,x_i+H/B]$ at the finitely many jumps, the differences tend uniformly to zero by uniform continuity on the pieces with one-sided endpoints. The integral estimate and the quadratic defect therefore give zero limiting contribution there.

At a jump $x_i$ with limits $a,b$, for fixed $s\in(0,H)$,
\[
f_B(x_i+s/B)\longrightarrow\min(a+s,b).
\]
Candidates from the left have infimum tending to $a+s$ by the left limit and candidates from the right give $b$ in the limit. Substitution and dominated convergence give exactly $p(x_i)\int_a^b D_g(x_i,t)\,dt$ for the limiting contribution of this interval, since $b$ is also a minimizing action at the jump. This proves the upper bound and finiteness of the sum for each optimum.

The same argument works with simultaneous decoder constraint. Freeze $g$ at its endpoint values outside $[-\sqrt B/2,\sqrt B/2]$. Since $g'(y)\le(|y|+2\sigma)^2$, this is $B$-Lipschitz for large $B$. On observations from $f_B$ the change in expected loss is exponentially small by the uniform linear envelopes and Gaussian tails.

\section{Lower bound without assuming monotonicity of the competitors}

Take a sequence $B_j\to\infty$ realizing the lower limit and policies of excess above $J_{B_j}$ at most $B_j^{-2}$. Replace the second estimates by the corresponding posterior means $g_j$. The first states $F_j(x)$ stay $B_j$-Lipschitz and the costs tend to $J_*$. Their second moments are bounded by the first loss. The posterior estimates have a uniform linear envelope and locally bounded derivatives by the Gaussian ratio and residual estimate. Extract a locally uniformly convergent subsequence with limit $g$. The risks and their minima converge locally uniformly by Gaussian tail domination and coercivity, using the uniform bound for comparison at zero. Dominated convergence gives
\[
J_*\le\mathbb E m_{g_j}(X)\to \mathbb E m_g(X)=J_*,\qquad
 \mathbb E D_{g_j}(X,F_j(X))\to0 .
\]
Pass to a further subsequence so the pointwise defects tend to zero almost everywhere. At such an input coercivity bounds the actions, and every cluster point minimizes the limiting conditional risk. Thus $F_j$ tends almost everywhere to the monotone minimizing representative $f$, since the tie set is countable. The pair $(f,g)$ is optimal.

Choose finitely many jumps and disjoint small closed neighborhoods around them with endpoints of pointwise convergence. At one such jump $x$ take a closed interval $[a',b']$ strictly inside $(a_x,b_x)$. For large $j$ the continuous state $F_j$ crosses this interval inside the chosen neighborhood $N$. For any continuous nonnegative $w$ on that action interval,
\[
B_j\int_{N\cap\{F_j\in[a',b']\}} w(F_j(y))\,dy\ge\int_{a'}^{b'}w(t)\,dt .
\]
Indeed integrate the derivative of a primitive along the crossing between a last visit to $a'$ and the next visit to $b'$, using $|F_j'|\le B_j$ almost everywhere. Take $w(t)=\min_{y\in N}p(y)D_{g_j}(y,t)$, which converges uniformly there to the corresponding minimum for $g$. The total excess is at least the expected conditional defect. Sum the bounds, take the lower limit, shrink the neighborhoods, and exhaust first each open jump interval and then all jumps. This proves that the lower limit is at least $I(f,g)$ for this particular optimum, hence proves attainment as well as equality. The same lower bound applies to the more constrained decoder problem by inclusion.

Finally $D_g(x,\cdot)$ is analytic, nonnegative and coercive, so it cannot vanish on a nonempty open interval. Every jump has strictly positive contribution. The minimum just proved to be attained therefore vanishes precisely when there is a continuous optimal state. Changing the constraint from state to control sandwiches the problem between the state budgets $B-1$ and $B+1$, which have the same normalized limit. In the simultaneous case use the upper construction with both budgets $B-1$ and the unrestricted-decoder lower bound with state budget $B+1$.

\chapterstart{The first nonlinear gain}{The first nonlinear gain at small weights}

\section{Result}

Let $X=\sigma U$ with $U,V$ independent standard normal variables. Use the weight $k$ itself in
\[
J(f,g)=\mathbb E[k(f(X)-X)^2+(f(X)-g(f(X)+V))^2].
\]
Write $J_*$ for the minimum and $J_{\rm lin}$ for the best affine cost. Here $f$ is the intermediate state and $g$ the estimate. Fix $\sigma>1/2$ and let $k\downarrow0$. Below, $\phi$ is the standard normal density, $\bar\Phi$ its upper tail and all logarithms are natural. Define
\[
L=\sqrt{2\log(1/k)},\quad b=\frac{4\sigma}{4\sigma^2-1},\quad a=2\sigma b,\quad c=a-1,\quad
 \lambda=\frac{a+1}{2\sigma}.
\]
In particular $c^2=1+b^2$, $2\sigma c-b=2\sigma$, $b\lambda=ac-2$. Set
\[
U_0=bL+\lambda\log L/L,\qquad T_0=2\sigma U_0,\qquad
 Y_0=cL+a\log L/L,\qquad P=\phi(U_0)/L .
\]
The following elementary maximization specifies the constant. Put
\[
C=2\sigma/b,\qquad \theta=c/a,\qquad
 K=\frac{a\pi}{\sin(\pi/a)}\phi(0)^\theta,
\]
\[
\Psi(m,z)=am[C(1-\log(bm))-z]-K m^\theta e^{-\theta z},\qquad m>0,\ z\in\mathbb R.
\]
Let $(m_*,z_*)$ be its unique maximizer and $s_*=-\log(bm_*)/b$. Explicitly,
\[
z_*=\theta^{-1}\log(K\theta/a)-c^{-1}\log m_*=2\sigma s_*-1.
\]

\statement{Theorem}The first improvement over the best affine law satisfies
\[
J_{\rm lin}-J_* \sim 2a m_*(C-1/c)\,kP.
\]
In particular it has order $k^{1+b^2}L^{-1-b\lambda}$. Every optimal first state in the monotone representative has jumps on both sides. For each sign $\nu=\pm1$ and fixed real $s\ne s_*$,
\[
\nu f(\nu\sigma(U_0+s/L))=
 \begin{cases}
 o(1),&s<s_*,\\
 T_0+(z_*+o(1))/L,&s>s_*.
 \end{cases}
\]
The transition between the central and outer states occurs by a jump of size $(a+o(1))L$ at standardized distance $U_0+(s_*+o(1))/L$ from zero. For every fixed real $d$ the posterior decoder satisfies
\[
\frac{\nu g(\nu(Y_0+d/L))}{L}\longrightarrow
 a\,\frac{m_*\phi(0)e^{ad-z_*}}{1+m_*\phi(0)e^{ad-z_*}} .
\]

The two transitions here need not be the only jumps. These statements concern the weak first-control penalty at fixed source variance. They do not describe all farther steps at fixed $k$. See Zhu \cite{Zhu} for the transport and quantization approach and a leading small-penalty law, and Lu and Li \cite{LuTwo} for the linear optimality boundary. In the convention charging a squared parameter, substitute that square for $k$. The argument below compares directly with the full affine benchmark, retaining its higher corrections even when the gain is extremely small.

\section{The achievable gain}

For slope $q$ of the affine first state the optimal intercept is zero by translation and the best decoder is $ry$ with $r=q^2\sigma^2/(1+q^2\sigma^2)$. Minimize $k\sigma^2(1-q)^2+r$. Any minimizing $q$ tends to zero by comparison with zero and satisfies
\[
k(q-1)+(1-r)^2 q=0,
\]
so $q=O(k)$ and $r=O(k^2)$.

Fix $m,z$ and set $s_0=-\log(bm)/b$. Keep $qX$ on $|U|<U_0+s_0/L$, replacing the two tails by states $\pm t$ with $t=T_0+z/L$. Each tail has mass $p\sim mP$, by substitution $u=U_0+s/L$. The normalized density $\phi(U_0+s/L)/(LP)$ tends to $e^{-bs}$, with exponential domination for $s\ge s_0$. The improvement in first cost divided by $kP$ tends, per side, to
\[
\int_{s_0}^\infty a(2\sigma s-z)e^{-bs}\,ds
 =am[C(1-\log(bm))-z].
\]
Indeed $2Xt-t^2=(t/L)(2\sigma s-z)$ on the positive side and the original $q$ corrections contribute $O(kL^2)$ in this normalization.

Use the conditional mean given the observation for this modified law. For a mixture of components with observation densities including weights $p_i(y)$ and conditional means $h_i(y)$, the estimation loss is the sum of within-component optimal losses plus
\[
\int\sum_{i<j}\frac{p_i(y)p_j(y)}{\sum_l p_l(y)}(h_i(y)-h_j(y))^2\,dy.
\]
This is conditional variance decomposition. The central within-component contribution is at most the original full estimation loss by using $ry$. Each tail has zero internal loss. Interaction between tails is at most $8t^2p\bar\Phi(t)=o(kP)$ by bounding with the smaller density. The central mean is $O(kL)$ and the central density is bounded above by the unrestricted centered Gaussian density $\phi_v$ of variance $v=1+q^2\sigma^2$.

For positive arguments write $H(A,B)=AB/(A+B)$. The positive tail interaction is bounded above by
\[
(a+o(1))^2L^2\int H(\phi_v(y),p\phi(y-t))\,dy.
\]
At $y=Y_0+d/L$,
\begin{equation}\label{e81}
\frac{L\phi_v(y)}{kP}\to e^{-cd},\qquad
 \frac{L p\phi(y-t)}{kP}\to m\phi(0)e^{d-z}.
\end{equation}
These follow by expanding the squares and using $Y_0-T_0=-L-\log L/L$. For $d\ge0$ the first scaled density is bounded by a constant times $e^{-cd/2}$ and for $d\le0$ the second by a constant times $e^{d/2}$, from the slopes at zero and log concavity. Hence the normalized upper bound tends to
\[
a^2\int_{\mathbb R} H(e^{-cd},m\phi(0)e^{d-z})\,dd
 =K m^\theta e^{-\theta z}.
\]
Substitute $w=m\phi(0)e^{ad-z}$ and use the beta integral. Reflection treats the other tail. Thus the lower limit of the normalized gain is at least $2\sup\Psi$.

For fixed $m$, maximizing in $z$ gives $z=\theta^{-1}\log(K\theta/a)-c^{-1}\log m$. The resulting function has derivative $a[-C\log(bm)-z-1]$ and second derivative $-a(C-1/c)/m<0$. This proves the assertions about the maximizer and its positive value $am_*(C-1/c)$.

\section{Separating central estimation loss from tail gains}

All subsequent arguments can be made along any sequence $k\downarrow0$ and any sequence of optimal pairs. Use the monotone pointwise best response and continuous posterior representatives from Chapter~2. Write $F=f(X)$. Translating the state and estimate by the same constant, shifting the decoder input accordingly, proves $\mathbb EF=0$. Also $\mathbb E F^2\le4\sigma^2$ and the estimation loss tends to zero by comparison with zero. The posterior bound in Chapter~2 gives $|g(y)|\le2|y|+2\sigma$.

We have $F\to0$ in probability. Indeed twice the estimation loss equals the integral of $(t-t')^2$ against two independent posterior draws, averaged over the observation. On any compact square of states the weight relative to two prior draws is bounded below uniformly. Integrate $\phi(y-t)\phi(y-t')/p_Y(y)$ over $|y|\le1$, using $p_Y\le\phi(0)$. Every weak limit must therefore be a point mass, and its mean is zero by the second moment bound.

Choose $\delta\downarrow0$ sufficiently slowly that $\delta\ge1/L$ and $\Pr(|F|>\delta)\to0$. Fix $B>b+2$. Define the central event $D=\{|F|\le\delta,\ |U|\le BL\}$ and write $p=\Pr(D^c)=o(1)$. Translate by subtracting
\[
\mu=\mathbb E[F-qX\mid D],\qquad t=F-\mu,\qquad \tilde g(y)=g(y+\mu)-\mu .
\]
Here $|\mu|\le\delta+O(k)$, the translated estimation cost is unchanged and the first cost increases by $k\mu^2$. In this section $t$ denotes the random translated state. Write $h(y)=\tilde g(y)-ry$, $w(y)=\mathbb E[1_D\phi(y-t)]$, and $E_D Z=\mathbb E[1_D Z]$, using the same convention for other events.

On $D$, relative to the original affine pair, the change of total cost is exactly
\[
(k+(1-r)^2) E_D(t-qX)^2+\int wh^2-2\int h(y)N(y)\,dy,\quad
 N(y)=E_D[(t-ry)\phi(y-t)] .
\]
The linear term in $t-qX$ vanishes by the slope equation. We claim
\begin{equation}\label{e82}
\left(\int N^2/w\right)^{1/2}
 \le o(1)(E_D(t-qX)^2)^{1/2}+O(k\sqrt p).
\end{equation}

To verify this, $w(y)\ge c_0\phi(y)e^{-|y|}$ for an absolute $c_0>0$ eventually, since $|t|\le 2\delta+O(k)$ on $D$. Use the norm of $L^2(dy/w)$. For $A(s,y)=(s-ry)\phi(y-s)$ its second derivative in $s$ has uniformly bounded norm for $|s|\le1$, by polynomial times Gaussian domination. Subtract $A(qX,y)$ on $D$ and expand the difference to first order at zero. The first derivative cancels after averaging by the choice of $\mu$. The remainder norm is at most $O(\delta+kL)(E_D(t-qX)^2)^{1/2}$. Also $\mathbb E A(qX,y)=0$ by Gaussian regression. The omitted part has norm at most $\sqrt p(\mathbb E\|A(qX,\cdot)\|^2)^{1/2}=O(k\sqrt p)$. Indeed completing the square bounds the squared norm at $s$ by a constant times $(s^2+r^2(1+s^2))e^{s^2+2|s|}$. This proves \eqref{e82}.

We take $\delta$ slowly enough that also $\Pr(|F|>\delta^2)\to0$, ensuring $\mu=o(\delta)$. Thus $|t|\ge\delta/2$ on $D^c$ for $|U|\le BL$. Let $\mathcal R(t)=\int(t-\tilde g(y))^2\phi(y-t)\,dy$ and $G_*=J_{\rm lin}-J_*$. By \eqref{e82} and Young's inequality, spending $O(\sqrt k)$ of the decoder square to absorb the $O(k\sqrt p)$ term, we obtain
\begin{equation}\label{e83}
G_*+(1-o(1))\int wh^2+ E_{D^c}\mathcal R(t)
 \le kE_{D^c}(2Xt-t^2)+k\mu^2+
 O(k^{3/2}p+k^2 E_{D^c}(1+X^2)).
\end{equation}
Here the original affine cost at $X$ differs from $kX^2$ by $O(k^2(1+X^2))$. A nonnegative central state square was discarded. Also
\begin{equation}\label{e84}
(1-p)\mu=-E_{D^c}(F-qX),\qquad
 \mu^2\le O(p)E_{D^c}(t^2+k^2 X^2)
\end{equation}
by $\mathbb E(F-qX)=0$, substitution and Cauchy--Schwarz.

\section{Localizing the transition}

We first prove that for each fixed $0<\beta<b$,
\begin{equation}\label{e85}
p=O(k^{\beta^2}),\qquad
 G_*+\int wh^2+k E_{D^c}t^2=O(k^{1+\beta^2}L^2).
\end{equation}
Choose $2\sigma\beta<A<1+\sqrt{1+\beta^2}$, possible since $2\sigma b=1+\sqrt{1+b^2}$. On $D^c$ with $|U|\le\beta L$ and $|t|>AL$, $2Xt-t^2$ is at most a negative constant times $t^2$. Elsewhere use $2Xt-t^2\le C_0 X^2-c_1 t^2$ for positive constants. Let $E$ denote the remaining central-range exception $D^c\cap\{|U|\le\beta L,\ |t|\le AL\}$, of mass $p_E$. Thus \eqref{e83}--\eqref{e84}, absorbing the small square term and using $p\le p_E+O(k^{\beta^2})$, give
\begin{equation}\label{e86}
G_*+\tfrac12\int wh^2+ E_{D^c}\mathcal R(t)+c_2 k E_{D^c} t^2
 \le C_2 k L^2(p_E+k^{\beta^2}).
\end{equation}

If $p_E\ge k^{\beta^2}$, distribute the half central square across $E$ with density $1/p_E$ relative to the source law. For each such $t$, completing the square gives a lower bound for its two estimation terms of
\[
\frac12\int\min\{w(y)/(2p_E),\phi(y-t)\}(t-ry)^2\,dy .
\]
In this inequality a lower bound on $p_E$ alone does not bound $1/p_E$ from below. To obtain the needed estimate one must use the actual mass exponent. We give the resulting bootstrap next.

Assume $p=O(k^{\beta_0^2})$ for $0\le\beta_0<\beta$ with $2\sigma\beta<1+\sqrt{1+\beta_0^2}$. Take $A$ below this last bound. Choose $0<\tau<1$ so that $A^2-2A\tau<\beta_0^2$. Integrate on a unit interval centered at $t-\operatorname{sign}(t)\tau L$. The normal density $\phi(y-t)$ there is $k^{\tau^2+o(1)}$, and the bound on $w$ gives
\[
w(y)/(2p_E)\ge k^{(|t|/L-\tau)^2-\beta_0^2+o(1)}
 \ge k^{\tau^2+o(1)}
\]
uniformly, by convexity of the exponent on $[0,A]$. The residual has magnitude at least $\delta/3$. Thus if $p_E\ge k^{\beta^2}$ the left side of \eqref{e86} dominates a constant times $p_E\delta^2 k^{\tau^2+o(1)}$, contradicting \eqref{e86}. This gives \eqref{e85} at $\beta$. Start at $\beta_0=0$ and advance in finitely many sufficiently small steps to any fixed target below $b$. The continuous slack $1+\sqrt{1+s^2}-2\sigma s$ has positive minimum up to that target.

Jensen's inequality gives
\[
w(y)\ge (1-p)\phi(y)\exp(y\mathbb E[t\mid D]-\tfrac12\mathbb E[t^2\mid D])
 \ge(1-o(1))\phi(y)
\]
uniformly on every $|y|\le C_3 L$ with fixed $C_3$, since $\mathbb E[t\mid D]=q\mathbb E[X\mid D]=O(k)$. From \eqref{e85}, the common linear growth bound on $\tilde g$, and $r=O(k^2)$ we have $\mathcal R(0)=O(k^{1+\epsilon})$ for some $\epsilon>0$ by using a sufficiently large $C_3$. Also $\mu$ is polynomially small in $k$ by \eqref{e84}--\eqref{e85}. Compare the pointwise optimal state with original state $\mu$. Uniformly in $X$,
\begin{equation}\label{e87}
(t-X+\mu)^2\le (X-\mu)^2+O(k^\epsilon).
\end{equation}
In particular on $|U|\le BL$, $\mathcal R(t)=O(kL^2)$, and for $|t|\ge\delta/2$ the signs of $t,X$ agree with $|t|\le2|X|+o(1/L)$.

For every fixed $0<\zeta<a$ there is eventually \textbf{no} selected state with $\delta/2\le |t|\le(a-\zeta)L$ and $|U|\le BL$. Indeed choose $\tau<1$ sufficiently near one and $\beta<b$ sufficiently near $b$ so that
\[
\max_{0\le v\le a-\zeta}(v-\tau)^2<1+\beta^2.
\]
Use the same unit interval as before. On it the unweighted integral of $h^2$ tends to zero faster than a power of $k$ by \eqref{e85} and the lower bound on $w$. Therefore on at least half of it $|\tilde g(y)|\le\delta/4$. This forces $\mathcal R(t)\ge k^{\tau^2+o(1)}\delta^2/32$, contradicting the conditional bound. This argument includes any minimizing choice at ties.

\section{A sharp two-sided comparison}

All terms on the right of \eqref{e83} except the signed first term are $o(kP)$ by \eqref{e84}--\eqref{e85}, choosing $\max\{b^2/2,b^2-1/2\}<\beta^2<b^2$ with $\beta>0$ and using $E_{D^c}X^2=O(L^2 k^{\beta^2})$. Choose $\epsilon_L\downarrow0$ sufficiently slowly that $\epsilon_L L^2/\log L\to\infty$ and every state from $D^c$ with $|U|\le BL$ has $|t|\ge(a-\epsilon_L)L$, by Section 8.4. Discard from $D^c$ the inputs $|U|>(b+\epsilon_L)L$. Their contribution to the right side of \eqref{e83} is bounded above by $k$ times their source second moment, which is $o(kP)$. Retain only the remaining two events $E_\nu$, one per sign $\nu$ of $U$. On them
\[
|U|=bL+o(L),\qquad |t|=aL+o(L)
\]
uniformly by \eqref{e87}. Allocate the central decoder square to the corresponding disjoint windows $\nu y\in[Y_0-L/2,Y_0+L/2]$. All omitted left terms are nonnegative for small $k$.

Consider one side and reflect to positive coordinates $u=|U|$, $t'=|t|$, $y'=\nu y$. Write $mP$ for its mass and, when nonzero, set
\[
s=L(u-U_0),\qquad z=L(t'-T_0),\qquad \bar z=\mathbb E[z\mid E_\nu].
\]
One has $2\sigma s-z\ge-o(1)$ uniformly. Its first gain in units $kP$ is bounded above by
\begin{equation}\label{e88}
(a+o(1))m\left(C_L[1-\log(b_L m)]-\bar z\right)+o(1)m ,
 \qquad b_L=U_0/L,\quad C_L=2\sigma/b_L .
\end{equation}
Indeed the density of $s$ divided by $P$ is at most $e^{-b_L s}$. Among submeasures of mass $m$ the mean is maximized by filling the right tail of this envelope, with mean $(1-\log(b_Lm))/b_L$. Now use $(2|X|-t')t'=(t'/L)(2\sigma s-z)$.

On the allocated window the observation density from this side is at least
\[
mP\phi(y'-T_0-\bar z/L)
\]
by Jensen's inequality, since $t'-y'\ge L/3$ and the Gaussian density is convex there. Completing the square between the central penalty and the estimation risk on this side bounds their sum in units $kP$ from below by
\begin{equation}\label{e89}
(a^2-o(1))\int_{|d|\le L^2/2} H(A_L(d),B_L(d))\,dd ,
\end{equation}
where $y'=Y_0+d/L$ and
\[
A_L=\frac{L\phi(y')}{kP},\qquad B_L=\frac{Lm\phi(y'-T_0-\bar z/L)}{k}.
\]
Indeed the weighted mean of $t'-ry'$ on this event conditional on $y'$ is $(a+o(1))L$ uniformly. Use $w\ge(1-o(1))\phi$, discard the conditional variance, and use monotonicity and homogeneity of $H$.

Here are details ensuring the comparison also controls escaping masses and offsets. Along subsequences with exponentially small $m$ in $L^2$ the first gain is $O(m L^2)=o(1)$, including zero mass. Otherwise pass to subsequences with $|\log m|=o(L^2)$, since the upper bound on the mass follows already from $u=bL+o(L)$. Always $\bar z=o(L^2)$. If $N=1+|\log m|+|\bar z|$ diverges, restrict \eqref{e89} to the unit interval starting at $d_0=(\bar z-\log(m\phi(0)))/a$. There
\[
\log A_L=-cd+o(N),\qquad
 \log B_L=\log(m\phi(0))+d-\bar z+o(N).
\]
The errors are bounded by $O((N+\log L)^2/L^2)=o(N)$ from expanding the squares. Thus the logarithm of the penalty is at least $\theta(\log m-\bar z)-o(N)$.

If the net upper bound from \eqref{e88} minus \eqref{e89} stayed above a positive constant, we would have
\[
C_L\log m+\bar z\le O(1),\qquad mN\ge c_4>0 .
\]
Write $x=\log m$. If $x\to-\infty$, then $|x|=o(N)$ by the second inequality, so $\bar z=-(1+o(1))N$. If $x$ is bounded the latter conclusion also holds. If $x\to+\infty$, then $-\bar z\ge C_L x-O(1)$. In all cases, after subselection, $\theta(x-\bar z)-x$ is bounded below by a positive multiple of $N$, since $\theta C>1-\theta$. This contradicts the $O(mN)$ bound on the first gain. Hence escaping parameters contribute at most zero in the limit superior.

For finite limits $m\to m_0>0$, $\bar z\to z_0$, \eqref{e81} and Fatou's lemma bound the net limit superior by $\Psi(m_0,z_0)$. Thus \eqref{e83} gives the claimed sharp upper bound after adding both sides. Since Section 8.2 attains it asymptotically and the maximum is strictly positive and unique, \textbf{each} side has $m\to m_*$ and $\bar z\to z_*$. This conclusion required no symmetry assumption on the optimal pair.

\section{Identifying the policies in the transition windows}

The upper envelope in \eqref{e88} must be asymptotically attained. The event $E_\nu$ is a terminal interval up to the discarded far tail, by monotonicity and the sign property in \eqref{e87}. More explicitly, for $|U|\le(b+\epsilon_L)L$ on the specified side it is the condition $\nu F>\delta$. The discarded mass divided by $P$ tends to zero. The tail mass formula from Section 8.2 and strict monotonicity of $m=e^{-bs_0}/b$ force its lower endpoint in $s$ coordinates to tend to $s_*$. The excluded state interval of Section 8.4 and \eqref{e87} imply a jump of size $(a+o(1))L$ there. On the central side of this endpoint $|F|\le\delta$.

For the finer outer assertion, $z-\bar z$ tends to zero in conditional probability on $E_\nu$. To see this, for bounded $d$ consider as a function of $z$ the ratio
\[
Q_L(z)=\frac{\phi(Y_0+d/L-T_0-z/L)}
 {\phi(Y_0+d/L-T_0-\bar z/L)} .
\]
It is convex throughout the range of $z$ and its convex hull. The function and its first two derivatives converge on compact sets to those of $e^{-(z-z_*)}$, uniformly for bounded $d$. Its excess over its tangent at $\bar z$ is therefore bounded below by a positive constant whenever $|z-\bar z|\ge\epsilon$ for any fixed $\epsilon>0$, using monotonicity of that excess on either side. A nonvanishing conditional probability would improve the density bound in \eqref{e89} by a fixed factor on, for example, $|d|\le1$. Since $H$ is strictly increasing and both limiting arguments there are positive, this contradicts saturation. Every fixed interval strictly above $s_*$ has positive limiting conditional mass. Monotonicity of the reflected first state thus gives the claimed pointwise assertion at each $s>s_*$, using $\mu=o(1/L)$.

Finally the observation density of the retained side on bounded $d$ converges after scaling by $L/(kP)$ to $m_*\phi(0)e^{d-z_*}$. The ratio to $B_L$ is the conditional expectation of $Q_L$ and is at least one. If it exceeded one by a fixed amount at some bounded $d$, the excess would persist on a unit interval, since the logarithmic derivative of $Q_L$ in $d$ is $(z-\bar z)/L^2=o(1)$ uniformly. This is the same contradiction to saturation.

In the completion of the square on each compact $d$ interval the discarded square must also tend to zero in normalized integral. We may use the lower weight $(1-o(1))\phi$ for the central component throughout, and the actual retained density for the other. Their two scaled weights converge uniformly on compact sets to $e^{-cd}$ and $m_*\phi(0)e^{d-z_*}$, with sum bounded away from zero. The weighted optimum divided by $L$ therefore tends uniformly there to the stated logistic expression, since the normalized conditional mean tends uniformly to $a$ and $ry'/L=o(1)$. This proves local mean square convergence in $d$ of the scaled translated estimates. Posterior means are nondecreasing by the conditional variance derivative formula. Monotonicity and continuity of the limit turn this into pointwise convergence, also after shifting the $d$ coordinate by $O(L|\mu|)=o(1)$ and the output by $O(|\mu|/L)$. This returns the original decoder and finishes the proof.

\section{Size of the asymptotic terms}
The table gives rounded evaluations of the formulas in Section~8.1. The last column is the coefficient multiplying $kP$, so it includes both signs. It is not the coefficient of a pure power of $k$. The logarithmic displacement in $U_0$ affects $P$.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$\sigma$ & $a$ & $1+b^2$ & $2am_*(C-1/c)$\\ \midrule
$0.60$ & $6.54545$ & $30.7521$ & $1.28461\cdot10^{-28}$\\
$0.75$ & $3.60000$ & $6.76000$ & $0.000243789$\\
$1.00$ & $2.66667$ & $2.77778$ & $0.710925$\\
$1.50$ & $2.25000$ & $1.56250$ & $14.5794$\\
$2.00$ & $2.13333$ & $1.28444$ & $49.0912$\\
$5.00$ & $2.02020$ & $1.04081$ & $981.914$\\
\bottomrule
\end{tabular}
\end{center}
To evaluate the last column stably, first compute
\[
 \log m_*=\frac{-1-C\log b-\theta^{-1}\log(K\theta/a)}{C-1/c}.
\]
The substitution $s_*=-\log(bm_*)/b$ must then give $z_*=2\sigma s_*-1$ and $K\theta m_*^\theta e^{-\theta z_*}=am_*$. These equalities check both the logarithmic centering and the factor from the Gaussian density in the crossover integral.

For $\sigma=3/4$ the exponent $6.76$ shows why keeping only the leading affine approximation can obscure the effect. In contrast the exponent at $\sigma=5$ is close to one, but this does not justify substituting the classical weight into the equivalent. The theorem gives no uniform error bound for such a substitution. In the next chapter we retain the same centering while varying the admissible decoder slope.

\chapterstart{Joint limits and transition profiles}{How much slope preserves the nonlinear gain?}
\label{bridge}
The fixed-weight bound in Section~6.7 contains constants depending on the weight. It cannot be substituted directly into the equivalent in Chapter~8. Here both parameters vary. We obtain the whole transition by keeping the decoder inside the limiting estimation problem. This also gives a way to locate individual complex poles of the unconstrained decoder.

\section{A one-dimensional variational constant}
Keep the notation of Chapter~8. In particular $\sigma>1/2$ is fixed, $L^2=2\log(1/k)$, $c=a-1$, and $P=\phi(U_0)/L$. For $D>0$ put
\begin{align}
 \mathcal H(h)&=\int_{\mathbb R}
 \left[e^{-cu}h(u)^2+e^u(a-h(u))^2\right]\,du,\\
 K_D&=\phi(0)^\theta\inf_{\operatorname{Lip}(h)\le D}\mathcal H(h).
 \label{capconstant}
\end{align}
We use $K_\infty=K$ from Chapter~8. Let $\Psi_D$ be $\Psi$ with $K$ replaced by $K_D$. Denote its unique maximizer by $(m_D,z_D)$ and put $G(D)=2am_D(C-1/c)$. We write $J^{\rm dec}_B$ for the infimum with decoder slope bounded by $B$.

\begin{theorem}\label{crossover}
If $B/L^2\to D\in(0,\infty)$, then
\[
 \frac{J_{\rm lin}-J^{\rm dec}_B}{kP}\ \longrightarrow\
 G(D)=G(\infty)\left(\frac{K}{K_D}\right)^{1/[\theta(C-1/c)]}.
\]
The limiting gain is positive. It equals the full gain precisely for $D\ge a^2/4$. If $B/L^2\to\infty$ the full gain also survives. If $B/L^2\to0$ and $B$ eventually exceeds the affine decoder slope $r$, the normalized gain tends to zero.
\end{theorem}

\headword{Properties of the constant.}
Projection to $[0,a]$ decreases the integrand and preserves the slope bound. A linear ramp joining the two constant tails has finite energy. Compactness on bounded intervals and Fatou's lemma yield a minimizer. Strict convexity gives uniqueness. Without a cap the pointwise minimizer is
\[
 h_\infty(u)=\frac{a e^{au}}{1+e^{au}},\qquad
 \max h_\infty'=a^2/4 .
\]
The beta integral in Section~8.2 gives its energy. Thus $K_D\ge K$ with equality exactly as stated. As $D\downarrow0$ bounded energies would give a constant limit with finite energy, impossible at the two ends. The same compactness argument gives lower semicontinuity for positive $D$. To approach from below in slope, take convex combinations with a finite-energy ramp of strictly smaller slope. Convexity of the energy gives continuity. Finally the stationary equations of Chapter~8 give
\[
 (C-1/c)\log m_D=-1-C\log b-\theta^{-1}\log(K_D\theta/a).
\]
This proves the formula for $G$ and its endpoint limits.

A useful refinement is that one may approximate $K_D$ arbitrarily closely using profiles with slope strictly below $D$ that equal $0$ far to the left and $a$ far to the right. First obtain slack by the convex combination just used. For a clipped finite-energy profile pick left endpoints $v\to-\infty$ with $e^{-cv}h(v)^2\to0$ and right endpoints $w\to\infty$ with $e^w(a-h(w))^2\to0$. Extend from each endpoint to the required constant on a fixed length greater than $2a/D$. The added energy tends to zero by these endpoint bounds and integration of the decaying weights. This approximation avoids any assumption about rates of decay of a minimizing profile.

\section{Achievability}
Fix $m,z$ as in Section~8.2. Use the same first state, including the two constant tails at $\pm t$, $t=T_0+z/L$. Set
\[
 d_0=\frac{z-\log(m\phi(0))}{a}.
\]
For a profile $h$ with the preceding slack and constant tails use, for $y\ge0$,
\[
 \ell(y)=ry+(t-ry)\,h(L(y-Y_0)-d_0)/a
\]
and extend by oddness. Around zero this equals the affine decoder. On the transition interval $(t-ry)/L\to a$ uniformly. The derivative is bounded almost everywhere by $r+(1+o(1))L^2\operatorname{Lip}(h)$, and elsewhere by $r$. The function is absolutely continuous on compact intervals, hence feasible for small $k$.

The central estimation contribution is bounded above by the cost of using $\ell$ on the entire Gaussian affine signal. Orthogonality makes its excess over the affine estimation cost precisely $\int(\ell-ry)^2\phi_v(y)\,dy$ with $v$ as in Section~8.2. The positive tail contributes $p\int(t-\ell(y))^2\phi(y-t)\,dy$, where $p\sim mP$ is its source mass. On the negative half-line this last integral including $p$ is $O(pL^2\bar\Phi(t))=o(kP)$, since $\ell$ is uniformly $O(L)$ and $a>1$.

On the positive half-line change variables to $d=L(y-Y_0)$. By \eqref{e81}, after division by $kP$ the sum for this side tends to
\[
 \int_{\mathbb R}\!\left[
 e^{-cd}h(d-d_0)^2+
 m\phi(0)e^{d-z}(a-h(d-d_0))^2\right]\,dd .
\]
For domination the first term vanishes far to the left and the second far to the right. On the remaining unbounded ends the exponential bounds following \eqref{e81} absorb a quadratic in $1+|d|$. Translating $d=u+d_0$ gives the common multiplier $(m\phi(0))^\theta e^{-\theta z}$ times $\mathcal H(h)$. The first-cost gain is unchanged. Reflect, approximate the infimum, and maximize in $m,z$. The lower limit of the gain is at least $G(D)$.

\section{Why joint redesign cannot improve the constant}
We give the details needed to apply the localization argument when the decoder need not be a posterior mean. Take feasible pairs within $o(kP)$ of the constrained infimum. Replace the first state by its largest pointwise minimizing response to the given decoder. This preserves the error guarantee. Each decoder has finite linear growth for its own $k$, so the convolution, ordering and selection arguments still apply. Write $F=f(X)$. The positive achievable gain gives cost below $J_{\rm lin}\le k\sigma^2$ eventually. Thus $\|F\|_2\le2\sigma$. Translating the state and decoder together by the mean of $F$ saves $k(\mathbb EF)^2$ while preserving feasibility, whence $(\mathbb EF)^2=o(P)$. We use this estimate without actually translating the best response.

The weak limit argument of Section~8.3 applies since the posterior estimation loss is no larger than the actual loss. Thus $F\to0$ in probability. For this section only, write $\mathcal D$ for the central event called $D$ in that section, reserving $D$ for the slope parameter. Define $\mu,t,\tilde g,h,w$ as in that proof, using the given decoder in place of the posterior. Here $h$ denotes the deviation from $ry$. The central estimate \eqref{e82} uses no decoder optimality. In \eqref{e83} use the actual improvement in place of $G_*$ and replace $k\mu^2$ by
\[
 k(\mu^2-2\mu\mathbb EF)
 \le k(\mu-\mathbb EF)^2
 = k\big(E_{\mathcal D^c}(t-qX)\big)^2.
\]
The identity follows from $E_{\mathcal D}(t-qX)=0$. Cauchy--Schwarz gives the same absorption as in \eqref{e84}. The bootstrap to \eqref{e85} is therefore unchanged.

The decoder envelope used after that bootstrap deserves attention. Since $\ell(F+V)$ has bounded second moment and $\operatorname{Lip}(\ell)=O(L^2)$, the triangle inequality gives $|\ell(0)|=O(1+L^2)$. Hence
\[
 |\tilde g(y)|\le C_0(1+L^2)(1+|y|).
\]
Outside $|y|\le C_3 L$ the polynomial factor is absorbed by the Gaussian tail upon increasing $C_3$. On the interval itself the lower bound on $w$ and \eqref{e85} still give $\mathcal R(0)=O(k^{1+\epsilon})$ for some $\epsilon>0$. The bound on $\mu-\mathbb EF$ and the mean estimate give polynomial smallness of $\mu$ in $k$. Consequently \eqref{e87} and the excluded interval argument hold by the exact first response. All errors discarded in Section~8.5 are still $o(kP)$ by the same exponent choices.

We can now retain the decoder in the window. The unrestricted square completion \eqref{e89} already shows that escaping $m,\bar z$ have nonpositive upper limiting contribution on that side. For finite limits $m\to m_0>0$, $\bar z\to z_0$, take the reflected scaled decoder
\[
 H_L(d)=\nu\tilde g(\nu(Y_0+d/L))/L,\qquad \nu\in\{-1,1\}.
\]
Its Lipschitz constant is at most $B/L^2$. For any subsequence contributing a finite lower bound to the net gain on this side, the estimation penalty is bounded by \eqref{e88} and that lower bound. The central weight alone bounds the $L^2$ norm of $H_L$ on $[-1,1]$ because $ry/L=o(1)$ there and $A_L$ is bounded below. Local uniform subsequential convergence follows, to a $D$-Lipschitz function $H$.

On each compact $d$ interval retain the central square with weight $(1-o(1))A_L$. For the other component discard only its conditional variance, using the mean $(a+o(1))L$ and reducing its density to $B_L$ by Jensen as in \eqref{e89}. The lower limiting penalty is at least
\[
 \int_{\mathbb R}\!\left[e^{-cd} H(d)^2+
 m_0\phi(0)e^{d-z_0}(a-H(d))^2\right]\,dd
 \ \ge\ K_D m_0^\theta e^{-\theta z_0}.
\]
The whole line follows by exhaustion. This holds for either sign separately. Subtract from \eqref{e88} and maximize. Each side contributes at most $\max\Psi_D$, including the escaping cases. This proves the matching upper bound. Monotonicity in $B$, comparison with the unrestricted and affine costs, and the limits of $G$ give the endpoint statements of Theorem~\ref{crossover}. \hfill$\square$

\section{Computing the constrained profile by one scalar equation}
The variational constant in \eqref{capconstant} has an explicit reduction. This also quantifies how the gain starts to fall at the critical slope. Write
\[
 h_0(u)=\frac{ae^{au}}{1+e^{au}},\qquad
 W(u)=e^{-cu}+e^u,\qquad D_c=a^2/4.
\]
For $0<D<D_c$ let $p<0<q$ be the two solutions of $h_0'(u)=D$, and put $F(u)=h_0(u)-Du$. Then $F$ decreases to $p$, increases from $p$ to $q$, and decreases after $q$. For $F(p)<s<F(q)$ let $\alpha(s)<p$ and $\beta(s)>q$ be the outer roots of $F(u)=s$.

\begin{proposition}\label{rampdecoder}
There is a unique $s$ in this interval satisfying
\begin{equation}\label{balance}
 \int_{\alpha(s)}^{\beta(s)} W(u)(s-F(u))\,du=0 .
\end{equation}
The minimizing profile agrees with $h_0$ outside $[\alpha(s),\beta(s)]$ and equals $Du+s$ inside. In particular
\[
 K_D-K=\phi(0)^\theta
 \int_{\alpha(s)}^{\beta(s)} W(u)(s-F(u))^2\,du .
\]
\end{proposition}
\begin{proof}
The integral in \eqref{balance} is continuous up to the endpoints. It starts negative and ends positive, by the three intervals of monotonicity of $F$. Its derivative in the interior is $\int_\alpha^\beta W(u)\,du>0$ because both boundary terms vanish. This proves existence and uniqueness. Call the resulting continuous profile $h_D$. The slopes on both exterior pieces are between zero and $D$, so the profile is feasible.

Completing the square pointwise subtracts $\mathcal H(h_0)$ from $\mathcal H(h)$ at the price of replacing the integrand by $W(h-h_0)^2$. For any feasible $h$ with finite energy it therefore suffices to show
\[
 \int_\alpha^\beta W(h_D-h_0)(h-h_D)\,du\ge0 .
\]
On this interval $h-h_D$ is nonincreasing by the slope bound. Also $h_D-h_0=s-F$ is positive on the left of the middle root and negative on the right. Subtract the value of $h-h_D$ at the middle root using \eqref{balance}. The product is now pointwise nonnegative. This proves the projection inequality and the formula for the excess.
\end{proof}

The scalar balance has elementary primitives because $W(u)h_0(u)=ae^u$. The excess can be integrated on a finite interval with endpoints determined by monotone scalar equations. A symmetric choice of the intercept based only on the midpoint of the logistic need not satisfy the weighted balance.

\begin{corollary}\label{thresholdlaw}
Let $\Delta=D_c-D\downarrow0$ and $\kappa=a^4/48$. Then
\[
 K_D-K\sim \frac{32\,\phi(0)^\theta}{105\,\kappa^{3/2}}\,\Delta^{7/2},
 \qquad
 1-\frac{G(D)}{G(\infty)}
 \sim\frac{K_D-K}{K\theta(C-1/c)} .
\]
\end{corollary}
\begin{proof}
At the origin $h_0(u)=a/2+D_cu-\kappa u^3+O(u^5)$. Set $\tau=\sqrt{\Delta/\kappa}$. On compact $v$ intervals,
\[
 \frac{F(\tau v)-a/2}{\Delta\tau}
     =v-v^3+O(\Delta),
\]
also with one derivative in $v$. The critical points divided by $\tau$ tend to $\pm1/\sqrt3$ by the expansion of $h_0'$. Thus the scaled intercept $(s-a/2)/(\Delta\tau)$ stays bounded between the two limiting extremal values up to $o(1)$. Both scaled outer roots stay bounded as well. Indeed at $v=\pm 2$ the cubic values strictly bracket those extrema and the exterior branches are monotone.

Along any convergent subsequence the limiting balance has constant weight $W(0)=2$ and cubic $v-v^3$. The two outer roots converge to the outer roots of the limiting level, allowing a double root at an endpoint by continuity of the exterior branches. The same sign and strict increase argument as in \eqref{balance} gives a unique limiting intercept, zero by oddness. Hence the scaled endpoints converge to $-1,1$. Rescaling the excess integral now gives
\[
 \frac{K_D-K}{\phi(0)^\theta\Delta^2\tau^3}
 \ \longrightarrow\ 2\int_{-1}^1(v-v^3)^2\,dv=\frac{32}{105}.
\]
The second equivalent follows by differentiating the power in Theorem~\ref{crossover} at $K_D=K$.
\end{proof}

The exponent $7/2$ describes a second limit in the function $G$. We first pass to small weights at a fixed ratio of slopes and only then approach the critical ratio. The argument does not provide a uniform error term when both limits are approached along an arbitrary sequence.

\headword{Numerical illustration.}
For reproducibility, a primitive for the integrand in \eqref{balance} is
\[
 \sum_{j\in\{-c,1\}}\frac{e^{ju}}j(Du+s-D/j)-ae^u .
\]
For each trial intercept bisect on the two exterior branches, then bisect in the intercept using the difference of the primitive at the two roots. Integrating the squared discrepancy gives the following values of $G(D)/G(\infty)$, rounded to six decimals. They illustrate the limiting variational problem. No numerical input from this table is used in the proofs.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$D/D_c$ & $\sigma=1$ & $\sigma=5$\\ \midrule
$0.25$ & $0.292070$ & $0.968958$\\
$0.50$ & $0.900199$ & $0.997350$\\
$0.75$ & $0.995024$ & $0.999875$\\
$0.90$ & $0.999847$ & $0.999996$\\
\bottomrule
\end{tabular}
\end{center}
At $\sigma=1$ and $D/D_c=1/2$ the line has intercept about $1.27848$ and joins the logistic near $-1.36068$ and $1.50901$. The intercept is below $a/2=4/3$. At $\sigma=5$ the same fractional cap retains much more of the gain. The power $1/[\theta(C-1/c)]$ in Theorem~\ref{crossover} is small in the latter example.

\section{Individual poles near the transition}
The real profile determines a complex scaling limit as well. Set $\rho=m_*\phi(0)e^{-z_*}$ and $A(z)=\mathbb E\exp(zF-F^2/2)$ for any unconstrained optimal state at weight $k$.

\begin{theorem}\label{localpoles}
For either sign $\nu$ the entire functions
\[
 D_{k,\nu}(w)=\frac{A(\nu(Y_0+w/L))}{A(\nu Y_0)}
 \quad\text{converge locally uniformly to}\quad
 \frac{1+\rho e^{aw}}{1+\rho}.
\]
In particular, for each fixed integer $j$, there is a simple pole of $g$ at
\[
 \nu\left(Y_0+\frac{-\log\rho+(2j+1)\pi i+o(1)}{aL}\right).
\]
On bounded domains of the $w$-plane whose boundaries avoid the limiting zeros these are all the poles for small enough $k$, counted with multiplicity.
\end{theorem}
\begin{proof}
For real $d$ integrate the logarithmic derivative $\nu g(\nu(Y_0+d/L))/L$ from zero to $d$. Section~8.6 gives convergence uniformly on compact real intervals by monotonicity. The limiting integral is $\log(1+\rho e^{ad})-\log(1+\rho)$. On complex disks use $|D_{k,\nu}(w)|\le D_{k,\nu}(\operatorname{Re}w)$. Local boundedness, Montel's theorem and the identity theorem give locally uniform convergence. Rouché's theorem on small circles about the simple zeros gives the result, with compactness excluding additional zeros away from those circles \cite{Ahl}. The logarithmic derivative has residue one at each such pole.
\end{proof}

Differentiation now gives convergence of the scaled slope $g'(\nu(Y_0+d/L))/L^2$ on compact real windows to $a^2\rho e^{ad}/(1+\rho e^{ad})^2$. Its maximum in the limiting profile is exactly the critical slope from Theorem~\ref{crossover}. For example, at $\sigma=5$ the threshold for $B/L^2$ is $10000/9801$. At each fixed sufficiently small $k$ the recurrent transitions farther out still force an unbounded derivative. The threshold concerns the first asymptotic term of the gain.

\section{The ramp coefficient as the weight vanishes}
There is a different combination of the two limits for the first controller. Let $I_k(f,g)$ denote the jump sum of Chapter~7 at weight $k$. The following is an iterated limit. We first take the slope limit at fixed weight.

\begin{theorem}\label{ramplimit}
Uniformly over optimal pairs at fixed $\sigma>1/2$ as $k\downarrow0$,
\[
 I_k(f,g)\sim \frac{2b m_*}{3\sigma}(c^3+1)\,L^4 P .
\]
In particular the same equivalent holds for the minimum of these sums, the coefficient of the reciprocal slope in Chapter~7.
\end{theorem}
\begin{proof}
Use the original coordinates and write $R(t)=\mathbb E(t-g(t+V))^2$. By the estimate for $\mathcal R(0)$ preceding \eqref{e87}, comparison with the original state $\mu$ gives, for every minimizing action $t$ at $x$,
\[
 |t|\le 2|x|+O(1),\qquad R(t)\le k(x-\mu)^2+O(k^{1+\epsilon}).
\]
Constants along an arbitrary sequence suffice. We first exclude extra jumps with both endpoints close to zero. On $|t|\le1$, $R''(t)=2+o(1)$ uniformly. Indeed $R(\mu)=o(1)$ with $\mu\to0$ gives $\int_{-M}^M g(y)^2\,dy=o(1)$ for fixed $M$. In the twice differentiated Gaussian convolution all terms involving $g$ or $g^2$ therefore vanish locally. Their tails are uniformly integrable by $|g(y)|\le2|y|+2\sigma$. The remaining term is the second derivative of $t^2$. Strict convexity forbids two minimizing endpoints in $[-1,1]$. By the excluded interval in Section~8.4 and the location of the two transitions, there are no other jumps between them.

Consider the positive transition $x_k$. Its lower endpoint divided by $L$ tends to zero and its upper endpoint divided by $L$ tends to $a$. For the latter assertion use the excluded interval and \eqref{e87} at the transition itself. The density satisfies
\[
 p(x_k)\sim LP\,e^{-bs_*}/\sigma=LP\,b m_*/\sigma .
\]
For $0<v<c$ we have $g(Lv+u)/L\to0$ at each fixed $u$. Monotonicity gives the upper bound by evaluating the profile at $Y_0+d/L$ and then sending $d\to-\infty$. The lower bound uses $g(0)=O(1)$. For $c<v<a$ the same argument with $d\to+\infty$ gives lower limit at least $a$. For the upper bound let $t_k$ be the upper minimizing endpoint. Since $R(t_k)=O(kL^2)$, there is a point of $[t_k,t_k+1]$ where $g=t_k+o(L)$, which bounds the preceding values by monotonicity. The linear envelope allows Gaussian integration in $u$. Thus, except at the transition in $v$,
\[
 L^{-2}D_g(x_k,Lv)\longrightarrow
 \begin{cases}
 v^2&0<v<c,\\
 (a-v)^2&c<v<a .
 \end{cases}
\]
The first charge and the conditional minimum are $O(kL^2)$ on this box. By domination the integral across the jump divided by $L^3$ tends to $(c^3+(a-c)^3)/3=(c^3+1)/3$.

It remains to control all later jumps. Fix $M>\max(1,s_*+1)$ and let $x(M)=\sigma(U_0+M/L)$. Between $x_k$ and $x(M)$ the total size of the other jumps is $o(L)$ by monotonicity and the outer state limit at $M+1$. Their densities are $O(LP)$ and their defects are $O(L^2)$. For $x\ge x(M)$ use the global action bound proved at the start of this proof and the decoder envelope. On each dyadic interval $[r,2r]$ with $r\ge x(M)$ the total jump length is $O(r)$ and each defect is $O(r^2)$. The sum over these intervals is bounded by a constant times $x(M)^3 p(x(M))$, by Gaussian decay. Dividing by $L^4P$ and taking the upper limit gives at most a constant times $e^{-bM}$, with the constant independent of fixed $M$. Let $M\to\infty$ and reflect for the second side. Since the sequence of weights and optimal pairs was arbitrary, this proves the uniform equivalent.
\end{proof}

Combining Theorem~\ref{ramplimit} with Theorem~8.1 yields the ratio
\[
 \frac{\min I_k}{J_{\rm lin}-J_*}
 \sim \frac{b(c^3+1)}{3\sigma a(C-1/c)}\,\frac{L^4}{k}.
\]
This ratio identifies a scale to examine for a joint limit on the first controller. A uniform remainder for the ramp construction would be needed to turn the ratio into such a joint law.

\chapterstart{Bounds at the benchmark}{Residue information and bounds at the classical benchmark}
\label{benchmark}

\begin{theorem}[Computer-assisted benchmark interval]\label{benchinterval}
At $\sigma=5$ and $k=1/25$,
\[
 \boxed{\quad 0.1561947<J_*<0.166922310114\quad}\,.
\]
The ratio of the endpoints is less than $1.069$.
\end{theorem}

The lower bound starts from the residue relaxation of Mergen \cite{Mergen}, who obtained $0.151612$. We keep cross products between neighboring gaps, a positive four-point correction, and a sharper curvature allowance for rounding. A further interpolation estimate uses the conditional costs at the central source points to limit the influence of the outer points. The upper bound evaluates one particular pair by rational arithmetic. Tseng and Tang \cite{Tseng} report the smaller numerical value $0.166897$ in a local search. Our objective here is a reproducible enclosure.

\section{The value of revealing a residue}
Let $G_d$ be the infimum when the decoder also observes $X\bmod d$. The encoder already knows this residue. Section VI of \cite{Mergen} conjectures convergence along successively halved spacings. We first treat all small spacings, with both controllers free to adapt.

\begin{theorem}\label{residue}
For fixed $k,\sigma>0$, an effective $C$ gives $0\le J_*-G_d\le Cd^2$ for all sufficiently small $d$. If one optimal monotone state has a jump, there is also a $c>0$ such that
\[
                 cd^2\le J_*-G_d
\]
for every sufficiently small $d$. In particular both bounds apply at the benchmark.
\end{theorem}
\begin{proof}
For the source density $p$ write $L_{d,r}H=d\sum_{j\in\mathbb Z}H(r+jd)$. For a locally absolutely continuous function decaying to zero with $H,H'$ integrable and distributional second derivative a finite measure,
\[
 |L_{d,r}H-\textstyle\int H|\le(d^2/8)|H''|(\mathbb R).
\]
Indeed the trapezoidal error on $[a,a+d]$ is the integral against $H''$ of $(x-a)(a+d-x)/2$. Endpoint atoms contribute zero. Apply this first to $p$ and $x^2p$. For small $d$, uniformly in $r$, the chain mass $L_{d,r}p$ lies in $[1/2,2]$ and the normalized second moment is at most $4\sigma^2$.

On a chain with probabilities proportional to $p(r+jd)$ consider a pair costing at most the zero pair plus one. Larger costs can be reduced by using the zero pair first. The state norm is at most $B=2\sigma+\sqrt{4\sigma^2+1/k}$. Its posterior decoder satisfies $|g(y)|\le2|y|+B$ by the decreasing residual tilt of Chapter~2. For such a decoder let $m(x)$ denote the minimum of the conditional loss $k(t-x)^2+\mathbb E(t-g(t+V))^2$, and let $a(x)$ be its largest minimizing state. Put $D=8+2B^2$. Then
\[
 0\le m(x)\le kx^2+D,\qquad |a(x)|\le2|x|+\sqrt{D/k}.
\]
The concave function $m(x)-kx^2$ has derivative $-2ka(x)$ almost everywhere by comparison with the active affine function. Thus for $H=pm$,
\[
 H''=p''m+4kp'(x)(x-a(x))+2kp-2kp\,da
\]
as measures. Since $a$ is monotone, integration by parts gives $\int p\,da=-\int p'a$. The total variation of $H''$ is bounded by
\[
 \int_{\mathbb R}\left[|p''|(kx^2+D)+k|p'|(16|x|+6\sqrt{D/k})+2kp\right]dx.
\]
The same envelopes verify the other quadrature hypotheses. After posterior replacement the unnormalized chain cost is at least $L_{d,r}H\ge\int H-Cd^2\ge J_*-Cd^2$. Average over $0\le r<d$ with $dr/d$. This argument applies to each feasible augmented policy and requires no selection of chain optimizers. Ignoring the residue proves $G_d\le J_*$.

For the reverse order estimate, keep a jumping optimal state $f$ and its continuous posterior $g$. For measurable $|b|\le1$ define
\[
 B_b(t)=\int (t-g(y))b(y)\phi(y-t)\,dy,\qquad H_b(x)=p(x)B_b(f(x)).
\]
Both $B_b$ and its derivative have at most linear growth by Gaussian integration. Thus $H_b$ is integrable and of bounded variation. On each unit interval use monotonicity and the linear bound on $f$ to bound the variation by a polynomial in the distance to zero times the maximum of $p+|p'|$ there. By Section~2.6, $f$ is analytic away from a locally finite exceptional set. Hence $H_b'$ consists of an $L^1$ density and its jump atoms alone. The remaining singular part would have to be atomless and supported on a countable set.

Write $Y=f(X)+V$ and $\omega=2\pi/d$. Projection of the residual onto the augmented information and testing against $b(Y)e^{-i\omega X}$ give
\[
 J_*-G_d\ge|\widehat H_b(\omega)|^2
          =|\widehat{H_b'}(\omega)|^2/\omega^2 ,
\]
where the Fourier kernel is $e^{-i\omega x}$. Suppose the quotient $(J_*-G_d)/d^2$ tended to zero along some sequence. Pass to a diagonal subsequence along which $e^{-i\omega x}$ converges to a unit phase $\xi_x$ at every jump $x$. The phases are chosen independently of $b$. The integrable part has transform tending to zero by the Riemann--Lebesgue lemma. With $t_x^\pm=f(x\pm)$, dominated convergence for the atoms gives
\[
 \int B_b(t)\,d\nu(t)=0,\qquad
 \nu=\sum_{x\text{ a jump}}\xi_x p(x)
            (\delta_{t_x^+}-\delta_{t_x^-}).
\]
Indeed the jump count of Section~2.6 and the linear envelope give absolute summability even with polynomial weights. All endpoints are distinct, since the optimal state is strictly increasing by the stationarity equation in Section~6.2. Thus $\nu$ is nonzero and purely atomic.

For a finite measure $\lambda$ put $A_\lambda(z)=\int e^{zt-t^2/2}\,d\lambda(t)$. Testing all $b$ and using continuity gives $A_\nu'=g A_\nu$ on the real line. For the law $\rho$ of $f(X)$, $A_\rho$ satisfies the same equation and is positive there. The quotient is constant, hence $A_\nu=C_0 A_\rho$ on the complex plane by analyticity. Evaluating on the imaginary axis and using uniqueness of Fourier transforms of finite measures gives $\nu=C_0\rho$, since the Gaussian weight is strictly positive. But $\rho$ is atomless by strict increase, a contradiction. This excludes a zero lower limit. The benchmark has jumps by Theorem~6.1.
\end{proof}

There is also a transfer of costs back to the original model. Test a fixed normalized chain against the continuous optimum's decoder with its best response. The same quadrature bound places the unnormalized chain minimum within $Cd^2$ of $J_*$. Starting from a normalized chain excess $\epsilon\le1$, use its posterior and the continuous-source best response. Their original excess is at most $2\epsilon+2Cd^2$, using the mass bound and enlarging $C$ to cover both quadratures.

\section{A chain with nineteen source points}
Hereafter take the benchmark parameters. Set $h=1/80$, $d=203h$, and $x_i=r+id$, $w_i=e^{-x_i^2/50}$ for $-9\le i\le9$. Drop the remaining nonnegative terms. Let $G(w)$ be the infimum of the sum of conditional costs weighted by these $w_i$, with no mass normalization. Common translation of inputs, states and decoder arguments and values leaves the possible cost vectors unchanged. Reflection gives
\[
 J_*\ge \frac{2}{5\sqrt{2\pi}}\int_0^{d/2}G(w(r))\,dr.
\]
We can restrict to ordered states $s_i=x_i+u_i$. Indeed posterior replacement and pointwise minimization give this order by adding the two optimality inequalities for any two inputs.

At a fixed observation $y$, put $W_i=w_i\phi(y-s_i)$ and $t_i=s_{i+1}-s_i$. The minimum loss density of the decoder is
\[
 \frac{\sum_{j<l}W_jW_l(s_j-s_l)^2}{\sum_j W_j}.
\]
Expand the differences as sums of gaps. The coefficient of $t_i^2$ is $\psi(\sum_{j\le i}W_j,\sum_{j> i}W_j)$, where $\psi(a,b)=ab/(a+b)$. The coefficient of $2t_{i-1}t_i$ is $(\sum_{j<i} W_j)(\sum_{j>i}W_j)/\sum_j W_j$. All other terms are nonnegative.

For a main link use $U,A,B,R=W_{i-1},W_i,W_{i+1},W_{i+2}$ in order, taking missing terms as zero. Monotonicity bounds the square coefficient below by
\[
 \psi(A+U,B+R)=\psi(A,B)+D_L+D_R+M,
 \qquad H=A+B,
\]
where
\begin{align*}
 D_L&=\frac{UB^2}{H(H+U)},\qquad D_R=\frac{RA^2}{H(H+R)},\\
 M&=\frac{UR[2ABH+UB(B+2A)+RA(A+2B)+URH]}
                {H(H+U)(H+R)(H+U+R)} .
\end{align*}
The mixed difference $M$ is increasing in each increment $U,R$ because $\psi_{ab}=2ab/(a+b)^3\ge0$. For the adjacent cross product on the left we retain the coefficient $C_L=UB/(U+A+B)$ by monotonicity in both outer sums. Reflection gives the same product with the other gap as main link. We specify its allocation below.

\section{Rounding and corrected integration}
Round all displacements to $h\lfloor u_i/h+Z\rfloor$ with one common uniform $Z$ in $[0,1)$. Every displacement and gap is rounded without bias to neighboring multiples of $h$, since $d/h$ is integral. Thus each error has magnitude at most $h$ and variance at most $h^2/4$. Nonnegative gaps remain nonnegative. Keep displacement indices $-360,\ldots,360$, replacing all others by one overflow symbol. Charge overflow effort at $360h$ and drop local losses involving its vertex. This only decreases the rounded charges.

\headword{Two points.}
For $a,b>0$ write $F(t)=t^2\int\psi(a\phi(y),b\phi(y-t))\,dy$. With $\lambda=\log(a/b)/2$, centering at the midpoint gives
\[
 F(t)=\frac{\sqrt{ab}}2 t^2\int_{\mathbb R}
 \operatorname{sech}(\pi z)\cos(2\lambda z)e^{-(1+4z^2)t^2/8}\,dz .
\]
Indeed $\int\operatorname{sech}(\pi z)e^{2ixz}\,dz=\operatorname{sech}x$ by moving the contour up by $i$ and taking the residue at $i/2$. The weight integrates to one. The second derivative of $t^2e^{-ct^2}/2$ equals $(1-5v+2v^2)e^{-v}$ at $v=ct^2$. Its absolute value is at most one by checking zero and $(9\pm\sqrt{33})/4$. Differentiation under the integral is justified by exponential decay. Thus $|F''|\le\sqrt{ab}$. Taylor's theorem, the rounding variances and $\sum\sqrt{w_iw_{i+1}}\le\sum w_i$ bound the expected excess in effort and binary terms together by $\epsilon_h\sum w_i$, where
\[
 \epsilon_h=(1/100+1/8)h^2 .
\]

For a positive integrand $P$ with $(\log P)''\ge-K$ on a cell of width $b_0$, use the lower integral $b_0P(\text{midpoint})(1-Kb_0^2/24)$. Integrate the quadratic lower tangent bound on the logarithm, pairing opposite offsets and using $e^{-x}\ge1-x$. For a rounded binary gap $x$, use cells of width $h$ on $[-6,6]$ about the link midpoint with $K=1+x^2/4$. Indeed a Gaussian mixture has logarithmic curvature equal to $-1$ plus the posterior variance of its centers.

\headword{Three points.}
Let $t,g$ be the main and preceding gaps, with rounded values $x,z$. Use coordinates relative to the left endpoint of the main link, so the centers for $U,A,B$ are $-g,0,t$. Write $x_-=(x-h)_+$ and $z_-=(z-h)_+$. At the rounded centers integrate the following terms, using zero elsewhere.
\[
\begin{array}{ccl}
\text{Rounded range}&\text{Interval}&\text{Integrand}\\ \hline
 z\le1.75,\ 3\le x\le9 &[0,7]&x^2D_L+2z_-x_-C_L\\
 z,x\le1.75 &[-4,4]& x_-^2D_L+z_-x_-C_L
\end{array}
\]
Reflect for the right side. The small gaps each receive half the cross term. With one large gap only one orientation charges it. These ranges are separated by more than $2h$, so different roundings of the same true gaps cannot switch between the two allocations.

Use midpoint cells of width $0.05$ with $K=1+((x+z)^2+x^2)/4$. The two denominator mixtures in $D_L$ have posterior variances bounded by one quarter of the corresponding squared spans. For $C_L$ only the larger span is needed. Divide each resulting integral by $1+0.000157+0.000027 B_0^2$, where $B_0=16$ for the second row and for the first row
\[
 B_0=\max(2x+z,21-2x+z)+0.06+2/(x-h).
\]

To justify the divisor, increase reduced prefactors to the true products. For either $P=D_L$ or $C_L$, including $t^2$ in $P$ only for the large square, the sum of the absolute log derivatives in $t,g$ is at most
\[
 2|y-t|+|y+g|+\mathbf1_{\{\text{large square}\}}\,2/t .
\]
This follows by differentiating in the two moving log densities, with derivative magnitudes at most two and one. For the small range the bound is below 16. For the large range maximize at $y=0,7$ and include $2/t$ for both terms. This gives a bound $B_*$ at the true gaps no larger than $21$ and no larger than $B_0$ for each active rounding.

Along the segment from true to rounded gaps, each negative log mixture contributes at most $h^2$ to the second derivative in the interpolation parameter, since a log sum adds a nonnegative variance to the mean log curvature. Numerator log terms and the optional log square have nonpositive curvature. The ratio of rounded to true integrands is thus at most $\exp(L+h^2)$, with $L$ the linear log term. Here $\mathbb EL=0$, $|L|\le21h$ and $\mathbb E L^2\le B_*^2 h^2/4$ by the triangle inequality in $L^2$. Consequently
\[
 \mathbb E e^{L+h^2}\le e^{h^2}(1+e^{21h}B_*^2 h^2/8)
     \le 1+0.000157+0.000027 B_*^2.
\]
Use the common smaller divisor based on $B_*$ and extend the positive expression to all roundings before averaging. Removing inactive outcomes and increasing the divisor on the others can only decrease the expectation. This is why correlations between gap errors and the range tests do not invalidate the calculation.

\headword{Four points.}
For $4\le x\le9$ assign each neighboring rounded gap to the first bin whose upper endpoint is at least that gap. The endpoints in units of $h$ are
\[
                    7,\ 10,\ 13,\ 16,\ 20,\ 27,\ 40,\ 72 .
\]
If either gap is beyond the bins use zero. Otherwise work on $[-1.5,1.5]$ about the true main midpoint, with cell width $h$. At a cell midpoint $y$ the nominal distances to the left and right main endpoints are $x/2+y,x/2-y$. True distances anywhere in the cell are within $h$ of those numbers. Bound each of $A,B$ below by increasing its nominal distance by $h$, and above by decreasing it by $h$. For $U,R$ add to the respective nominal distances the neighboring bin upper endpoints in physical units and another $2h$, giving lower weights. First reduce the increments to those lower weights by monotonicity of $M$. Keep them fixed and use lower main weights in its positive numerator and upper main weights in its denominator. Multiply by $(x-h)^2 h$ and sum over cells. This contribution is valid pointwise under every rounding.

\section{Integer minimization and numerical safeguards}
For each residue use integer units of $10^{-12}$. Convert each single effort, binary integral, oriented triple integral and four-point sum separately by
\[
               T(v)=\lfloor 999999900000\,v\rfloor .
\]
The factor includes the numerical allowance justified below. In particular the effort entry for a regular displacement $a$ in grid units is $T(w_i h^2 a^2/25)$. The following recursion specifies which four-point terms are retained.

\headword{A message for each ordered pair.}
Number the vertices from $0$ through $18$ in increasing order. Process regular symbols in increasing order followed by overflow, denoted by $\bot$. A gap between regular symbols $a,b$ is $(203+b-a)h$. Forbid negative gaps. A gap incident to $\bot$ is treated as infinite for bin and range tests and contributes no binary cost. Initialize a base table $P(b,a)$ with the first effort at $b$ when $a=\bot$ and infinity otherwise. Set all additions $E(b,a,q')$ to zero, with $q'$ one of the eight bins. Outside these bins use zero addition.

When appending vertex $j=1,\ldots,18$ with symbol $c$ after $b$, denote the new gap by $x$ and the preceding gap from $a$ to $b$ by $z$. Let $T_j(z,x)$ be the sum of both oriented triple entries on these three vertices, zero for $j=1$ or any missing vertex. For each feasible predecessor compute
\[
 v_a=P(b,a)+E(b,a,\operatorname{bin}(x))+T_j(z,x),
 \qquad v_*=\min_a v_a .
\]
The new base $P_{\rm new}(c,b)$ is $v_*$ plus the new effort and the binary entry for $x$. To set its additions, let $a_0$ be the first minimizer of the incoming row $P(b,\cdot)$, and $z_0$ its preceding gap. If $2\le j<18$, $4\le x\le9$ and $z_0$ belongs to a bin, set for each possible next bin $q'$
\[
 E_{\rm new}(c,b,q')=
 \min_a\{v_a+M_j(x,\operatorname{bin}(z),q')\}-v_* ,
\]
where $M_j$ is the integer four-point entry centered on the new link, zero for a missing bin. Otherwise set all new additions to zero. Replace both tables simultaneously. Return the smallest final base.

The addition is nonnegative. When retained it reoptimizes the predecessor for the specified future bin. When dropped it discards a nonnegative correction. Induction on the number of vertices therefore bounds the computed minimum above by the minimum with every applicable four-point correction included. The overflow predecessor is always permitted. For speed one may take $v_*=P(b,a_0)$ if $x$ or $z_0$ exceeds 9 or if both exceed $1.75$, since no triple or old addition then contributes for $a_0$. When no new additions are required, a predecessor whose incoming cost already exceeds the current minimum can be skipped. In units of the calculation $10^{17}$ suffices for infinity. Each converted entry is checked below $200\cdot10^{12}$ and a path uses fewer than 100 entries.

\headword{Floating-point part of the lower certificate.}
Use binary64 round-to-nearest, without fused contraction or reassociation, and signed 64-bit integers. At residue $r_j=j d/80$, $0\le j\le40$, form the standardized source arguments as $(203ih+r_j)/5$. Tabulate $\phi(m/160)$ at the integer indices needed by the integration formulas, using the multiplier $0.3989422804014327$. For both kinds of exponent evaluate $e^{-z}$, $z$ half the squared argument, by the reciprocal of the degree 240 positive exponential sum. Start at $s=1$ and for $l=240,\ldots,1$ replace $s$ by $1+sz/l$, then take $1/s$.

The maximum used noise argument is $(959+203+720)/160=11.7625$ in absolute value. Source arguments are at most $9.5d/5$. Thus $0\le z\le70$ and the relative Taylor deficit of the positive exponential sum is at most $70^{241}/241!<10^{-20}$. The following bounds explain why the deduction in $T$ is sufficient.
\begin{itemize}
\item Unit roundoff is below $1.12\cdot10^{-16}$. The grid products and sums have absolute argument error below $10^{-13}$ by adding their operand bounds. The exponent error is below $2\cdot10^{-12}$. In the positive Horner sum at most $3\cdot240+2$ rounding factors occur on each monomial path. Including the reciprocal and the normal constant, whose relative error is below $10^{-15}$ by Machin's formula, each weight or density has relative error below $4\cdot10^{-12}$.
\item Each weighted density has relative error below $10^{-11}$. Positive sums preserve the largest incoming relative error before rounding. For products and quotients add the absolute log errors. The combined numerator and denominator degree in the densities is at most nine, with fewer than 100 arithmetic roundings along each expanded path, and at most 960 nonnegative summands in an integral. These estimates give relative error below $2\cdot10^{-10}$. Used weighted densities exceed $10^{-40}$ and the positive formulas stay in the normal range. For the high-degree mixed term all noise arguments have magnitude below 7.
\item The remaining multipliers take fewer than 50 operations each. The midpoint factors exceed $0.99$, the divisors exceed one, and $21-2x+z\ge3$ in the large-gap rule. A positive reduced gap is at least $h$, with cancellation factor at most three. Subtracting $h$ at one mesh step gives exact zero. Thus nonzero multipliers incur relative error below $10^{-11}$. The $10^{-7}$ relative deduction covers these bounds including the final multiplication.
\end{itemize}

Write $N_j$ for the returned integer and $\Phi_j=10^{-12}N_j$. Partial sums are useful checks for reproduction.
\[
\begin{array}{c|r@{\qquad}c|r}
 j&\sum N_j& j&\sum N_j\\ \hline
 0\text{--}9&7716525769541&10\text{--}19&7716150195168\\
 20\text{--}29&7715888400363&30\text{--}39&7715751869882\\
 0&771673203085&40&771570559867
\end{array}
\]
The weighted sum $2\sum_{j=0}^{40}N_j-N_0-N_{40}$ is $61728529826690$. A diagnostic calculation with extended precision, a library exponential and the individual predecessor skip disabled gave the same 41 integers. A separate variable elimination test at residue zero, with two choices at each vertex, checked the recursion on a restricted set of $2^{19}$ policies. These comparisons share parts of the computation and do not establish the full bound on their own.

\section{Interpolation using the central action}
Set $q=d/80$ and $S(r)=\sum_i w_i(r)$. Rounding and the preceding minimization give
\[
           G(w(r_j))+\epsilon_h S(r_j)\ge \Phi_j .
\]
We derive a sharper interpolation factor than one obtained by taking the largest curvature of any weight. For any $r$ in a cell, fix a decoder and pointwise optimal responses on that chain. Let $m_i$ be their conditional costs and translate the entire pair as the residue varies, so these costs stay fixed. Set
\[
                 H(v)=\sum_i w_i(v)(m_i+\epsilon_h).
\]
If $H(r)\ge1$, it already dominates any convex combination of the computed $\Phi_j$, all below one. Otherwise $m_0<1/w_0(r)$ and $\sqrt{m_0}\le e^{d^2/400}<1.02$. At vertex $i$ the central action is available as a trial state. The triangle inequality for its two loss components gives
\[
              \sqrt{m_i}\le\sqrt{m_0}+|i|d/5 .
\]
On the full half-period $w_i''/w_i=(v+id)^2/625-1/25\le0.4$ for $|i|\le6$. For the other vertices the following are simultaneous upper bounds.
\[
\begin{array}{c|ccc}
 |i|&w_i''/w_i&w_i&m_i+\epsilon_h\\\hline
 7&0.540&0.00434&21\\
 8&0.705&0.000715&26\\
 9&0.890&0.000092&32
\end{array}
\]
Use $(|i|\pm1/2)d$ as the distance bounds and the degree 60 positive exponential sum in the denominators to check the middle column. Multiplying the last two columns by the excess of the first over $0.4$, summing and doubling gives less than $0.05$. Thus $H''\le0.4H+0.05$.

Let $\kappa=\sqrt{0.4}$. On $v=r_j+t$, $0\le t\le q$, put
\[
 l(t)=\frac{\sinh(\kappa(q-t))}{\sinh(\kappa q)},\qquad
 u(t)=\frac{\sinh(\kappa t)}{\sinh(\kappa q)} .
\]
The function $H+1/8$ dominates the solution of $y''=\kappa^2y$ with the same endpoint values, since a negative interior minimum of their difference is impossible. Hence at the original $r=r_j+t$,
\[
 H(r)\ge l(t)(\Phi_j+1/8)+u(t)(\Phi_{j+1}+1/8)-1/8 .
\]
The inequality also holds for $H(r)\ge1$ since $l+u\le1$. Take the infimum at $r$ to replace the left side by $G(w(r))+\epsilon_h S(r)$. Each interpolation coefficient integrates to $\tanh(\kappa q/2)/\kappa\ge(q/2)(1-0.4q^2/12)$ by $\tanh x\ge x-x^3/3$ for $x\ge0$.

The integral of $S$ with reflection and Gaussian normalization is at most one. Put $W=q(61728529826690)/10^{12}$. With $\sqrt{2\pi}<2.5066283$ by the alternating arctangent series for Machin's formula, rational assembly gives
\[
 J_*\ge
 \frac{(1-0.4q^2/12)W-0.05dq^2/12}{5\cdot2.5066283}
 -\epsilon_h
 >0.1561947 .
\]

\section{A rational feasible policy}
The first state is odd, vanishes outside $[-40,40]$ and uses seven positive branches. Divide the following boundaries by $10^7$.
\[
 0,\ 32946246,\ 99636103,\ 168723171,\ 241688412,\
 319720151,\ 370000000,\ 400000000 .
\]
On each branch rescale the argument linearly to $[-1,1]$. In the Legendre basis of degrees zero through four normalized at one, use the corresponding row divided by $10^8$.
\[
\begin{array}{rrrrr}
5850005&5848339&-2080&-412&2\\
656806624&11701177&53132&-2945&-81\\
1331217637&11771286&99687&-2284&-129\\
2038703116&12005414&142475&-1983&-174\\
2791859569&12424115&188925&-2084&-251\\
3595235249&7596259&89014&-269&-48\\
3600000000&0&0&0&0
\end{array}
\]
Use either incident branch at internal endpoints and set $f(0)=0$. The decoder is odd, zero outside $[-50,50]$, and piecewise cubic before clipping. We define it by the following rational calculation, so numerical conditioning in the original search is immaterial.

Put $Q=10^{42}$ and let brackets $[v]_Q$ mean rounding to the nearest multiple of $1/Q$, ties to even. Set
\[
 C=\frac{39894228040143267793994605994}{10^{29}},\qquad
 T(t)=\sum_{l=0}^{200}(-t)^l/l!,\qquad
 P(x)=C T(x^2/50)/5 .
\]
Machin's identity $\pi=16\arctan(1/5)-4\arctan(1/239)$ with 31 terms and the next alternating remainder gives $1/\sqrt{2\pi}<C<2/5$. Taylor's theorem gives $T(t)\ge e^{-t}$ on $t\ge0$. Thus $P$ majorizes the source density. Integrate
\[
 U_1=\int_{-40}^{40}P(x)(f(x)-x)^2/25\,dx
\]
exactly by polynomial integration on the branches. On each signed branch $I$, let $a$ be the nearest integer to 16 times its constant Legendre coefficient. Write $\delta=a/16-f(x)$. Conversion to powers of the rescaled argument and summing absolute coefficients give $|f|\le40$, $|\delta|\le3/16$. Compute the 22 moments
\[
 \mu_j=\left[\int_I P(x)\delta^j\,dx\right]_Q,\qquad 0\le j\le21 .
\]

For each positive odd $y\le799$ parametrize a bin by the observation $(y+z)/16$, $-1\le z\le1$. Use only branches with $|D|\le160$, $D=y-a$. The noise argument is $D/16+\delta+z/16$. Form coefficients
\[
 c_0=Q^{-1}\lceil QC T(D^2/512)\rceil,\quad
 c_1=-Dc_0/16,\quad c_j=(-Dc_{j-1}/16-c_{j-2})/j\quad(2\le j\le19).
\]
After the recursion increase $c_0$ by $10^{-20}$. For each branch set
\[
 b_{jr}=\left[c_j\binom jr16^{r-j}\right]_Q,\qquad
 0\le r\le j\le19 .
\]
For $l=0,1,2$ form $P_l(z)$, summing over retained branches and all such $(j,r)$, by
\[
 P_l(z)=\sum_{I,j,r} b_{jr} z^{j-r}
     \sum_{s=0}^l\binom ls a^{l-s}(-16)^s\mu_{r+s}.
\]
These are rounded integrals of the approximate joint density multiplied by $(16f)^l$, since $16f=a-16\delta$.

Let $A_{ij}=\int_{-1}^1 z^{i+j}P_0(z)\,dz$, $B_i=\int_{-1}^1 z^iP_1(z)\,dz$ for $0\le i,j\le3$. If $A_{00}\le10^{-22}$ take $d_i=0$. Otherwise solve $Ad=B$ by rational elimination in index order, checking positive pivots, and round each $d_i$ by $[\cdot]_Q$. With $d(z)=\sum_{i=0}^3d_i z^i$, take the decoder on this bin to be $d(z)/16$ clipped to $[-40,40]$. Use either incident value at ties and zero at the origin. Compute
\[
 U_2=\frac{2}{16^3}\sum_{y=1,3,\ldots,799}
    \int_{-1}^1\big(P_2(z)-2d(z)P_1(z)+d(z)^2P_0(z)\big)\,dz .
\]
The factor two reflects the bins. The three factors of 16 account for the squared residual and the integration variable. The polynomial degrees to integrate are at most 484 on a branch and 25 on a bin. Each even monomial of degree $j$ integrates to $2/(j+1)$ and each odd one to zero.

\section{Checks on the upper integral}
Before coefficient rounding the bin kernel majorizes the normal density. Indeed $|\delta+z/16|\le1/4$, and the degree 19 Taylor remainder of $e^{-v^2/2}$ about $D/16$ has magnitude at most
\[
 (1/4)^{20}\mathbb E |V|^{20}/20!
      =1/(4^{20}2^{10}10!)<10^{-20}
\]
by differentiating the Gaussian characteristic function. The recursion before the correction gives the Taylor polynomial multiplied by a common factor between $1/\sqrt{2\pi}$ and one. To check the upper end, bound the relative exponential truncation error by $e^{50}50^{201}/201!$ and the upward rounding in the factor by $e^{50}/Q$. The added constant therefore suffices even if a Taylor value is negative.

The following checks use the computed decoder, so errors in fitting it do not need propagation.
\begin{itemize}
\item The unrounded moments have magnitude below two by $T(t)-e^{-t}\le32^{201}/201!$ on the source range. Check $\sum |c_j|\le100$ for each retained kernel and $\sum |d_i|\le16000$ in each bin. The unrounded binomial coefficients in $b_{jr}$ are below $10^8$ in magnitude. Each product with a moment changes by at most $2\cdot10^8/Q$. The scaled squared residual has absolute coefficient sum bounded by $(640+16+16000)^2$. Even before division by $16^3$, multiplying these bounds by 14 branches, 210 terms per kernel, 800 bins and integration length two gives error below $10^{-18}$.
\item On the covered inputs clipping can only reduce the true loss. Every omitted branch and bin combination, including observations outside the grid, requires $|V|>9$. Hence the omitted loss is bounded by $6400\cdot2\phi(9)/9<10^{-14}$.
\item Outside the source grid $f=0$. Both charges together are at most $2(8+1/8)\phi(8)+1600\cdot2\phi(8)/8<3\cdot10^{-12}$ by integration by parts. For the two tail checks, positive exponential sums through degrees 99 and 119 give $e^{32}>7\cdot10^{13}$ and $e^{81/2}>3\cdot10^{17}$.
\end{itemize}
The rational calculations give $U_1\simeq0.13483541076157$ and $U_2\simeq0.03208689933986$ for orientation. The final integer check is
\[
 \left\lceil10^{12}(U_1+U_2)+12\right\rceil=166922310114 .
\]
The added allowance strictly exceeds the error bounds. This proves the upper endpoint and completes Theorem~\ref{benchinterval}. The interval leaves a genuine gap between the relaxation and the feasible strategy.

\chapterstart{What the value determines}{What the value determines about optimizers}
\section{Separating the two charges}
A cost approximation that cannot distinguish two policies might still distinguish their contributions to the objective. For fixed $\sigma$ write $V(k)=J_*$ in this chapter only, and let
\[
 A(f)=\mathbb E(f(X)-X)^2,\qquad
 H(f,g)=\mathbb E(f(X)-g(f(X)+V_0))^2,
\]
where $V_0$ denotes the observation noise. Denote the set of optimal pairs by $\mathcal O_k$, measured on coupled runs as in Chapter~4.

\begin{theorem}\label{charges}
The value is concave, nondecreasing and $\sigma^2$-Lipschitz on the positive half-line. Its one-sided derivatives satisfy
\[
 V'_+(k)=\min_{\mathcal O_k} A(f),\qquad
 V'_-(k)=\max_{\mathcal O_k} A(f).
\]
Outside a countable set of weights, all optima have the same first and second charges. At any computable differentiability point with computable $\sigma$, the charges are computable without a supplied modulus of differentiability.
\end{theorem}
\begin{proof}
The value is an infimum of increasing affine functions in $k$. Comparison with the zero pair gives $0\le A(f)\le\sigma^2$ at optimality, proving the Lipschitz bound by testing the lower-weight optimizer at the higher weight.

On a compact interval of positive weights the bounds of Section~2.2 are uniform. Given $k_j\to k$ and optimal pairs, extract coordinatewise converging posterior coefficients. Their decoders converge locally uniformly. Conditional losses for the varying weights converge uniformly on compact boxes. The uniform first-action bound, countable ties at the limit and dominated convergence give convergence of both realized actions in $L^2$ along the subsequence. Continuity of $V$ then gives a member of $\mathcal O_k$. This proves attainment of the displayed extrema and convergence of the charges along each such subsequence.

For $h>0$ every optimal pair at $k$ and every one at $k+h$ satisfy
\[
 A(f_{k+h})\le\frac{V(k+h)-V(k)}h\le A(f_k).
\]
Pass to subsequences as $h\downarrow0$ to get the right derivative identity. The left identity is the reversed comparison. The open intervals between unequal one-sided derivatives are disjoint by concavity. Each contains a distinct rational number. At all other weights the second charge is $V(k)-kV'(k)$.

For computable inputs take decreasing positive rational $h<k$ tending to zero and enclose the forward and backward secants by Section~2.4 with sufficiently small value errors, for instance $h^2$. The forward lower endpoint and the backward upper endpoint bracket every optimal $A(f)$. At differentiability their difference tends to zero. Stop at the requested width and obtain the second charge by interval arithmetic.
\end{proof}

There is a version that does not assume the tested policies are optimal. If $J(f,g)\le V(k)+\varepsilon$, then for $0<h<k$
\[
 \frac{V(k+h)-V(k)-\varepsilon}{h}\le A(f)
 \le\frac{V(k)-V(k-h)+\varepsilon}{h}.
\]
Indeed the same pair is feasible at both perturbed weights. Thus one may certify the split of the cost of every nearly optimal pair from three scalar value enclosures. The $1/h$ penalty makes the choice of step relevant.

\section{A further identity from scaling}
Let $F=f(X)$ at an optimum and $Y=F+V_0$. There is an additional relation
\begin{equation}\label{mom}
 k\left(\mathbb E[XF]-\mathbb E[F^2]\right)
 = H(f,g)-\mathbb E[g'(Y)^2].
\end{equation}
This identity can be derived from the Gaussian MMSE derivative \cite{MMSE}. We give a direct check that also specifies the sign of the second term.

Keep the decoder fixed and vary the first state to $(1+s)F$. The common linear bound on $g$, the quadratic bound on its derivative and the finite moments of the optimal state justify differentiation under expectation near $s=0$. At the minimum the first derivative divided by two vanishes. Its second-loss contribution is
\[
 \mathbb E[(F-g(Y))F(1-g'(Y))]
 =\mathbb E[\operatorname{Var}(F\mid Y)(1-g'(Y))].
\]
Use $g'(Y)=\operatorname{Var}(F\mid Y)$ to obtain \eqref{mom}. Since the posterior residual has conditional mean zero, the cross term with $g(Y)$ vanishes also in the calculation of $H$.

Combining this identity with $A(f)=\sigma^2+\mathbb E F^2-2\mathbb E[XF]$ gives
\[
 \mathbb E[g'(Y)^2]-\tfrac{k}{2}\mathbb E[F^2]
 =H(f,g)+\tfrac{k}{2}(A(f)-\sigma^2).
\]
At differentiability of $V$ the right side is fixed. The first two posterior slope moments thus supply consistency checks on a proposed solution, although the second one also involves the state variance.

\linespread{1.008}\selectfont
\chapterstart{Stability at the linear boundary}{Flat contact at the linear boundary and rigidity of ties}
\label{boundarychapter}
How expensive is a prescribed error in the first action at the transition from linear to nonlinear control? Ordinary quadratic growth fails. The obstruction comes from tail changes, while bounded relative changes everywhere still obey a quadratic estimate. Two independent continuations from an intermediate observation give a way to recover the loss in the tails.

\section{The boundary and the scales}
Let $F=f(\sigma U)$ and $Y=F+V$ as before. Parameterize a stationary affine pair by its state standard deviation $l>0$. Write
\begin{equation}\label{bparams}
 S=1+l^2,\quad x=l/\sqrt S,\quad r=x^2,\quad
 C=(1+x)^2,\quad K(l)=C-S^{-2}.
\end{equation}
The stationarity condition, reference cost, and signed offset are
\[
 k\sigma=l(k+S^{-2}),\qquad J_a=k(l-\sigma)^2+r,\qquad \tau=K(l)-k.
\]
The reference state is $lU$ and the decoder is $ry$. At $\tau=0$ we have $K(l)=(1+x)^2x(2-x)$ and $\sigma=\sigma_b(l)=\sqrt S/(2-x)$. Replacing $x$ by $1-q$ recovers the boundary in Lu and Li \cite[Theorem~1]{LuTwo} after squaring their weight parameter. We derive the estimates locally, with constants uniform for $l$ in any fixed compact subinterval of $(0,\infty)$ and $|\tau|$ sufficiently small.

For small $u>0$ put
\[
 \Lambda(u)=\sqrt{\frac{\log(1/u)}{\log\log(1/u)}},
 \qquad H(u)=\frac{\log(1/u)}{u^2}.
\]
Interpret $u\Lambda(u)$ as zero at zero, and $H(0)=+\infty$. Write $\tau_+=\max(\tau,0)$ and $d=\|F-lU\|_2$.

\begin{theorem}\label{flatcontact}
At $\tau=0$ the affine optimum is unique up to null sets and the minimum penalty at prescribed small distance has the following order, with the infimum over all measurable pairs.
\[
 \inf_{\|f(\sigma U)-lU\|_2=d}(J-J_a)\asymp d^2/\Lambda(d).
\]
For $0<\tau\ll1$ there are constants $B>a>0$ such that
\begin{equation}\label{bgain}
 e^{-BH(\tau)}\le J_a-J_*\le e^{-aH(\tau)} .
\end{equation}
For small $|\tau|$ and $0\le\epsilon\ll1$, any pair with $J\le J_*+\epsilon$ satisfies, possibly decreasing $a$,
\begin{equation}\label{baction}
 d+\|g(Y)-r(lU+V)\|_2
 \ \le\ A\left(\sqrt{\epsilon\Lambda(\epsilon)}+e^{-aH(\tau_+)}\right).
\end{equation}
At the boundary the first term gives the sharp order of the worst action error. The exponential estimates give the order of the logarithm, leaving the precise exponential constant open.
\end{theorem}

For fixed $\sigma>1/2$, $\sigma_b(l)$ increases with positive derivative from $1/2$ to infinity. At its solution $l_0$ set $k_c=K(l_0)$. The derivative of $l(k+S^{-2})$ in $l$ at the boundary is $D_0=C-4l_0^2/S^3>0$, since the subtracted term is at most $16/27$. The implicit function theorem gives a local analytic branch $l(k)$. Differentiating the stationarity equation and its restriction to the boundary gives
\[
 l'(k_c)=(\sigma-l_0)/D_0,\qquad
 \tau'(k_c)=-k_c\sigma_b'(l_0)/D_0<0 .
\]
Thus positive $\tau$ is comparable to $k_c-k$ on the nonlinear side. The branch is the best affine one nearby. Indeed its uniqueness at the boundary, proved below, confines all nearby affine minimizers to its neighborhood by coercivity and continuity, and a nonzero intercept only adds effort. The value has the affine branch's asymptotic Taylor expansion at the boundary to every order. It cannot extend real analytically through the boundary since it is equal to that branch on one side and strictly smaller on the other.

\section{Relative scores and the contraction deficit}
Let $p$ be the density of $Y$ and $q$ the centered normal density of variance $S$. Use
\[
 D=\int p\log(p/q),\qquad s=(\log(p/q))',\qquad I=\int p s^2 .
\]
The posterior mean is $g_F(y)=y+(\log p)'(y)=ry+s(y)$. Write $E=\|g(Y)-g_F(Y)\|_2^2$. At fixed decoder $ry$ the change in loss from $lU$ to $F$ is $(k+S^{-2})d^2$ by stationarity. Orthogonal projection therefore gives
\begin{equation}\label{bid}
 J-J_a=G+E-\tau d^2,\qquad G=Cd^2-I .
\end{equation}
This is the coupled form of the affine comparison in \cite[Lemmas 4--5]{LuTwo}. Their relative Fisher inequality already includes a terminal entropy term. We keep track also of the conditional variance discarded in the contraction step. For the underlying semigroup approach see \cite[Section~3]{CEP}.

Set $b=l/(\sqrt S+l)<1/2$. For $b\le v<1$ take $Y_v=F+\sqrt v Z$ and $Y=Y_v+\sqrt{1-v}Z'$ with independent standard normal noises independent of $U$. Write $p_v,q_v,D_v,s_v,I_v$ for the corresponding objects with reference variance $l^2+v$. Put $a_v=(l^2+v)/S$. The score of $p_v$ averages conditionally to the score of $p$, while $\mathbb E[Y_v\mid Y]=Y+(1-v)(\log p)'(Y)$. Consequently
\[
 s(Y)=\mathbb E[a_vs_v(Y_v)\mid Y],\qquad
 B_v=\mathbb E|a_vs_v(Y_v)-s(Y)|^2=a_v^2I_v-I .
\]
By conditioning on $U$ and comparing Gaussian shifts, $2D_b\le d^2/b$. Both densities evolve by the heat equation, giving $2D'_v=-I_v$ by integration by parts. Since $\int_b^1 a_v^{-2}\,dv=S(1-b)/(l^2+b)=1/(bC)$, integration yields
\begin{equation}\label{bdeficit}
 2D+\int_b^1 B_v/a_v^2\,dv\ \le\ G/(bC).
\end{equation}
One can first use bounded states, for which Gaussian tails justify integration by parts. For $L^2$ truncations the smoothed scores converge locally uniformly and have a common linear bound at each fixed noise level by the posterior residual estimate of Section~2.2. The observations converge in $L^2$, so uniform integrability gives convergence of $I_v$ and $I$. Apply Fatou to the variance terms and to $q\Psi(p/q)$, where $\Psi(z)=z\log z-z+1$. This proves \eqref{bdeficit} in general. In particular $G\ge0$ and $G=0$ forces $D=I=d=0$. Equation~\eqref{bid} proves uniqueness for $\tau\le0$.

\section{Two continuations from an earlier observation}
\begin{lemma}\label{brecovery}
For $\|F\|_2\le M$ and sufficiently small $G>0$,
\[
 I\ \lesssim\ G\Lambda(G).
\]
The constants can be bounded effectively in terms of $M$ and the compact range of $l$.
\end{lemma}
\begin{proof}
In this proof implicit constants depend only on those bounds. Choose $v\in[1/2,3/4]$ with $B_v\le4G/(bC)$ by \eqref{bdeficit}. Choose $R$ by
\[
 q(R)=K_1 R G,\qquad
 K_1=10^4(1+M)\big(1+(2bC)^{-1}\big).
\]
Then $R\asymp\sqrt{\log(1/G)}$. We take $G$ sufficiently small throughout. The score satisfies $|s(y)|\le 2|y|+M$ by the decreasing tilt in the squared residual. On $[-R,R]$ one has
\begin{equation}\label{bcore}
 1/2\le p/q\le2.
\end{equation}
Indeed, starting from a violation, move toward the center along a segment of length $1/(100(1+M)R)$ in the interval. The log ratio changes by at most $1/20$, so $\Psi(p/q)>1/20$ there. Integrating against $q\ge q(R)$ contradicts $D\le G/(2bC)$.

\headword{Interior.}
For $|y|\le R-1$ the posterior has bounded variance uniformly in $R$. In fact, for $t=\pm1$,
\[
 \mathbb E[e^{t(F-ry)}\mid Y=y]
 =e^{t^2r/2}\frac{p(y+t)/q(y+t)}{p(y)/q(y)}
 \le4e^{1/2}.
\]
This bounds the second moment about $ry$. Given $F,Y$, the law of $Y_v$ is normal with mean $vY+(1-v)F$ and variance $v(1-v)$. Thus $\operatorname{Var}(Y_v\mid Y=y)$ is bounded in this interior. Differentiation of the conditional mean representation gives
\[
 s'(y)=\frac{\operatorname{Cov}(a_v s_v(Y_v),Y_v\mid Y=y)}{1-v}.
\]
Cauchy--Schwarz and \eqref{bcore} yield $\int_{|y|\le R-1}q|s'|^2\lesssim B_v\lesssim G$.

Take a cutoff $\chi$ equal to one on $|y|\le R-2$, tapering linearly to zero at $R-1$ in absolute value. Set $u=\chi^2s$ and $Z_0=\int \chi^2 p s^2$. Since $ps=(p-q)'+(y/S)(p-q)$, integration by parts gives
\[
 Z_0=\int (p-q)\big((y/S)u-u'\big),\quad
 \int q\big((y/S)u-u'\big)^2=\int q\big((u')^2+u^2/S\big).
\]
The second identity follows by expanding and integrating the cross term. It avoids a factor $R^2$ in the estimate. On the support of $u$, $\int (p-q)^2/q\le4D$ by \eqref{bcore}. The last integral in the display is $O(G+Z_0)$ since $|\chi'|\le1$. Hence $Z_0^2\lesssim G(G+Z_0)$ and
\begin{equation}\label{binner}
 \int_{|y|\le R-2}p s^2\lesssim G .
\end{equation}

\headword{Far tail.}
Set $h=\sqrt{\log R}/8$ and take $R$ large enough that $h\ge1$. On $|y|>R+h$ use $t=(y^2-R^2)/(4S)$ in $pt\le q\Psi(p/q)+q(e^t-1)$. The integral of $qe^t$ there is at most $4Sq(R)/R=O(G)$ by $y^2-R^2\ge2R(|y|-R)$. Since $t\gtrsim Rh$ and $1+y^2\lesssim (R/h)t$, we obtain
\begin{equation}\label{bouter}
 \Pr(|Y|>R+h)\lesssim G/(Rh),\qquad
 \int_{|y|>R+h}p s^2\lesssim GR/h .
\end{equation}
Also $\Pr(|F|>R+h)\le2\Pr(|Y|>R+h)$ by the independent noise sign.

\headword{Intermediate shell.}
From the same $Y_v$ draw a second terminal observation $Y'=Y_v+\sqrt{1-v}Z''$ with fresh independent standard normal $Z''$. Given $Y_v$, $Y,Y'$ are independent with the same law. Therefore
\[
 \mathbb E|s(Y)-s(Y')|^2
 =2\mathbb E\operatorname{Var}(s(Y)\mid Y_v)\le2 B_v ,
\]
using $a_vs_v(Y_v)$ as predictor. On the event
\[
 A=\{R-2<|Y|\le R+h,\ |F|\le R+h\},
\]
the conditional law of $Y'$ given $F,Y$ is Gaussian with mean $vY+(1-v)F$ of magnitude at most $R+h$ and variance $1-v^2\in[7/16,3/4]$. It puts at least $c_0R^{-1/2}$ mass on $[-R+2,R-2]$. Indeed, a unit interval inside this core lies within distance $h+3$ of the mean. Its mass is at least $(2\pi)^{-1/2}\exp(-8(h+3)^2/7)$, which suffices since $h+3\le4h$.

Multiply $s(Y)^2\mathbf1_A$ by this conditional probability and average. On the event that $Y'$ lies in the core use $s(Y)^2\le2(s(Y)-s(Y'))^2+2s(Y')^2$. By \eqref{binner} the result is $O(G)$. Thus the contribution of $A$ is $O(\sqrt R\,G)$. The rest of the shell has $|F|>R+h$ and $s(Y)^2=O(R^2)$, so \eqref{bouter} bounds it by $O(GR/h)$. Adding the three regions gives $I\lesssim GR/h\asymp G\Lambda(G)$.
\end{proof}

\section{Matching scales by changing a Gaussian tail}
\begin{proof}[Proof of Theorem~\ref{flatcontact}]
Since $C d^2=I+G$, Lemma~\ref{brecovery} gives $d^2\lesssim G\Lambda(G)$ for small positive $G$. At the boundary and small $d$ we may take $M=l+d$, and $G\le Cd^2$. Thus $G\gtrsim d^2/\Lambda(d)$ by monotonicity of $u\Lambda(u)$ near zero and $\Lambda(c d^2/\Lambda(d))\sim\sqrt{2}\Lambda(d)$ for each fixed $c>0$. This proves the lower penalty estimate.

For a pair of excess at most $\epsilon$, comparison with zero gives $\|F\|_2\le\sigma+\sqrt{\sigma^2+\epsilon/k}$. By \eqref{bid}, $G+E\le\epsilon+\tau_+ d^2$. If $\epsilon\ge\tau_+ d^2$, then $d^2\lesssim\epsilon\Lambda(\epsilon)$, including the zero case by continuity. Otherwise $d^2\lesssim \tau_+ d^2\Lambda(2\tau_+ d^2)$. With $w=\log(1/(2\tau_+ d^2))$ this gives $w\gtrsim\tau_+^{-2}\log w$. First $w\gtrsim\tau_+^{-2}$, then $w\gtrsim H(\tau_+)$. This gives the exponential term of \eqref{baction}. The second distance is at most $\sqrt E+\sqrt I+rd\le\sqrt{\epsilon+\tau_+d^2}+(\sqrt C+r)d$. At an optimum $J_a-J_*\le\tau d^2$ when $\tau>0$, yielding the upper bound of \eqref{bgain}.

For the reverse bounds we quantify the tail comparison of \cite[Lemma~2]{LuTwo}. The conditional affine cost at $U=u$ is $k\sigma(\sigma-l)u^2+r^2$. Let $R\ge2$, $P_R=\bar\Phi(R)$. Replace the state by $tR$ for $U\ge R$, and replace the decoder by $tR$ for $y\ge t'R$, where $\sqrt S<t'<t$ are bounded. The change in cost satisfies
\begin{align*}
 \frac{\Delta J}{P_RR^2}
 &\le k\big[(t-\sigma)^2-\sigma(\sigma-l)\big]\\
 &\quad+O\left(R^{-2}+e^{-(t-t')^2R^2/2}+e^{-(t'^2/S-1)R^2/2}\right).
\end{align*}
Indeed $\phi(R)R/(1+R^2)\le P_R\le\phi(R)/R$ gives conditional moments $R+O(1/R)$ and $R^2+O(1)$ on the changed tail. There only a noise below $-(t-t')R$ incurs estimation loss, bounded by a constant times $R^2+V^2$. Off the tail, bound the extra loss by the unrestricted integral of $(lU-tR)^2$ on $lU+V\ge t'R$. Gaussian regression gives $O(R^2\bar\Phi(t'R/\sqrt S))$, as required.

The larger root of the leading term is $T=\sigma+\sqrt{\sigma(\sigma-l)}$. At the boundary $T=\sqrt S$ by \eqref{bparams}. At fixed $l$, $\sigma=l(1+S^{-2}/k)$, so $T-\sqrt S\asymp\tau$ for small $\tau>0$ by differentiation. Set $t=\sqrt S+2(T-\sqrt S)/3$ and $t'=\sqrt S+(T-\sqrt S)/3$. The leading term is negative of order $\tau$ since $T-\sigma$ is bounded below. Choose $R=B_1\sqrt{\log(1/\tau)}/\tau$ with sufficiently large $B_1$. The errors are $o(\tau)$, giving gain at least a positive constant times $\tau P_RR^2$, hence the lower bound in \eqref{bgain}.

At $\tau=0$ instead take $t=\sqrt S+4\sqrt{\log R}/R$ and $t'=(\sqrt S+t)/2$. Then $\Delta J\lesssim P_RR^2\sqrt{\log R}/R$, while
\[
 d(R)^2=\mathbb E[(tR-lU)^2\mathbf1_{\{U\ge R\}}]
 \sim(\sqrt S-l)^2 P_R R^2 .
\]
Thus $\log(1/d(R))\sim R^2/4$. The positive continuous function $d(R)$ tends to zero and attains every sufficiently small positive distance, proving the matching upper estimate. Taking $d=c\sqrt{\epsilon\Lambda(\epsilon)}$ for a small fixed $c$ proves sharpness in \eqref{baction}.
\end{proof}

By \eqref{bid} and \eqref{bgain}, every optimizer on the nonlinear side has $d^2\ge e^{-BH(\tau)}/\tau$. Hence the order $H(\tau)$ on the logarithmic scale applies also to the distance of each optimum from the affine branch. It need not apply to the separation between two different optima.

\section{The affine variation operator}
The tail perturbations above are small in mean square. In the stronger norm $\|h/(1+|u|)\|_\infty$ on state changes they need not be small. We now establish local quadratic growth in this norm, in the sense that the loss dominates the squared mean square distance on a neighborhood defined by the stronger norm.

Write $\nu$ for standard Gaussian measure, $h(u)=f(\sigma u)-lu$, $t_v=lu+vh(u)$ for $0\le v\le1$, and $p_h$ for the observation density. Put $A=k+S^{-2}$. Define $B_h:L^2(\nu)\to L^2(dy)$ by its kernel relative to $\nu$,
\begin{equation}\label{bhkernel}
 B_h(y,u)=\frac{\int_0^1[1+(t_v-ry)(y-t_v)]\phi(y-t_v)\,dv}{\sqrt{p_h(y)}} .
\end{equation}
Integrating the derivative in $t$ of $(t-ry)\phi(y-t)$, whose input average at $t=lu$ vanishes, gives $B_hh=(g_F-ry)\sqrt{p_h}$. Equation~\eqref{bid} becomes
\[
 J-J_a=A\|h\|_2^2-\|B_hh\|_2^2+E .
\]
At $h=0$, for the orthonormal probabilists' Hermite polynomials $H_n$,
\begin{equation}\label{bhermite}
 B_0 H_n(y)=S^{-1}(n+1)x^n H_n(y/\sqrt S)\sqrt{q(y)} .
\end{equation}
Indeed conditioning the Hermite generating function gives $\mathbb E[H_n(U)\mid lU+V=y]=x^nH_n(y/\sqrt S)$. Varying the state in direction $H_n$ differentiates the output density to $-\partial_y[q(y)x^nH_n(y/\sqrt S)]$. Differentiate the score representation of the posterior, using $(\phi H_n)'=-\sqrt{n+1}\phi H_{n+1}$ and $H_{n+1}'=\sqrt{n+1}H_n$. Gaussian kernels and finite polynomial moments justify the pointwise differentiation. By completeness and the arithmetic-geometric mean inequality,
\[
 \|B_0\|_{\rm op}\le1,\qquad
 (1-x^2)(n+1)x^n\le(1-x^2)\sum_{j=0}^n x^{2j}\le1 .
\]

The kernels converge in Hilbert--Schmidt norm to the unperturbed kernel at $l_0$ as $l\to l_0$ and $\|h/(1+|u|)\|_\infty\to0$. To see this, for each small $\eta>0$ the quadratic $u^2+(y-t_v)^2$ lies between $(1\pm\eta)(u^2+(y-l_0u)^2)\pm\eta$ with the corresponding signs, by the assumed envelope. This holds also with the second square doubled. Integrating the upper bound at $v=1$ in the density gives $p_h(y)\ge c_\eta e^{-(1+\eta)y^2/(2(1+l_0^2))}$. The squared numerator times $\phi(u)$ is at most a polynomial times a constant times $\exp(-(1-\eta)(u^2/2+(y-l_0u)^2))$. Their quotient is integrable for sufficiently small $\eta$, because
\[
 \min_u\big(u^2/2+(y-l_0u)^2\big)=y^2/(1+2l_0^2)
\]
has coefficient strictly greater than $1/(2(1+l_0^2))$. Dominated convergence proves the assertion. Since $A=C>1$ at the boundary, we obtain the following conclusion on both sides of it.

\begin{proposition}\label{blocal}
Near a fixed boundary point there are $\lambda,\delta>0$ such that every pair with $|f(\sigma u)-lu|\le\delta(1+|u|)$ almost everywhere satisfies $J-J_a\ge\lambda d^2$.
\end{proposition}

\headword{The two affine minimizers at the benchmark.}
At any stationary pair the same argument works if $A>\|B_0\|_{\rm op}^2$. Conversely a mode whose squared singular value exceeds $A$ gives improvement. Approximate that mode in $L^2$ by a bounded compactly supported function of the same parity preserving the strict inequality, multiply by a sufficiently small scalar and replace the decoder by the posterior.

At $\sigma=5$, $k=w=1/25$ the affine cost at slope $a$ satisfies
\[
 (1-a)^2+\frac{a^2}{w+a^2}-(1-w)
 =\frac{(a(1-a)-w)^2}{w+a^2}.
\]
Thus the minimizing slopes are $a_\pm=(5\pm\sqrt{21})/10$. For both $x^2=a$, $S^{-1}=A=1-a$. The ratios of the squared singular values to $A$ are $(1-a)(n+1)^2a^n$. For $a_-$ these decrease from $1-a_-<1$ since $\sqrt{a_-}<1/2$. For $a_+$ one has $0.958<a_+<0.959$, so the first five ratios are below one and the sixth exceeds one. Thus the smaller slope is strictly locally stable in the weighted neighborhood and the larger admits arbitrarily small improving odd perturbations. Both give cost $0.96$.

\section{Normalized differences escape to the tails}
\begin{theorem}\label{bescape}
Fix $\sigma>1/2$ and let $k_j\to k_c$. For each $j$ take two distinct pairs from the union of all optimal pairs and the reference stationary affine pair. Use canonical versions and put
\[
 d_j=\|f_{1j}(X)-f_{2j}(X)\|_2,\qquad
 h_j(u)=(f_{1j}(\sigma u)-f_{2j}(\sigma u))/d_j .
\]
Then $d_j\to0$ and $h_j\rightharpoonup0$ in $L^2(\nu)$. On each fixed compact interval $I$ the functions are eventually smooth, and for every nonnegative integer $m$,
\[
 \|f_{1j}-f_{2j}\|_{C^m(I)}+\|g_{1j}-g_{2j}\|_{C^m(I)}=o(d_j).
\]
\end{theorem}
\begin{proof}
By \eqref{baction} both states converge in $L^2$ to $l_0U$. Monotonicity and continuity of the limit upgrade this to locally uniform convergence of the encoders. The posterior formulas converge locally with all derivatives by Gaussian smoothing and the positive limiting density. Write
\[
 R_{ij}(t)=\int(t-g_{ij}(y))^2\phi(y-t)\,dy,\qquad
 L_{ij}(t)=k_jt+R_{ij}'(t)/2 .
\]
By the common linear decoder envelope $L_{ij}$ converges smoothly on compact sets to $A_*t$ with $A_*=C(l_0)>1$. The equations $L_{ij}(f_{ij}(z))=k_j z$ hold at all inputs, including for the stationary affine pair. On a compact interval containing all relevant state values in its interior the derivatives of $L_{ij}$ are eventually positive. Inversion gives smooth convergence of the encoders there.

Extract a weakly converging subsequence $h_j\rightharpoonup h$. Suppress $j$ on the individual policies and densities. Put $t_v(u)=f_2(\sigma u)+v d_j h_j(u)$. Subtracting posterior numerators as in \eqref{bhkernel} gives
\[
 w_j(y)=\frac{g_1(y)-g_2(y)}{d_j}
 =\frac{\int h_j(u)\int_0^1[1+(t_v-g_2(y))(y-t_v)]\phi(y-t_v)\,dv\,d\nu(u)}
 {p_1(y)} .
\]
On compact observation intervals the kernels and each fixed derivative converge in $L^2(\nu)$ uniformly in $y$ by domination and the next derivative bound. Weak convergence is uniform against a compact family of test functions by finite nets. Thus $w_j\to(B_*h)/\sqrt{q_*}$ smoothly there, where stars refer to the unperturbed boundary.

There is also a uniform bound
\[
 |w_j(y)|\le C_1(1+|y|)^N e^{(1/2-\beta)y^2+C_1|y|},\qquad \beta>0 .
\]
Indeed the numerator is bounded by the kernel's $L^2(\nu)$ norm. For $|u|\le c|y|$ with small fixed $c$, the common linear state envelope gives Gaussian decay in large $|y|$. On the complement the input tail absorbs polynomial factors with Gaussian decay. A fixed positive mass lies at bounded states, yielding $p_1(y)\gtrsim e^{-y^2/2-C_1|y|}$.

Finally subtract the first-response equations, with $t=f_2(\sigma u)$ and $\bar g=(g_1+g_2)/2$. Differentiation of the two squared losses gives
\[
 h_j(u)\int_0^1 L_{1j}'(t_v(u))\,dv
 =\int w_j(y)[1+(t-\bar g(y))(y-t)]\phi(y-t)\,dy .
\]
The bound on $w_j$ permits passage to the limit on the right with all fixed derivatives on compact $t$ intervals. The left multiplier converges smoothly to $A_*$. Hence $h_j$ converges locally smoothly to a representative of its weak limit, and the equation becomes $A_*h=B_*^*B_*h$ by \eqref{bhkernel}. Since $\|B_*\|\le1$, $h=0$. The argument applies to every weakly converging subsequence.
\end{proof}
In particular every fixed finite-dimensional projection captures a vanishing fraction of the first-state difference energy. This holds even if $d_j$ is much smaller than the distance to the affine pair.

\section{Rigidity at arbitrary positive parameters}
For this section $\sigma,k>0$ are fixed. Use the largest minimizing representative of each optimum. In the notation of the preceding proof let $P(t)=kt^2+R(t)$ and $T=P'/(2k)$. As in Section~2.6, $T(f(z))=z$ and
\[
 |P(w)|\lesssim (1+|w|^2)e^{(\operatorname{Im}w)^2/2}.
\]
On the image of each open interval of continuity the state law has distribution function $\Phi(T(t)/\sigma)$ by strict monotonicity, hence density
\begin{equation}\label{bdensity}
 \rho(t)=\frac{T'(t)}{\sigma\sqrt{2\pi}}e^{-T(t)^2/(2\sigma^2)} .
\end{equation}
The complementary open gaps carry no mass, nor do their endpoints. The endpoints are locally finite also in the state coordinate since $T$ maps each endpoint to its jump input and is bounded on compacts.

\begin{proposition}\label{bident}
Every finite collection of distinct optimal state laws is linearly independent. This holds also after Gaussian convolution. Two distinct canonical optimal encoders at $L^2$ distance $d$ agree at most $O_{k,\sigma}(1+R^2+\log_+(1/d))$ times on $[-R,R]$.
\end{proposition}
\begin{proof}
First recall a short exponential independence argument. If $H$ is entire and $e^H$ a quotient of nonzero finite-order entire functions, $H$ is polynomial. Indeed center at a point where the denominator is nonzero. Jensen's formula bounds the circular mean of the negative log part of the denominator by the mean of its positive log part plus a constant. Thus the mean of $(\operatorname{Re}H)^+$ grows at most polynomially with radius. The mean of $\operatorname{Re}H$ is fixed, so Fourier coefficients bound each Taylor coefficient of positive index $n$ by $O((1+r)^m/r^n)$ with common $m$. Let $r\to\infty$. Consequently exponentials of finite-order entire functions with pairwise nonpolynomial differences are independent over the field of quotients of finite-order entire functions. Otherwise divide a shortest relation by its last term and differentiate. The field is closed under differentiation by Cauchy's bounds. Minimality forces each remaining ratio of terms to be constant, contradicting the preceding observation.

Distinct optima have $T_1\ne T_2$ since otherwise the potentials differ by a constant. Also $T_1\ne-T_2$ by coercivity. If $T_1^2-T_2^2$ is polynomial, each factor $T_1\pm T_2$ has finitely many zeros. Divide out the monic zero polynomials. The remaining factors are zero-free with constant product, hence exponentials of polynomials by the preceding argument and existence of entire logarithms. After adjusting signs their logarithms can be chosen real on the real line. Both factors grow at most polynomially there, so the opposite exponential parts must be constant. Thus both $T_i$ are polynomial, forcing quadratic $P_i$ by real-axis growth and coercivity. These optima are affine, with zero intercept by translation.

In any purported nontrivial linear relation among the laws, choose an active interval of a component with nonzero coefficient avoiding every endpoint of every component. The density identity \eqref{bdensity} on this interval extends to an entire identity. Group all affine terms as a single finite-order coefficient multiplying $e^0$. This coefficient cannot vanish identically if present, by comparing Gaussian decay rates for distinct slopes. The remaining exponential arguments differ from one another and from zero by nonpolynomials by the factor argument. Independence contradicts the identity. Gaussian convolution is injective by characteristic functions.

For the count put $H=T_1-T_2$, $L=1+\log_+(1/d)$. Choose $r\ge1$ of order $\sqrt L$ so the common linear state envelope makes the squared difference integral outside $[-r,r]$ at most $d^2/2$. Bound the states on $[-r-1,r+1]$ by $S_0=O(1+r)$ and set $m=\max_{[-S_0,S_0]}|H|>0$. If $m<1/2$, put $h=2m$. Then
\[
 f_1(z-h)\le f_2(z)\le f_1(z+h)\qquad(|z|\le r).
\]
Indeed if $t=f_2(z)>s=f_1(z+h)$, then $P_2(t)-P_2(s)\le2kz(t-s)$ and $P_1(t)-P_1(s)\ge2k(z+h)(t-s)$, impossible since $|(P_1-P_2)'|\le2km$. Reverse the comparison for the other side. Integrating the sandwich width gives at most $4S_0h$ by translation, so $d^2\lesssim S_0^2m$ by bounded density and width. Thus $\log_+(1/m)=O(L)$ also when $m\ge1/2$.

Every agreement gives a distinct zero of $H$. Center a disk at a maximizer of $|H|$ on $[-S_0,S_0]$ of radius $S_0+2R+C_0$ large enough to contain all states at inputs in $[-R,R]$. The log maximum at twice this radius is $O(L+R^2)$ by the complex bound on $P$ and Cauchy's estimate. Jensen's formula gives the stated count.
\end{proof}
Finite mixtures of optimal laws therefore determine their components and weights up to merging identical components. Likewise an optimal state formed by measurable switching among countably many optima must equal one of them almost everywhere, since one agreement set has positive probability. These restrictions allow possible ties supported by genuinely different policies.

\chapterstart{Limits on explicit formulas}{Can an optimal controller have an elementary formula?}
\label{chap:formula}

The local analytic arcs of an optimal state invite a question even when the jumps themselves are known. Can one give a formula for just one arc? We allow complex constants, field operations, algebraic functions, exponentials and logarithms, composed in any finite tower on analytic branches. This definition of \emph{elementary germ} includes trigonometric functions with unrestricted arguments and local inverses of the usual trigonometric functions.

For $\sigma>1/2$ let $s_*\in(0,1)$ solve $\sigma^2s_*(2-s_*)(1+s_*)^2=1$ and put $K=(2-s_*)^2(1-s_*^2)$. The left side increases strictly from zero to $4\sigma^2$. Set $K=0$ for $\sigma\le1/2$.

\begin{theorem}\label{thm:elem}
For $0<k<K$, neither policy of any optimal pair agrees on a set of positive Lebesgue measure with an elementary analytic branch on an interval. The same holds for an analytic germ admitting continuation along every path avoiding a fixed finite set of complex points, starting outside that set. In particular it holds for solutions of nonzero homogeneous linear differential equations with polynomial coefficients.
\end{theorem}

Countably many such pieces still cannot describe either policy almost everywhere on any open interval. The assertions persist on subtracting the identity from the encoder or negating the decoder. For the converse, the linear classification of Lu and Li \cite[Theorem~1]{LuTwo} gives elementary policies at $k\ge K$. We prove the exclusions independently. They concern policies, leaving open possible formulas for the scalar value.

The first step develops the limiting-gain argument of \cite{LuOne} for near minimizers and for both controllers. It does not assume recurrent jumps. Oscillation alone cannot exclude elementary functions, as $\sin(\log x)$ illustrates. Our second step uses complex growth and a differential field argument to restrict the types of oscillation possible here.

\section{Oscillation throughout the nonlinear region}
\begin{theorem}\label{thm:oscillate}
Fix $0<k<K$. For some $A>1$, $C,\delta,r_0>0$, every pair of excess at most $e^{-Cr^2}$ with $r\ge r_0$ satisfies
\[
 \int_r^{Ar}\min(1,|h(t)-m(t)|)\,\frac{dt}{t}\ge\delta
\]
for every monotone $m$ of either orientation and each gain $h(t)=f(\nu t)/(\nu t)$ or $g(\nu t)/(\nu t)$, $\nu=\pm1$.
\end{theorem}
\begin{proof}
Consider pairs $(f_j,\ell_j)$ of excess $\epsilon_j$ and scales $R_j\to\infty$ such that $\epsilon_j e^{D R_j^2}\to0$ for every fixed $D>0$. Call quantities with this decay negligible. Put $F_j=f_j(X)$, let $g_j$ be its posterior decoder, and write $Q_j(x,t)$ for the conditional cost against $g_j$, $c_j(x)$ for its minimum. Orthogonality and optimal first response give
\[
 \mathbb E|\ell_j(F_j+V)-g_j(F_j+V)|^2\le\epsilon_j,\qquad
 \mathbb E[Q_j(X,F_j)-c_j(X)]\le\epsilon_j .
\]
The first charge bounds $\|F_j\|_2$ uniformly. Hence $|g_j(y)|\le2|y|+B$, and Jensen bounds the density of $F_j+V$ below by $e^{-C_D R_j^2}$ on $[-DR_j,DR_j]$ for large $j$. There the Lebesgue integral of the squared decoder discrepancy is negligible. The inputs where the conditional defect exceeds one have negligible probability and negligible length on each such interval. At all other inputs, called good, the trial actions from Section~6.2 give
\[
 |f_j(x)|\le2|x|+B_1,\qquad
 \operatorname{sign}(x)f_j(x)\ge a|x|-B_1
\]
for fixed $a>0,B_1<\infty$. Exchanging the actions at good $x_1<x_2$ and adding gives $f_j(x_1)-f_j(x_2)\le1/[k(x_2-x_1)]$.

Suppose either gain on the positive tail at $R_j u$ converges in measure to a constant on every compact positive interval. If it is the first, write the limit as $\alpha\ge a$. Then $f_j(R_j u)/R_j\to\alpha u$ uniformly on the good points there. Indeed bracket any violating sequence tending in scaled coordinates to $u_0$ by good points of vanishing error at distances between $\eta$ and $2\eta$ on both sides of $u_0$. The exchange bound gives error $O(\eta)+o(1)$ at the violating points. Let $\eta\downarrow0$.

Consequently, writing $L=(1+\sigma^2\alpha^2)^{-1}$, we obtain for $y>0$
\begin{equation}\label{eq:gainrate}
 E_j(y)=-2R_j^{-2}\log\mathbb E e^{-(R_jy-F_j)^2/2}
 \longrightarrow\min_{u\ge0}\{u^2/\sigma^2+(y-\alpha u)^2\}=L y^2.
\end{equation}
On good $X/R_j\in[\eta,D]$ bound the integral by the largest integrand including the source density times the interval length. Conversely integrate on any small interval about the positive minimizer, losing negligible length. The upper tail rate is at least $D^2/\sigma^2$. For good inputs with $X/R_j<\eta$ the scaled action is at most $2\eta+O(1/R_j)$, giving rate at least $(y-2\eta)^2$ for $2\eta<y$. Bad inputs have negligible probability. Take $D$ large and $\eta$ small. The identity $E'_j(y)=2(y-g_j(R_j y)/R_j)$ gives local equicontinuity. Taking secants on either side for the convex functions $y^2-E_j(y)$ gives $g_j(R_j y)/R_j\to\beta y$, $\beta=1-L$, locally uniformly by monotonicity.

If the decoder gain converges first, to $\beta$, this latter convergence follows directly from posterior replacement and monotonicity. In either case the noise-averaged second risk at $R_j v$, divided by $R_j^2$, tends locally uniformly for $v>0$ to $(1-\beta)^2 v^2$ by the envelope and Gaussian truncation. All good scaled actions over compact positive input intervals stay in compact positive intervals. Their cluster values at scaled input $u$ must minimize $k(v-u)^2+(1-\beta)^2v^2$ since the scaled defect vanishes. Exact minimizing actions obey the same bounds. Thus we recover the first gain limit in both cases, and \eqref{eq:gainrate} gives
\[
 \alpha=k/(k+L^2),\qquad R_j^{-2}c_j(R_j u)\to k(1-\alpha)u^2
\]
locally uniformly.

For $y>1/(\sigma\sqrt L)$ change the state to $R_j y$ on $I_j=[R_j,R_j+1/R_j]$ and the posterior estimate to that value on $R_j[y-\eta,y+\eta]$, with $y-\eta>1/(\sigma\sqrt L)$. The original probability of this observation window is $o(\Pr(X\in I_j))$ by \eqref{eq:gainrate}. Outside $I_j$ the increase is bounded by the new squared residual integrated over the old law on the window. Its conditional expectation there is $O(R_j^2)$ by the decreasing Gaussian tilt estimate of Section~2.2. On $I_j$ the new second risk is $o(R_j^2)$ by the Gaussian tail. The available improvement is at most $\epsilon_j$. Divide by $kR_j^2\Pr(X\in I_j)$ to obtain $1-\alpha\le(y-1)^2$.

With $s=\sqrt{1-\alpha}$ this forces $1/(\sigma\sqrt L)\ge1+s$, hence $\sigma^2s(2-s)(1+s)^2\le1$ and $s\le s_*$. But
\[
 k=\frac{1-s^2}{s^2(1+\sigma^2(1-s^2)^2)^2}
\]
decreases strictly on $(0,s_*]$. Its derivative has the sign of $\sigma^2(1-s^2)^2(4s^2-1)-1$. For $s>1/2$ the first term is at most $(1-s)^2(4s^2-1)/(s(2-s))<1$, and otherwise it is nonpositive. At $s_*$ the expression for $k$ gives $K$, a contradiction.

Finally, failure of the theorem gives violations with $A=e^{j^2}$, $C=jA^2$, $r_0=j$, $\delta=1/j$, at radii $r_j$. Fix a gain and sign along a subsequence and reflect if necessary. Clip the comparison function to a fixed bounded interval containing all good encoder gains and all posterior gains on the window. This costs $o(1)$ in capped integral by the negligible exceptions and decoder discrepancy at scale $Ar_j$. On one of the $j$ consecutive logarithmic subintervals of length $j$ the clipped function varies by $O(1/j)$ since its total variation is bounded. Take $R_j$ the geometric midpoint there and extract convergent midpoint values. The selected gain now converges in measure to a constant on all compact positive intervals in scaled coordinates, the impossibility just proved.
\end{proof}

A gain with $N$ monotone pieces on a fixed tail and excess at most $\epsilon$ therefore needs
\[
 N\ge\frac{\log\log(1/\epsilon)}{2\log A}-O(1).
\]
Count successive geometric intervals ending before $\sqrt{\log(1/\epsilon)/C}$. Each needs an interior breakpoint. In particular a fixed uniformly definable family in an o-minimal expansion of the real field has a positive cost gap on either controller. The gains are definable too, and the monotonicity theorem and uniform finiteness \cite[Section~2]{Starch} bound their numbers of monotone pieces uniformly by decomposing the sets of local increase, decrease and constancy and their finite complement.

\section{How many poles are far from the real line?}
\begin{theorem}\label{thm:manypoles}
Count decoder poles with weight equal to their residue. For $0<k<K$ every optimum has $\asymp R^2$ poles in $|z|\le R$, uniformly for large $R$. Only $O(hR)$ lie in $|\operatorname{Re}z|\le R$, $|\operatorname{Im}z|\le h$ when $0<h\le R$. Hence for some fixed $\eta>0$ there are $\asymp R^2$ in the disk with $|\operatorname{Im}z|\ge\eta R$.
\end{theorem}
\begin{proof}
Write $g=A'/A$ for $A(z)=\mathbb E e^{zF-F^2/2}$. The count is precisely that of zeros with multiplicity. For $x$ real normalize $A$ by $A(x)e^{g(x)(z-x)}$. On $|z-x|\le4h$ the logarithm of the modulus of this quotient is at most
\[
 4h\,[g(x+4h)-g(x-4h)]
\]
by $|A(z)|\le A(\operatorname{Re}z)$ and monotonicity. Jensen's formula bounds the count in the concentric disk of radius $2h$ by this quantity divided by $\log 2$. Use centers $x\in h\mathbb Z$ within $[-R-h,R+h]$. The intervals of length $8h$ overlap boundedly and the total variation there is $O(R)$ by the decoder envelope. This proves the strip bound and, with $h=R$, the disk upper bound.

If the disk lower bound fails choose optima with denominators $A_j$ and $T_j\ge j^2$ with fewer than $T_j^2/j^4$ zeros up to $T_j$. Set $R_j=T_j/j$ and $U_j(z)=R_j^{-2}\log|A_j(R_j z)|$. On the real axis these converge subsequentially locally uniformly to $U$ with $|U(x)|\le x^2$, since $A_j(0)\ge e^{-2\sigma^2}$ and $|U_j'(x)|\le2|x|+2\sigma/R_j$.

On $|z|<D$ subtract $R_j^{-2}\sum_{|\zeta|<D}\log(|z-\zeta|/(2D))$ over the scaled zeros. This term tends to zero in area $L^1$ by the uniform integral bound on each translated logarithm and the count $o(R_j^2)$. The harmonic remainders have bounded positive parts in area $L^1$ since $U_j\le D^2/2$. They are bounded above on smaller disks by the mean value property and bounded below at zero. Harnack's inequality and interior estimates \cite{Ahl} give, by diagonal extraction, local area $L^1$ convergence of $U_j$ to an entire harmonic $H$. Then $H(z)\le U(\operatorname{Re}z)$ by the same inequality for $U_j$. On the real line the reverse inequality follows by passing to disk averages in the submean inequality for $U_j$.

Now $H(z)\le |z|^2/2$ makes $H$ a harmonic polynomial of degree at most two. Indeed on circles of radius $D$ each nonconstant Fourier coefficient is bounded by $D^2/2-H(0)$ by subtracting from $D^2/2$. Let $D\to\infty$ after dividing by $D^n$ for each frequency $n>2$. Thus $U(x)=b x^2$. Convexity yields $g_j(R_j x)/R_j\to 2b x$ locally uniformly by secants, contradicting Theorem~\ref{thm:oscillate}. Subtracting the strip bound at $h=\eta R$ proves the final assertion.
\end{proof}

\section{Reduction of elementary expressions}
We give details of the algebraic argument because elementary expressions can contain nested logarithms and arbitrarily oscillatory exponentials. Ritt \cite{RittInverse} studied the case where a function and its inverse are both elementary. Here the encoder is a local inverse of an entire function whose elementarity is unknown. We use logarithmic derivatives in the spirit of Rosenlicht \cite{RoseLiou,RoseInverse}.

At an ordinary point work inside an algebraic closure of the field of meromorphic germs. The derivation $D=d/dz$ extends uniquely and has constants $\mathbb C$, by differentiating the monic minimal polynomial of any algebraic constant. Let $\mathcal M$ consist of quotients of entire functions bounded in modulus by $\exp(C(1+|z|)^p)$ for some $C,p$ for each function. It is a differential field by Cauchy estimates. Write $B$ for its algebraic closure in the ambient field. An \emph{integral} function below satisfies a monic polynomial over $\mathbb C[z]$. Such functions have bounded branches at finite points and at most polynomial growth at infinity. Their exponentials lie in $B$, since the elementary symmetric functions of the exponentials over all branches extend across finite exceptions by boundedness and are entire of finite order.

Any finite list in $B$ is meromorphic on a common connected finite branched cover of the plane. Away from poles and discriminant zeros of the defining monic separable equations continue the tuple of roots, taking its connected component. Near each exceptional point a finite power substitution kills monodromy, and the root bound gives at most pole growth, so the sheets fill in. Equivalently use one primitive element for the joint extension and its local Puiseux branches.

\begin{lemma}\label{lem:growthlog}
If $h$ is holomorphic on such a cover and $e^h$ satisfies a monic equation over $\mathcal M$ with nonzero constant term, $h$ is integral.
\end{lemma}
\begin{proof}
For finitely many nonzero entire functions of finite order one can find circles of radii $r\to\infty$ on which all their $\log|\cdot|$ are bounded in absolute value by a fixed power of $r$. Remove zeros at zero. Jensen at $10R$ bounds the total number of zeros inside $5R$ by $O(R^p)$ for some $p$. Choose $r\in[R,2R]$ at distance at least $R^{-p-2}$ from every such zero modulus. On a disk of radius $S\in[4R,5R]$ with no boundary zeros subtract from each log modulus the sum over its zeros $a$ there of
\[
 \log\left|\frac{S(z-a)}{S^2-\bar a z}\right|.
\]
The harmonic remainder has a polynomial upper bound on the boundary and a fixed lower bound at zero. Harnack gives two-sided polynomial bounds on $|z|=r$, and each subtracted term there is $O(\log R)$.

Apply this to numerators and denominators of nonzero coefficients for $e^h$ and $e^{-h}$. Root bounds give polynomial bounds on $|\operatorname{Re}h|$ on every sheet over those circles. For each integer $m\ge1$,
\[
 |w|^{2m}\le C_m|\operatorname{Re}w|^{2m}+2(-1)^m\operatorname{Re}(w^{2m}).
\]
On the unit circle the last term exceeds one near the imaginary axis and the first handles the complement. Sum over sheets and average in angle. The trace of $h^{2m}$ is entire by local boundedness and has constant circular mean. Thus every power of $|h|$ has polynomially bounded mean on the selected circles. The elementary symmetric functions of the branches are entire with polynomial angular $L^1$ bounds there, so Cauchy's coefficient formula makes them polynomials.
\end{proof}

For $v\ne0$ write $\mathcal L(v)=Dv/v$. On the common cover every identity
\begin{equation}\label{eq:logdecomp}
 du=\sum_i c_i\,db_i/b_i,\qquad u,b_i\in B,\quad c_i\in\mathbb C
\end{equation}
makes $u$ holomorphic since the right side has at most simple poles. Write $c_i=\sum_j\lambda_j q_{ji}$ in a rational basis of their span. Each form $\sum_i q_{ji}\,db_i/b_i$ has zero periods off the divisors, since the individual periods are integer multiples of $2\pi i$ and the $\lambda_j$ are rationally independent. The residues vanish too, giving holomorphic primitives $h_j$ on the cover. Clearing denominators with $N$ gives
\[
 e^{Nh_j}=C_j\prod_i b_i^{Nq_{ji}},\qquad
 u=C_0+\sum_j\lambda_j h_j .
\]
Here $C_j\ne0$ for $j\ge1$. Each $Nh_j$ is integral by Lemma~\ref{lem:growthlog}.

\begin{lemma}\label{lem:towerelem}
Let $A\subset B$ be algebraically closed differential fields with constants $\mathbb C$ in the ambient field. Suppose for $a_i\in A^\times$, $c_i\in\mathbb C$ the following implications hold.
\begin{align*}
 u\in B,\quad Du=\sum c_i\mathcal L(a_i)&\ \Longrightarrow\ u\in A,\\
 v\in B^\times,\ u\in A,\quad\mathcal L(v)=Du+\sum c_i\mathcal L(a_i)
 &\ \Longrightarrow\ v\in A .
\end{align*}
Then any member of $B$ elementary over $A$ belongs to $A$.
\end{lemma}
\begin{proof}
It suffices to preserve the two implications after adjoining to both fields the same $t$ transcendental over $B$ with $Dt=\mathcal L(b)$ or $Dt=tDa$, for $b\in A^\times,a\in A$, then taking algebraic closures $A_1,B_1$. Indeed a logarithm or exponential already in the current larger field enters the smaller one by the implications. Otherwise this extension applies. At the end intersect back down using $A_1\cap B=A$. For this intersection use the derivation $\partial$ over $B$ taking $t$ to $1$ or $t$, respectively. It commutes with $D$ by checking on $B(t)$ and has kernel $B$ in $B_1$ and $A$ in $A_1$ by the minimal polynomial argument.

Two facts facilitate descent. First, ordinary differentials relative to $B$ in a finite extension of $B(t)$ can be compared by evaluating on $\partial$. On the smooth complete curve of this function field \cite[Theorem~53.2.6]{StacksCurve} an exact differential equal to a sum of logarithmic differentials with constant coefficients vanishes. Indeed a pole of the differentiated function would give a pole of order at least two, and a function without poles is constant. Also, if $dv/v$ is a constant linear combination of $da_i/a_i$ and possibly $dt/t$, then
\[
 v=v_0\,t^{q_0}\prod_i a_i^{q_i},\quad v_0\in B^\times,\quad q_i,q_0\in\mathbb Q .
\]
Residues give an integer linear system for the divisor identity with a complex solution and hence a rational one. After clearing denominators the quotient has zero divisor. Omit the $t$ factor when absent in the identity.

Second, a sum $\sum c_i\mathcal L(a_i)$ with $a_i\in A_1^\times$ lying in $B$ belongs to $A$ by intersection. It can be rewritten with arguments in $A^\times$, plus a constant multiple of $Da$ in the exponential case. Take normalized trace from a common finite extension of $A(t)$. Each logarithmic derivative becomes that of the norm divided by the degree, since conjugation commutes with $D$. Take the constant Laurent coefficient at infinity. For a rational function with leading term $b_0 t^j$ its logarithmic derivative has constant term $\mathcal L(b_0)$ or $\mathcal L(b_0)+jDa$, respectively.

For the first implication over $A_1\subset B_1$, commuting derivations gives $\partial u-\sum c_i\partial a_i/a_i=C\in\mathbb C$. The exact differential argument puts $u_0=u-Ct$ in $B$ in the logarithm case and $u_0=u$ in $B$ in the exponential case, where the extra differential is $C\,dt/t$. Apply the second fact to $Du_0$, subtracting a multiple of $a$ from $u_0$ if needed. The original first implication gives $u_0\in A$.

For the second, $\partial v/v-\partial u-\sum c_i\partial a_i/a_i=C$. The same argument puts $u_0=u+Ct$ or $u_0=u$, respectively, in $A$. The remaining divisor identity gives the displayed expression for $v$, with $q_0=0$ in the logarithm case. Hence $\mathcal L(v_0)$ is $Du_0+\sum(c_i-q_i)\mathcal L(a_i)$ plus $-C\mathcal L(b)$ or $-q_0Da$, respectively. The sum lies in $B$. Rewrite it by the second fact and use the original second implication to get $v_0\in A$, as required.
\end{proof}

\section{The posterior cannot be elementary}
Use the original $B$ and let $A$ be the algebraic closure of the field generated over $\mathbb C(z)$ by the exponentials of integral functions. This is a differential field. The decomposition following \eqref{eq:logdecomp} gives the first implication of Lemma~\ref{lem:towerelem}, since $u$ is integral. For the second write $du=dv/v-\sum c_i\,da_i/a_i$ and take $\lambda_1=1$. The product for $e^{Nh_1}$ contains $v^N$ and otherwise only factors from $A$, so $v\in A$.

The posterior $g$ lies in $\mathcal M$ since its denominator $\mathbb E e^{zF-F^2/2}$ is bounded in modulus by $e^{(\operatorname{Re}z)^2/2}$. If it has an elementary germ, Lemma~\ref{lem:towerelem} gives an equation
\[
 \sum_l P_l(z,g(z))e^{h_l(z)}=0
\]
with polynomial $P_l$, integral $h_l$, and a nonzero polynomial of germs before substitution. Indeed clear denominators and expand products, using closure of integral functions under addition. Continue to a final positive ray bypassing algebraic exceptions and poles. On that ray each $h_l(x)$ is a sum $p_l(x)$ of positive rational powers with complex coefficients plus an analytic function of $x^{-1/N}$ near zero. A common finite power substitution removes monodromy at infinity and the polynomial bound leaves at worst a pole.

Group equal $p_l$ after writing $g(x)=xw(x)$. Coefficients of the polynomials in $w$ multiplying $e^{p_l}$ are meromorphic in $x^{-1/N}$ near zero. Discard identically zero groups. At least one survives. Among groups with largest eventual real part of $p_l$ retain the largest leading power of $x$ of any coefficient. Dividing by that power and the common real exponential yields
\[
 \sum_l e^{i\psi_l(x)}Q_l(w(x))=o(1).
\]
Here $w$ is bounded at infinity, each $Q_l$ is a nonzero polynomial and phase differences are nonzero real linear combinations of positive rational powers.

Along a subsequence $T_j\to\infty$, $g(T_j y)/T_j$ tends at continuity points to a nonnegative nondecreasing $b(y)$ on $y>0$. Substitute $x=T_j y$, square the modulus and integrate over any compact positive interval. Dominated convergence allows replacement of $w(T_j y)$ by $b(y)/y$ in the amplitudes. Cross terms vanish. For a phase difference of leading degree $\gamma>0$ the first derivative in $y$ has magnitude $\gtrsim T_j^\gamma$ and the second is $O(T_j^\gamma)$. Integrate by parts for smooth amplitudes and approximate in $L^1$ for the rest. Thus $\sum_l\int|Q_l(b(y)/y)|^2\,dy=0$.

Taking right limits, $b(y)/y$ lies everywhere in a fixed finite set. This ratio is nondecreasing, since any drop for sufficiently close ratios of arguments would decrease $b$, and subdivision handles arbitrary ratios. It is constant on a final ray. Apply Theorem~\ref{thm:oscillate} on $[T_j y_0,AT_j y_0]$ with $y_0$ in that ray and the constant comparator, a contradiction. Here $A$ denotes the scale factor of that theorem. The identity theorem excludes agreement on any positive-measure set.

\section{The encoder and a criterion for inverse germs}
\begin{proposition}
For $P\in\mathcal M$ transcendental over $\mathbb C(z)$, some regular local inverse is elementary if and only if $P$ and $e^h$ are algebraically dependent over $\mathbb C$ for some nonconstant integral $h$. This dependence is impossible if $P$ is entire, polynomially bounded but unbounded on the positive real ray.
\end{proposition}
\begin{proof}
Dependence lets us recover $e^h$ algebraically from $P$, take a logarithm, and recover $z$ algebraically from $h$ at an ordinary point. Conversely assume independence for all such $h$. Use $A=\overline{\mathbb C(P)}$ and the original $B$ with derivation $(P')^{-1}D$. Both are differential fields and multiplication by $P'$ restores the same differential identities. For the first implication of Lemma~\ref{lem:towerelem}, each $e^{Nh_j}$ from \eqref{eq:logdecomp} lies in $A$, forcing $h_j$ constant by independence. For the second, choose $\lambda_1=1$ as before. All $h_j$ with $j>1$ are constant by the same reasoning. Also $u\in A$ is integral, hence constant, since a nonconstant common algebraic function of $z$ and $P$ forces algebraic dependence by transitivity. Thus $h_1$ is constant and $v^N\in A$. The lemma now prohibits an elementary inverse, which after substitution would put $z$ in $A$.

To prove the last assertion suppose $F(P,e^h)=0$ for a nonzero polynomial $F$. The identity continues to all branches of $h$ by transitivity of continuation on an irreducible algebraic function. Some branch is unbounded on the positive ray, since otherwise all coefficients of its monic minimal polynomial, which are polynomials in $z$ by integrality, would be bounded there. Its Puiseux expansion gives $|h(x)|\to\infty$. If its real part is unbounded, $|e^{h(x)}|$ grows or decays faster than any power. The algebraic roots in $Y$ of $F(Y,w)$ near $w=\infty$ or zero are bounded or grow at least as a positive power of $|w|$ or $1/|w|$ by Puiseux expansion. Polynomial growth of $P(x)$ leaves only bounded roots, impossible.

Otherwise center a disk of radius two at $w_0=h(x)$. For large $x$ it avoids all finite exceptional values of the algebraic inverse of $h$. Take the inverse branch $z(w_0)=x$. The leading coefficient of $F(Y,e^w)$ stays uniformly away from zero on some circle of radius between one and two about $w_0$. Indeed reduce centers modulo $2\pi i$ to a compact rectangle, choose a circle missing the isolated zeros at each center and use a finite subcover of neighborhoods. All other coefficients are bounded there. The root bound on this circle and maximum principle for $P(z(w))$ give a uniform bound on $P(x)$, again impossible.
\end{proof}

For our optimum put $R(t)=\mathbb E(t-g(t+V))^2$ and $P(z)=z+R'(z)/(2k)$. By Gaussian convolution as in Section~2.6, $P$ is entire of finite order, $|P(t)|=O(1+t^2)$ on the real line, and
\[
 P(f(x))=x,\qquad \int_0^T P(t)\,dt=T^2/2+(R(T)-R(0))/(2k).
\]
The first identity is the stationarity equation on the minimizing representative. Since $R(T)\ge0$, $P$ is unbounded above on the positive ray. If algebraic, it is polynomial by the root bound at infinity. Then $R$ is polynomial of degree at most two by its real growth, forcing $f$ affine, contrary to Theorem~\ref{thm:oscillate}. Positive-measure agreement with an elementary branch gives an inverse germ by the identity theorem, excluded by the proposition.

\section{Continuation outside finitely many points}
For the decoder choose a pole outside any prescribed finite set $S$ by Theorem~\ref{thm:manypoles}. A path ending there and otherwise missing the poles and $S$ precludes the stated continuation. For the encoder, suppose an inverse germ continues along every path outside $S$. All regular inverse germs above $\mathbb C\setminus S$ are then accessible. Join their preimages by paths avoiding $P^{-1}(S)$ and zeros of $P'$, and project by $P$. By the same argument with a critical endpoint, every critical value lies in $S$, since an inverse at that endpoint would contradict the chain rule.

Take $D>|P(0)|$ exceeding the moduli in $S$. Each component of $\{t>0:P(t)>D\}$ has nonvanishing derivative and cannot have two finite endpoints. Thus a final ray maps increasingly onto $(D,\infty)$. By monodromy the real inverse lifts under $w=e^u$ to a holomorphic $H$ on $\operatorname{Re}u>\log D$ with $P(H(u))=e^u$. On the positive real ray $H(u)\gtrsim e^{u/2}$ by the real bound for $P$. If $H$ is injective the growth theorem for univalent functions \cite{Duren} gives $H(u)=O(u^2)$ by applying the normalized disk bound $|z|/(1-|z|)^2$ under $u=\log D+(1+z)/(1-z)$.

Otherwise coincident values have arguments differing by $2\pi i n$ with $n\ne0$. Local inverse uniqueness makes $2\pi i|n|$ a period. Thus $H(u)=Q(e^{u/|n|})$ with $P(Q(w))=w^{|n|}$ near infinity. Then $|Q(w)|\to\infty$, so $Q$ has a pole there, say of order $d$. It covers a neighborhood of infinity with preimages of size $O(|Q(w)|^{1/d})$, forcing polynomial growth of $P$ in all directions, impossible. Solutions of linear differential equations of positive order continue off the zeros of the leading polynomial by local analytic existence \cite[Theorem~1]{FGS}. Order zero forces local vanishing. This finishes Theorem~\ref{thm:elem}. \hfill$\square$

\begin{corollary}
Assume $0<k<K$. Fix a bounded open interval of positive length and bounds on the number of pieces, the order and the degrees of the polynomial coefficients of nonzero homogeneous linear differential equations. Imposing these equations piecewise on either controller there costs a strictly positive excess, uniformly over coefficients, solutions and breakpoints.
\end{corollary}
\begin{proof}
Otherwise take a minimizing sequence. By posterior replacement as in Theorem~\ref{thm:oscillate}, its posterior functions have a common linear bound and locally bounded derivatives. Pass to a locally uniform limit, so the conditional risks and their minima converge locally uniformly by Gaussian domination and coercivity. Along a further subsequence the conditional defects vanish almost surely. Then the first actions converge almost everywhere to a minimizing response by coercivity and countability of ties. Fatou on the coupled runs gives optimality of the limiting pair. The uniform second moment bound gives local Lebesgue $L^1$ convergence of first actions. The original decoders also converge locally in $L^1$ by the posterior discrepancy bound and uniform positive lower bounds on observation densities over compact sets.

Pass to convergent breakpoints and a smaller open interval avoiding their limits. Normalize the coefficient vectors there to norm one and pass to a limit. Moving derivatives onto smooth compactly supported test functions times the coefficients gives the limiting nonzero equation distributionally. Away from zeros of its highest surviving coefficient the solution is analytic. Indeed for positive order write the companion system and multiply by an inverse analytic fundamental matrix. The resulting vector has zero distributional derivative, hence is constant. Order zero gives zero locally. Both contradict Theorem~\ref{thm:elem}.
\end{proof}

\linespread{1.035}\selectfont
\chapterstart{Selection beyond a Gaussian source}{What changes when the source law varies?}
\label{chpriors}
The value can be computed even if the source has no mean. A sequence of two-value tests detects whether \emph{all} optimal first controls lie in a prescribed open ball. Yet selecting even one optimal control continuously can fail for a smooth source when the effort weight varies. We also give a quantitative uniqueness result under analytic perturbations. Only the observation noise must be Gaussian.

Let $X$ have any Borel law $\mu$ on the line. Allow an intermediate state $F=X+u$ with $u\in L^2$ on the space carrying $X$ and possibly other variables, with independent standard Gaussian $V$ on a separate factor. Put
\[
 R(F)=\inf_g\mathbb E(F-g(F+V))^2,\quad
 \mathcal J_X(F)=k\|F-X\|_2^2+R(F),\qquad M(k,X)=\inf_F \mathcal J_X(F).
\]
At finite cost neither $F$ nor the estimate need be square integrable, but differences of estimates on the same source and noise are in $L^2$ by subtraction of final residuals. For the continuous posterior versions below the extreme minimizing responses are measurable. Thus posterior replacement and then first replacement show that $M(k,X)=J_\mu^*$, the original infimum. For prior robustness in other information patterns see \cite{Kara}. Write $Y=F+V$.

\section{A sharp modulus for the value}

For $D\ge1$ project $g(y)$ onto $[y-D,y+D]$ to obtain $g^D(y)$. Write
\[
 \tau_D=\mathbb E[V^2\mathbf1_{\{|V|>D\}}],\qquad C_D=2+2D^2.
\]
For any first state the squared error decreases or stays unchanged when $|V|\le D$. When $|V|>D$ an increase is possible only if the projection moves the estimate to the endpoint nearest the truth, giving squared error at most $V^2$. Hence the total increase is at most $\tau_D$. For the projected decoder, the second loss at any fixed state has expectation at most $C_D$.

For a decoder $h$ with $|h(y)-y|\le D$ put
\[
 R_h(t)=\mathbb E[(t-h(t+V))^2],\qquad
 m_h(x)=\min_t\{k(t-x)^2+R_h(t)\}.
\]
Gaussian integration in the variable $y=t+V$ makes $R_h$ continuous even for Borel $h$, by local domination. Comparison with $t=x$ gives $0\le m_h\le C_D$ and $|t-x|\le\sqrt{C_D/k}$ for a minimizer. The smallest minimizing state is measurable. Indeed adding the optimality inequalities for two ordered inputs shows every choice at the lower input is at most every choice at the higher input. Comparing at a neighboring input a distance $a$ away costs at most $2\sqrt{kC_D}|a|+ka^2$. Subdividing the interval gives Lipschitz constant $2\sqrt{kC_D}$.

Thus $J_\mu^*\le \inf_h\int m_h\,d\mu\le J_\mu^*+\tau_D$, over all such $h$. With $d_{\rm BL}$ the supremum of absolute differences of integrals over functions bounded by one with Lipschitz constant at most one, this proves
\[
 |J_\mu^*-J_\nu^*|
 \le \tau_D+\max(C_D,2\sqrt{kC_D})\,d_{\rm BL}(\mu,\nu).
\]
In particular this is $O_k(r\log(e/r))$ for $r=d_{\rm BL}\downarrow0$, by $\tau_D\le\sqrt6\,e^{-D^2/4}$ and $D=2\sqrt{\log(e/r)}$.

\headword{Sharpness.} For $0<z<1/2$ let $a=\sqrt{\log((1-z)/z)}$ and $\mu_z=(1-z)\delta_0+z\delta_a$. For $a\ge2$ its distance from $\delta_0$ is $2z$, attained by $x\mapsto\max(-1,\min(1,x-1))$. If the two first states have signed separation $d=f(a)-f(0)$, the first cost is at least $kz(1-z)(d-a)^2$ by the variance identity. For $|d-a|\ge a/4$ this is at least $kza^2/32$. Otherwise $3a/4<d<5a/4$. Given the rare source input, the posterior log odds of that input are
\[
 -a^2+d^2/2+dV.
\]
On $V\le0$ this is negative. Thus even the posterior mean is at least $d/2$ away from the rare state on an event of joint probability $z/2$, giving second cost at least $9za^2/128$. Since the point mass has value zero, the uniform order $r\log(e/r)$ cannot be improved, even on laws supported on at most two points.

\section{Compactness without a moment assumption}

The identity pair costs one. Choose integers $a,B$ with $\mu((-a,a))>3/4$ and $B>a+\sqrt{8/k}$. Whenever $J_\mu(f,g)\le2$, Markov's inequality gives $\Pr(|F|\le B)\ge1/2$. The optimal decoder for this fixed $F$ is
\[
 G_F(y)=y-\mathbb E[V\mid Y=y]=y+(\log p_F)'(y),\qquad
 p_F(y)=\mathbb E\phi(y-F),
\]
where $\phi$ is the standard Gaussian density. The change of variables $F-g(Y)=Y-g(Y)-V$ proves this by orthogonal projection in $L^2$, including when $F$ has no mean. The saving is exactly $\mathbb E|g(Y)-G_F(Y)|^2$. The Gaussian formula gives a continuous version everywhere, with $p_F>0$.

Use a cube of codes $c_j\in[-1,1]$, $j\ge0$, and set
\[
 d_0=1,\quad d_j=(4/\lceil\sqrt j\rceil)^j\ (j>0),\quad
 A_c(y)=\sum_{j\ge0}d_jc_jy^j,\quad b(y)=\tfrac12 e^{-B|y|-B^2/2}.
\]
Let $g_c$ be $A_c'/\max(A_c,b)$ projected onto the interval of radius $|y|+B+3$ about $y$. Coordinatewise code convergence implies locally uniform decoder convergence by the power series bounds. The posterior above occurs in this family. Indeed take
\[
 d_jc_j=\mathbb E[e^{-F^2/2}F^j]/j!.
\]
For $j>0$ the magnitude is at most $(\sqrt e/\sqrt j)^j$ by maximization and the factorial bound. Then $A_c=p_F/\phi\ge b$ and $A_c'/A_c=G_F$. For $L=|y|+B$ the posterior probability of $|V|>L+t$ at $Y=y$ is at most $2e^{-t^2/2}$ for $t\ge0$, by the likelihood ratio and the mass on $[-B,B]$. Integration gives $\mathbb E[|V|\mid Y=y]\le L+\sqrt{2\pi}$, so the projection leaves $G_F$ fixed.

Define $M_D(c)=\int m_{g_c^D}\,d\mu$ and $M(c)=\int m_{g_c}\,d\mu$, allowing $+\infty$ in the latter. For the unprojected risk the linear growth envelope gives continuity in $t$ and existence and ordering of minimizing states as above. Every $D$ satisfies
\[
 J_\mu^*\le\inf_c M_D(c)\le J_\mu^*+\tau_D.
\]
For the upper bound use a minimizing sequence of cost at most two, replace its decoders by posteriors and apply the projection estimate above. If $c_i\to c$ coordinatewise and $D_i\to\infty$, the decoders $g_{c_i}^{D_i}$ converge to $g_c$ uniformly on compact sets. Their risks converge uniformly on compact state sets by the common linear growth bound and Gaussian tails. For each fixed $x$ all minimizing states stay in a compact interval by comparison with $t=0$. Thus the conditional minima converge pointwise, and Fatou gives
\[
 M(c)\le\liminf_i M_{D_i}(c_i).
\]
This step needs no integrable majorant in $x$.

\begin{lemma}\label{nomoment}
Every minimizing sequence of displacements has a strongly converging subsequence. Every minimizer has the form $F=f(X)$ almost surely. The posterior decoder of an optimum has a unique minimizing first response at $\mu$-almost every input, including every atom.
\end{lemma}
\begin{proof}
Replace the decoders by the posterior versions along a minimizing sequence $F_i$, discarding an initial segment so costs are below two. Extract converging codes as above, now without the $D$ projection. Fatou gives
\[
 J_\mu^*\le\mathbb E m_g(X)\le\liminf_i\mathbb E m_{g_i}(X)\le J_\mu^* .
\]
Either extreme response is optimal with $g$. Their output densities have the same logarithmic derivative since $g$ must be the continuous posterior for each. Normalization gives equal output laws. The coupled outputs are ordered, hence equal almost surely by applying a bounded strictly increasing function and taking expectations.

The conditional gaps $k(F_i-X)^2+R_{g_i}(F_i)-m_{g_i}(X)$ vanish in $L^1$ and along a subsequence almost surely. Comparison with zero bounds $F_i$ pointwise on this subsequence almost surely. Thus $F_i$ converges almost surely to the unique minimizing response. The vectors
$(\sqrt k\,(F_i-X),F_i-g_i(F_i+V))$ converge almost surely and their expected squared norms converge to that of the limit. The squared norms converge in $L^1$ by taking their minimum with the limiting squared norm, and uniform integrability gives strong convergence. Apply this also to constant optimal sequences.
\end{proof}

Theorem~4.1 extends to arbitrary finite real signals whose difference is square integrable. In the bounded-change interpolation, derivatives at a fixed observation involve polynomials times Gaussian kernels in the residual variable and these products are bounded. All moment estimates concern the noise, its conditional moments and the difference of signals. The rare-event step uses only the noise regressions and $G_F(Y)=Y-\mathbb E[V\mid Y]$. The triangle inequality for large distances applies to differences in this identity. Thus \eqref{e44} requires no source moment.

\headword{Computing the value.}
Take as weak name an enumeration of strict rational lower bounds on masses of finite unions of rational open intervals, allowing rays \cite{Hoyrup}. Find finitely many disjoint open intervals of length below $\eta$ whose certified rational masses sum to more than $1-\eta$. Such a family exists by tightness and partition at continuity points. Move the certified amounts to rational points of the intervals and assign the rest to zero. The resulting bounded Lipschitz error is at most $3\eta$. For a finite rational law with masses $p_i>0$, comparison with the identity bounds each optimizing displacement by $1/\sqrt{kp_i}$. The posterior is a ratio of finite Gaussian sums bounded by the largest absolute state. Truncate the noise, bound the denominator on the resulting box by the smallest kernel, and use differentiation for an effective mesh and quadrature. Lemma~\ref{nomoment} allows one action per atom. The modulus gives the required error control.

\section{A complete test for an action ball}
Fix any proposed displacement $A\in L^2$ on the first factor. It can use variables beyond $X$. For $0<a<k$ put
\[
 X_a=X-\frac{a}{k-a}A,\qquad
 B_a(A)=\frac{M(k,X)-M(k-a,X_a)}a+\frac{k}{k-a}\|A\|_2^2 .
\]
\begin{theorem}\label{ball}
If $\mathcal U$ is the compact set of optimal displacements, then
\[
 \|F-X-A\|_2^2\le B_a(A)+\frac{\mathcal J_X(F)-M(k,X)}a,
 \qquad B_a(A)\downarrow\max_{u\in\mathcal U}\|u-A\|_2^2
 \quad(a\downarrow0).
\]
This includes sources of infinite variance.
\end{theorem}
\begin{proof}
Complete the square in $u=F-X$. Subtracting $a\|u-A\|^2$ from $\mathcal J_X(F)$ gives the objective at $(k-a,X_a)$ minus $ka\|A\|^2/(k-a)$. Thus $B_a$ is the supremum of $\|u-A\|^2$ less the original excess divided by $a$. The domains agree since $X-X_a\in L^2$. An attaining $F_a$ exists. For $a<k/2$ its displacement from $X_a$ is bounded in norm by $\sqrt{2/k}$ by the identity trial. Its original excess is at most $a\|F_a-X-A\|^2$, hence tends to zero. Lemma~\ref{nomoment} supplies strong cluster limits and the upper bound on the limit of the suprema. Testing each optimum gives the reverse bound, and monotonicity follows directly.
\end{proof}

With computable $k$, a weak name of $(X,A)$ and computable $\|A\|^2$, both values are computable. Obtain the pushforward name by exhausting inverse images of open intervals with rational boxes. Dovetail tests $B_{k2^{-j}}(A)<r^2$ for $j\ge1$. Acceptance is equivalent to strict inclusion of the optimal set in the open ball. Each success also certifies approximate policies. Using the displacement avoids subtracting infinite second moments.

\section{Quantitative generic uniqueness}
Couple source laws by quantiles on a common uniform variable. Their $L^2$ distance is $W_2$, allowing infinite distance between different components. This follows by clipping both quantiles to $[-N,N]$, using monotone matching there and passing to the limit by monotone convergence of the clipped distances. We give an explicit version of the variational perturbation underlying porosity results such as \cite{Deville}. The constants are independent of the norm of the source.

\begin{proposition}\label{holes}
For fixed $k>0$, every radius-$r$ ball of source laws, $0<r\le1$, contains a ball of radius $c_k r\min(1,\epsilon)$ throughout which the diameter of the optimal first states is less than $\epsilon$. Here $c_k>0$ depends only on $k$. The exceptional laws with multiple optimizers form a countable union of porous sets. The centers can be chosen with a global quadratic growth estimate.
\end{proposition}
\begin{proof}
Set $a=r\min(k/4,k^{3/2}/8)$ and let $F$ be an optimal state at $(k-a,X)$ on the quantile coupling. It is nondecreasing. Put $Y=(1-a/k)X+(a/k)F$, also a quantile. Then $\|Y-X\|_2\le a/(k\sqrt{k-a})<r/4$. For every $H$ of finite effort the difference between its objective and that of $F$ at $(k,Y)$ is
\[
 \mathcal J^{\,k-a}_X(H)-\mathcal J^{\,k-a}_X(F)+a\|H-F\|_2^2 ,
\]
where the superscript specifies the weight. This proves quadratic growth, even in the enlarged domain. For a quantile $Z$ at distance at most $b$ from $Y$ and a state of excess $e$ there, comparison with $F$ gives
\[
 a\|H-F\|_2^2\le e+2kb\|H-F\|_2.
\]
Take $b=a\min(1,\epsilon)/(8k)$. At $e=0$ the distance is at most $\epsilon/4$. Take $\epsilon=1/n$ for the final assertion about exceptional sets.
\end{proof}

For computable $k$ and square-integrable sources given in $W_2$ use a sorted rational step approximation $F$ within $\eta=\min(1/4,a\min(1,\epsilon)^2/64)$ in objective at $(k-a,X)$. Enumerate step functions and compute their costs and the value. Sorting decreases or preserves the first loss by monotone matching. Existence follows by $L^2$ density and Theorem~4.1. The displacement bound becomes $\sqrt{(1+\eta)/(k-a)}$, still giving $\|Y-X\|_2<r/4$. The last inequality gains $\eta$ on the right. For an optimum the new bound is $2kb/a+\sqrt{\eta/a}\le3\min(1,\epsilon)/8$. Iterating inside nested closed balls with $\epsilon=2^{-j}$ produces a computable nearby prior and a computable unique optimum by geometric convergence. This changes the source.

\section{A finite experiment near the Gaussian law}
We obtain an explicit count of scalar measurements with high probability by choosing orthogonal perturbations. On $(0,1)$ use $e_0=1$, $e_j(u)=\sqrt2\cos(\pi j u)$ for $j\ge1$. Let $\theta_j$ be independent uniform variables on $[0,1]$, drawn once to specify the prior. Set
\[
 X_\theta(u)=\sigma\Phi^{-1}(u)+\sum_{j\ge0}\alpha_j\theta_j e_j(u),
 \qquad \alpha_j=\frac{\delta\,2^{-j}}{4096},\qquad 0<\delta\le\sigma/100 .
\]
The controllers know the prior. The input uses a fresh uniform $u$. Probability below concerns the draw of the prior alone.

\begin{theorem}\label{randompriors}
Each law has a positive real analytic density with $(\log p)''\le-1/(2\sigma^2)$ and is pointwise within $\delta$ of the Gaussian quantile. Almost surely the optimal pair is unique. For target first-state error $0<\rho<1/2$ and failure probability $\beta\in(0,1)$, a test with
\[
 O_{k,\sigma}\big(\rho^{-2}\log(e/\rho)\big)
\]
scalar optimal values gives an $L^2$ approximation within $\rho$ of every optimal first state, or reports failure with probability at most $\beta$. The absolute precision in bits per value can be chosen of order $O_{k,\sigma}(\rho^{-2}\log(e/\rho)+\log(1/\beta)+\log_+(1/\delta))$.
\end{theorem}
\begin{proof}
Write $X_\theta(\Phi(z))=h(z)=\sigma z+\delta r(\Phi(z))$. The series for $r$ converges in a complex strip around the real axis. Its first three derivatives have bounds at most one since $\sqrt2\pi^3\sum_{j\ge1}j^3 2^{-j}<4096$, and $|r|\le1$. Thus $h'\in[\sigma-\delta,\sigma+\delta]$, $|h''|,|zh''|\le3\delta$, $|h'''|\le14\delta$ by differentiation and $\phi,|z|\phi,z^2\phi\le1$. The change of variables formula yields
\[
 (\log p)''(h(z))=
 \frac{-1+zh''/h'-h'''/h'+2(h''/h')^2}{(h')^2}
 \le-\frac1{2\sigma^2}.
\]

For square-integrable $X$ on this space put
\[
 W(X)=\frac{k\|X\|^2-M(k,X)}{2k}
 =\sup_H\{\langle X,H\rangle-\|H\|^2/2-R(H)/(2k)\}.
\]
Vary just $\theta_j=t$ and call the resulting function $w(t)$. It is convex and $\alpha_j L$-Lipschitz on $[-1,2]$ with $L=2(\sigma+2\delta)$ since each maximizing $H$ has norm at most $2\|X\|$ by comparison with zero. Its supporting slopes include $\alpha_j\langle e_j,H\rangle$ for all maximizing $H$. Differentiability fails at only countably many points on this line. The difference quotient criterion gives measurability by continuity in the coefficients. Condition on the other coordinates and intersect over $j$. Almost surely all maximizing states have identical cosine coefficients, so coincide. This coordinate argument uses the product distribution above and is related to differentiability off exceptional sets in Banach spaces \cite{Phelps}.

Every optimal state is monotone in $u$ and satisfies
\[
 |F|\le 2\sigma|\Phi^{-1}(u)|+C_0,\qquad
 C_0=2\delta+\sqrt{(8+8(\sigma+\delta)^2)/k}
\]
by the comparison in Section~2.2. Clip at $B=C_0+2\sigma T$ with $T=2\sqrt{\log(N+1)}$. The squared clipping error is at most $12\sigma^2/(N+1)$ by the Gaussian second-moment tail bound. The clipped function has variation at most $2B$. Integration by parts against the sine primitive bounds the $j$th cosine coefficient by $2\sqrt2 B/(\pi j)$ for $j>0$. Thus for orthogonal projection $P_N$ onto indices through $N$,
\[
 \|F-P_N F\|\le \frac{\sqrt{12}\sigma}{\sqrt{N+1}}+
                \frac{2\sqrt2 B}{\pi\sqrt N}.
\]
Choose dyadic $N\ge2$ by doubling until this bound is below $\rho/2$, using upper enclosures of error at most $\rho/8$. This requires at most the order stated.

For each coordinate take backward and forward secants of step $s\le1$, divided by $\alpha_j$. They enclose $\langle e_j,F\rangle$. Their difference has conditional expectation at most $2Ls$ since integrating over $t\in[0,1]$ cancels the translated secants except on two intervals of length $s$, with slopes bounded by $L$. Choose rational $\gamma$ between $\rho/(8\sqrt{N+1})$ and $\rho/(4\sqrt{N+1})$, and $s=\min(1,\beta\gamma/(4L(N+1)))$. Markov's inequality and a union bound put every width below $\gamma$ except on an event of probability at most $\beta$. Compute the central and $2N+2$ perturbed values of $W$ to error $\alpha_Ns\gamma/32$, using known source norms to matching precision. These norms are computable by series truncation and Gaussian integration. Enclose the secant endpoints outward with total error at most $\gamma/4$ each. Reject if any resulting rational interval exceeds $2\gamma$ in width. Otherwise the midpoints give coefficients with joint Euclidean error at most $\sqrt{N+1}\gamma$. Add the projection bound. Taking logarithms of the precision requirement gives the claimed bit count. This counts calls and requested bits. The cost of evaluating the values themselves is separate.
\end{proof}

By Theorem~4.1 the posterior of the returned polynomial in cosines provides a second estimate with coupled error at most $256\omega(\rho)$. The result persists after centering by translation. Almost sure uniqueness for these perturbed sources says nothing about uniqueness when $\delta=0$.

\section{A computable weight at which the action jumps}

Even a fixed source with a positive analytic density can prevent uniform selection as the weight varies. The example uses two widely separated components of very unequal mass. In this section \emph{effort} means $\|F-X\|_2^2$, without the weight.

\begin{theorem}\label{weightjump}
Put $z=(1+e^{5000})^{-1}$, $w=1-z$, $\mu_0=w\delta_0+z\delta_{75}$, $I=[7/2,20]$ and $T=400zw$. In a $W_2$ neighborhood of $\mu_0$, for each fixed law there is exactly one $k_*$ in the interior of $I$ at which optimal efforts occur on both sides of $T$. All optimal efforts are above $T$ for smaller weights in $I$ and below $T$ for larger ones. The value has a corner at $k_*$. For a weakly computable law there, $k_*$ is computable, yet no algorithm given a name of a computable weight in $I$ uniformly approximates an optimal first control to arbitrary prescribed $L^2$ accuracy.
\end{theorem}

\begin{proof}
For the binary law optimize the translation of the two states at fixed signed separation $d$. Translation leaves $R$ invariant and the optimal displacement has mean zero, giving effort $zw(d-75)^2$. For a binary posterior probability $p$, $\mathbb E[p(1-p)]$ equals $z$ times the conditional expectation of $1-p$ given the rare input. Bayes' rule thus gives, after division of the cost by $z$,
\[
 H_k(d)=kw(d-75)^2+d^2 h(d),\qquad
 h(d)=\mathbb E\frac{1}{1+\exp(-5000+d^2/2+dV)} .
\]
Symmetry of $V$ permits restriction to $d\ge0$. On $V\le4$ the exponent is at most $-107$ for $d\le95$. At $105$ it is at least $92$ on $V\ge-4$. Chebyshev's inequality gives $h(d)>0.9$ on $[0,95]$ and $h(105)<0.07$. Using $|V|\le12$ gives $h(d)>0.99$ on $[0,55]$.

On $[80,95]$ the second term alone exceeds $5760$. The trial $d=75k/(1+k)$ costs at most $5625k/(1+k)$. On $[0,55]$,
\[
 H_k(d)\ge0.999k(d-75)^2+0.99d^2
 \ge 0.999\cdot400k+0.99\cdot3025 .
\]
The quadratic has its vertex beyond $55$. The last bound exceeds the trial at $7/2$ and has greater derivative throughout $I$. Thus only $55<d<80$ and $d>95$ remain, on opposite sides of the effort threshold. At $7/2$ the minimum of $3.49(d-75)^2+0.9d^2$ exceeds $4000$, excluding $d\le95$ since $H_{7/2}(105)<3922$. At $20$ the first term for $d\ge95$ exceeds $7900$ while $H_{20}(75)\le5625$.

For stability take $k_j\to k$ in $I$ and couple converging laws by quantiles so $X_j\to X$ in $L^2$. The enlarged class of square-integrable states on the common space is the same for all these problems. On bounded subsets the objectives differ uniformly by $o(1)$ since only the quadratic term changes. Optimizers are bounded there by the identity trial and bounded source norms. Testing each optimum in the other problem therefore gives convergence of values. By Lemma~\ref{nomoment} any sequence of optimizing states has a strongly convergent subsequence with optimal limit. Consequently the graph of optimal efforts is closed. Compactness of $I$ now preserves both strict endpoint preferences and a uniform gap $(T-\gamma,T+\gamma)$ free of optimal efforts for all sufficiently close laws. Otherwise a sequence converging to $\mu_0$ would contradict the binary calculation.

For one such law write $J(k)=M(k,X)$. Each optimal effort $E$ is a supporting slope,
\[
 J(t)\le J(k)+(t-k)E .
\]
Adding two such bounds shows that efforts are nonincreasing across weights. The closed sets admitting high and low efforts cover $I$ and must intersect. The gap and ordering force a single intersection. The two supporting slopes there imply different one-sided derivatives. Moreover $J(k)-Tk$ drops from its maximum by at least $\gamma|k-k_*|$. For a computable law this function is computable and $(2/7+T)$-Lipschitz by the effort bound. Search rational intervals of the requested length whose exterior, including endpoints, has strictly smaller maximum. Finite meshes certify this strict test eventually for an interval containing the maximizer in its interior.

At the crossing supply a name for $k_*$ with strict slack in each answer. A certified approximation to an optimal control determines which side its norm occupies relative to $\sqrt T$ after finitely many refinements, even if the selected optimum can change between refinements. Those finitely many replies are also valid for rational weights on both sides, giving a contradiction.
\end{proof}

For independent $B\sim{\rm Bernoulli}(z)$ and standard normal $Z$, the laws of $75B+Z/n$ are within $1/n$ of $\mu_0$ in $W_2$. Every sufficiently large integer $n$ therefore gives a smooth computable example. This construction uses a mixture. For a single Gaussian in the strictly nonlinear region, uniqueness at the classical benchmark and an unconditional effective rate for the selected actions remain open here. The cost interval in Chapter~10 controls neither distance to a particular optimizer nor the number of distinct optimizers.

\section{A criterion for ties at the unperturbed law}

There is a precise way to relate the perturbed laws to the missing uniqueness statement. Use the cosine basis of Section~14.5, let $X=\sigma\Phi^{-1}$ and let $\mathcal F$ be the compact set of optimal first states on the uniform space. For $t>0$ define
\[
 D_j(t)=\frac{2M(k,X)-M(k,X+t e_j)-M(k,X-t e_j)+2kt^2}{2kt}.
\]
These quantities involve only values. For each fixed $j$ both perturbed sources have positive analytic strongly log-concave densities for all sufficiently small $t$, by the derivative calculation of Section~14.5 with a single cosine.

\begin{proposition}
As $t$ decreases to zero, $D_j(t)$ decreases to the width of $\mathcal F$ in direction $e_j$,
\[
 \max_{F\in\mathcal F}\langle e_j,F\rangle-
 \min_{F\in\mathcal F}\langle e_j,F\rangle .
\]
Consequently uniqueness at the Gaussian law is equivalent to
$\lim_{t\downarrow0}\sum_{j\ge0}2^{-j}D_j(t)=0$.
\end{proposition}
\begin{proof}
For the convex function $W$ of Section~14.5 the expression is the difference of its right and left secants through $X$. The right secant lies between the largest optimal coefficient at $X$ and the coefficient of any optimizer at $X+t e_j$. By the compactness argument of Theorem~\ref{weightjump}, limits along subsequences of the latter states are optimal at $X$. This proves the right derivative formula. Changing the sign gives the left derivative. The secants have absolute value at most $2(\sigma+1)$ for $t\le1$, uniformly in $j$. Apply dominated convergence, completeness of the basis and uniqueness of the posterior given the first state.
\end{proof}

A positive limit would thus witness a tie using arbitrarily small analytic perturbations. A positive width at a single finite scale is inconclusive. The distinction matters when successive value calculations agree to many digits.

\section*{Research provenance}
David Ganz directed the project and supplied the research notes. OpenAI Codex assisted with mathematical development, literature review, drafting and computational checks. The lower calculation uses finite-precision arithmetic with the error allowances in Chapter~10. The upper calculation uses rational arithmetic. Repeating these computations checks the reported numbers. The arguments have not been independently refereed or formally verified.

\backmatter
\phantomsection

\end{document}